\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{graphicx}
\usepackage{tabularx,array,tikz}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={The Limits of Nash Equilibrium: Stable Prediction, Sharp Thresholds, and Public Signals},pdfauthor={Tohid Atashbar}]{hyperref}
\makeatletter\g@addto@macro\UrlBreaks{\do\_\do\-}\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\makeatletter   
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\allowdisplaybreaks[2]
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\NE}{NE}
\DeclareMathOperator{\CE}{CE}

\renewcommand{\S}{\ensuremath{\mathsection}}
\newcommand{\status}[1]{\textbf{#1}}
\newcommand{\entry}[2]{\par\noindent\textbf{#1.} #2\par}
\title{\vspace{-3em}The Limits of Nash Equilibrium\\[0.6ex] \large Stable Prediction, Sharp Thresholds, and Public Signals}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the
author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version 1.1, 22 December 2026\\[1.2ex] {\normalsize This is ongoing work. For the most recent version, check \url{https://github.com/tatashbar/limits-of-nash-equilibrium}.}}
\begin{document}
\maketitle

\begin{abstract}
\noindent A prediction can be an equilibrium at each payoff table
and still change abruptly when payoffs move. We ask which combinations
of regret, welfare loss and stability are achievable by a single
forecasting rule. On the full $2\times k$ payoff cube, $k\ge2$,
a continuous independent forecast exists exactly when the regret
budget exceeds $1/8$. The lower bound uses a path announced by
Neyman (2026a) and treated in Atashbar (2026a). With two actions per
player and any even number $n$ of players we find the sharp regret
threshold; at every strictly larger budget the smallest worst welfare
loss is $1-2^{1-n}$ (computer-assisted for small populations). We also
determine the simultaneous regret and welfare optima at every finite
Lipschitz bound for the binary bimatrix cube (computer-assisted). A public draw permits arbitrarily small losses. On the $2\times2$
cube the regret threshold for two signals is asymptotic to
$(1-2\tau)^3/54$ as the welfare budget $\tau$ increases to $1/2$.
Close to $\tau=1/2$ the transition is exact and algebraic, on a
one-sided neighborhood whose width the proof does not determine.
For arbitrary lists the general-sum signal requirement at high
accuracy has the order of the number of pure outcomes, for fixed
active player count at least two. There is a limit to general
formulas. When a family of games is part of the input, even deciding
whether three or four signals are needed can be undecidable. We give
reductions for welfare loss, regret and public randomness, including
fixed-format convex polytopes. We distinguish this problem from the
open full-cube classification by action counts. The results have not
yet been peer reviewed.
\end{abstract}


\section{The prediction problem}\label{sec:model}

Two towns can both gain by adopting the same standard. Suppose each
standard is a strict equilibrium throughout a policy change, but the more
valuable one changes. Selecting either convention forever is rational in
the narrow sense of best responses. Switching independently and smoothly
can expose both towns to costly disagreement. A publicly observed draw
can instead move probability between conventions without producing any
disagreement. This example motivates three different questions about
the forecast's welfare, its incentives, and the randomness needed to
implement it.

Nash (1950, 1951) establishes existence at each game. His fixed-point
argument requires no continuous choice as the payoff table changes.
The selection program of Harsanyi and Selten (1988) is an important
motivation. We minimize a worst-case loss over all rules satisfying stated
bounds, without specifying a tracing procedure. Sections~\ref{sec:global}
and \ref{sec:signals} use a simplex of payoff tables to force a forecast
to reproduce a target law after reweighting by welfare. The global
result is about a continuous choice, even when the forecaster can use
labels arbitrarily. Section~\ref{sec:joint} then isolates the interaction
of incentives with the two other constraints. Sections~\ref{sec:repair}
and \ref{sec:clone} compare different remedies on the same incentives.
Sections~\ref{sec:twoall}--\ref{sec:rigidity} address the full
joint problem, from sharp binary formulas to arbitrary game domains.
Sections~\ref{sec:publicaxioms} and \ref{sec:general-signal} identify
the public solution and the cost of implementing it. Section~\ref{sec:hard}
shows that no single algorithm can compute these optima for every
rationally described family of games, even under promised gaps. Its proofs use the undecidability
of extending a map into the two-sphere. The results apply to
continuous selection across games. At a single finite game an
efficient Nash profile always exists. The title is close to that of
the author's earlier text \emph{The Predictive Limits of Nash Equilibrium}
(Atashbar, 2026b), which asks how well an observer of early play can
predict the selected equilibrium on coordination networks; the present
text asks how well one rule can choose an equilibrium forecast across
all games of a payoff domain, and the closest point of contact, its
Theorem~12 on continuity, is compared in Appendix~\ref{app:literature}.

Three distinctions matter throughout. Pointwise existence is compatible
with a global failure of continuous prediction. A public forecast must
respect incentives even after agents see the draw, so ordinary product
rank can understate its implementation cost. Finally a characterization
of the admissible set of laws need not prescribe a unique selector of
that set.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}p{.29\linewidth}X@{}}
\toprule
Question & Main results\\
\midrule
What is the cutoff? & Theorems~\ref{thm:binaryjoint}, \ref{thm:evenwelfare},
\ref{thm:tworowregret} and \ref{thm:highregime} cover binary players
and two-player formats.\\[2pt]
How are limits tested? & Sections~\ref{sec:hierarchy}--\ref{sec:rigidity}
give the finite tests, limiting region and branch criterion.\\[2pt]
How many signals? & Theorems~\ref{thm:binarysignals}, \ref{thm:twothree}
and \ref{thm:unequal} treat high and intermediate accuracy;
Theorem~\ref{thm:exacttransition} gives the exact transition near
loss $1/2$, on an interval of unspecified width.\\[2pt]
What is undecidable? & Section~\ref{sec:hard} gives the reductions,
including a single full-dimensional convex domain as input.\\
\bottomrule
\end{tabularx}
\end{center}

\noindent\textbf{Scope.} Payoffs are normalized to $[0,1]$.
Regret is conditional on public disclosure. Welfare is evaluated before
the draw and compared to the best Nash equilibrium. Continuity concerns
the outcome law in the public problem.

\subsection{Rules and losses}
Fix $n\ge2$, finite nonempty action lists $A_i$, $A=\prod_i A_i$,
$X=\prod_i\Delta(A_i)$, and payoffs $u_i:A\to[0,1]$. Let $P_x=\bigotimes_i x_i$
denote independent play, and $U_i$ expected payoff. We also evaluate
payoffs directly at joint laws. For a product profile put
\[
 R(G,x)=\max_{i,a_i}\{U_i(G,a_i,x_{-i})-U_i(G,x)\},\qquad
 \NE_\varepsilon(G)=\{x:R(G,x)\le\varepsilon\}.
\]
Write $\NE=\NE_0$. This is expected unilateral regret. Define
\begin{align*}
 W(G,x)&=n^{-1}\sum_i U_i(G,x),\qquad
 W^*(G)=\max_{y\in\NE(G)}W(G,y),\\
 E(G,x)&=[W^*(G)-W(G,x)]_+,\\
 B(G,x)&=\left[\max_{y\in\NE(G)}\min_i\{U_i(G,y)-U_i(G,x)\}\right]_+ .
\end{align*}
The notation $[a]_+$ means $\max(0,a)$. Use the same benchmarks for laws.
Always $0\le B\le E$. The loss $B$ measures a common improvement, so a weak
Pareto gain for only some players may go unrecorded.

Take $d(G,H)$ to be sup distance on payoff entries and
$d_X(x,y)=\max_i\TV(x_i,y_i)$, with $\TV(p,q)=\|p-q\|_1/2$. Use TV
on the whole joint law when selecting laws. Relabelings permute players
of compatible sizes and their actions. On a closed-under-relabeling
domain $D$ or for its specified subgroup, a point forecast $f$ has
\[
 r(f)=\sup_D R,\quad e(f)=\sup_D E,\quad
 s(f)=\sup_{G,\pi}d_X(f(\pi G),\pi f(G)),\quad
 \Phi_D(\varepsilon,\eta,L)=
 \inf_{\substack{r(f)\le\varepsilon,\ s(f)\le\eta\\
                 \operatorname{Lip}(f)\le L}}e(f).
\]
All losses in these suprema are evaluated at the prediction. Use
$+\infty$ for infeasibility. Replacing the Lipschitz bound by continuity
gives $\Phi_D^{\,c}$. Conversely $C_D(\tau,\eta)$ minimizes worst regret
as an infimum over continuous rules with $e\le\tau,s\le\eta$.
Write $C_{D,L}$ for a Lipschitz cap and $C(D),C_L(D)$ if both other
requirements are dropped. Enlarging the domain cannot decrease these
infima under consistent restrictions. A pointwise inverse of an infimum
requires care at unattained endpoints.

For a law $q$, private correlated regret is
\[
 R_{\rm CE}(G,q)=\max_{i,\phi_i:A_i\to A_i}\sum_a q(a)
       [u_i(\phi_i(a_i),a_{-i})-u_i(a)] .
\]
Write $\CE_\varepsilon$ for laws with gain at most $\varepsilon$.
Restricting to constant deviations gives the coarse version. A public
lottery over $\NE_\varepsilon$ is incentive-compatible to that tolerance
after the product profile is announced. Its induced law is in
$\CE_\varepsilon$ by conditioning and independence. The converse can
fail (Aumann, 1974, 1987). A set of profiles has no probabilities unless
supplied separately. We measure required dependence by
$\kappa(q)=\min_{x\in X}\TV(q,P_x)$.

\subsection{Checks on the scale}
At the common-payoff anti-coordination table with unit rewards for
mismatching, let $p,q$ be the probabilities of the first action. Then
\[
 W=p+q-2pq=\tfrac12(1-(p+q-1)^2+(p-q)^2).
\]
Under $|p-q|\le\eta\le1$, loss is at least $(1-\eta^2)/2$, attained at
$p=(1+\eta)/2$, $q=(1-\eta)/2$. There $R=\eta(1-\eta)/2$.
The fair public lottery on the two strict equilibria has unit welfare,
while its product of marginals pays only $1/2$.

At fixed $x$, $|R(G,x)-R(H,x)|\le2d(G,H)$ by comparing the two payoff
terms. More generally the same bound with $y$ in the second game has
the added term $2\sum_i\TV(x_i,y_i)$ by coupling. For one fixed game,
$\sup_{x\in\NE_\varepsilon}\operatorname{dist}(x,\NE)\to0$ by compactness
and closedness under limits. Neither fact guarantees continuity of a
choice across games. Equivariance and stability give
$d_X(f(G),\pi f(G))\le\eta+Ld(G,\pi G)$. The orbit proof below also
uses the disconnected set of low-regret profiles, which this triangle
inequality misses.

\section{The cost of continuity on the entire payoff cube}\label{sec:global}

Consider the full common-payoff cube $\mathcal U=[0,1]^A$. Write $v_a$ for the common
payoff at $a$, $M=\max_a v_a$, $s_a=M-v_a$, $m_i=|A_i|$ and $N=\prod_i m_i$.
Every maximizing cell is a pure Nash equilibrium. Hence
\[
 E(v,x)=B(v,x)=M-\sum_a P_x(a)v_a=\sum_a P_x(a)s_a.
\]
We first optimize this loss over all continuous product rules, with unrestricted
regret. In this class $R(v,x)\le E(v,x)$ because a deviation cannot pay more
than $M$. All upper bounds here use equivariant rules. All lower bounds allow
asymmetric rules.

For a law $q$ on $A$, let $q_i$ be its marginals and $H$ the Shannon entropy
in natural units, with $0\log 0=0$. Define total correlation and its maximum by
\begin{gather*}
 I(q)=\sum_i H(q_i)-H(q)
 =\operatorname{KL}\bigl(q\,\big\|\,\textstyle\bigotimes_i q_i\bigr),\\
 I_*=\max_{q\in\Delta(A)} I(q),\qquad
 d_*=\exp(-I_*),\qquad e_*=1-d_*.
\end{gather*}
The maximum exists by continuity. Ay and Knauf (2006) study the maximization
of this quantity under the name multi-information. The connection here is
to a worst-case selection problem. In particular an auxiliary law used
to construct strategies will be replaced by the product of its marginals.

\subsection{Forcing an arbitrary law}

\begin{lemma}[A simplex of games]\label{lem:force}
Suppose a continuous forecast $v\mapsto P(v)$ of joint action laws has
worst welfare loss at most $\tau<1$ on $\mathcal U$.
For any law $Q$ with support $S$, there is a game with $v=0$ off $S$,
$0<v_a\le1$ on $S$, and $M=1$, at which $P=P(v)$ and
$w=\sum_a v_aP(a)$ satisfy
\begin{equation}\label{eq:force}
 w\ge1-\tau,\qquad v_aP(a)=wQ(a)\quad(a\in A),\qquad \TV(P,Q)\le\tau .
\end{equation}
If the forecast comes from a product rule $p=f(v)$, so $P=P_p$, then
\begin{equation}\label{eq:entropy-budget}
 -\log w=I(Q)+\sum_i\operatorname{KL}(Q_i\|p_i)
              +\sum_{a\in S}Q(a)(-\log v_a).
\end{equation}
\end{lemma}

\begin{proof}
For $\theta\in\Delta(S)$ let $v_a=\theta_a/\max_b\theta_b$ on $S$ and zero
elsewhere. Define $F:\Delta(S)\to\Delta(S)$ by
\[
 F(\theta)_a=\frac{v_a P(v)(a)}{\sum_b v_b P(v)(b)}.
\]
This map is continuous since its denominator is at least $1-\tau$.
It preserves every face since $\theta_a=0$ implies $F(\theta)_a=0$.
Brouwer's theorem applied to the Euclidean projection of $\theta+Q-F(\theta)$
onto $\Delta(S)$ gives a fixed point $\theta$. By the projection inequality,
$\langle Q-F(\theta),z-\theta\rangle\le0$ for every $z\in\Delta(S)$.
Thus $\theta$ is supported on maximizers of $Q-F(\theta)$, with common
maximum $c$. This vector sums to zero, so $c\ge0$. Off the support of
$\theta$ its coordinates equal $Q(a)\ge0$. Every coordinate is therefore zero.
Thus $v_aP(a)=wQ(a)$ and $v$ is positive on $S$.
Since $P(a)\ge wQ(a)$ for every $a$, the overlap is at least $w$,
proving \eqref{eq:force}.
For products, taking log ratios of $Q$ to $P_p$ on $S$ and using
$\operatorname{KL}(Q\|P_p)=I(Q)+\sum_i\operatorname{KL}(Q_i\|p_i)$
gives \eqref{eq:entropy-budget}.
\end{proof}

\begin{theorem}[Global welfare frontier]\label{thm:global}
On $\mathcal U$ the infimum of $e(f)$ over continuous product rules equals
$e_*$. The value is unchanged by imposing equivariance or by allowing
any finite Lipschitz constant and taking the infimum over such constants.
For every $\delta>0$ there is an equivariant rule with
\[
 e(f)\le e_*+\delta,\qquad \operatorname{Lip}(f)\le 2N/\delta .
\]
On the full general-sum cube with the same action lists, the continuous
infimum for loss $E$ is also $e_*$ and the same quantitative upper bound holds.
\end{theorem}

\begin{proof}
When $e(f)<1$ take $Q$ maximizing $I$ in Lemma~\ref{lem:force}.
Then $1-e(f)\le w\le d_*$ by \eqref{eq:entropy-budget}. The case $e(f)=1$
already satisfies the bound.

For the upper bound normalize weights $z_a=[1-s_a/\delta]_+$ to a law $q$,
and play $x=(q_i)_i$. Their sum is at least one. Jensen's inequality on
the support of $q$ gives
\begin{equation}\label{eq:jensen-cube}
 \sum_{q(a)>0}P_x(a)\ \ge\
 \exp\left(\sum_{q(a)>0}q(a)\log\frac{P_x(a)}{q(a)}\right)
 =\exp(-I(q))\ge d_* .
\end{equation}
The gaps on this support are at most $\delta$ and elsewhere at most one.
This gives the asserted loss. For any two weight vectors with sums at least
one, total variation after normalization is bounded by the $\ell^1$ difference
of the weights, by adding and subtracting the second vector divided by the
first sum. Marginalization contracts total variation. Since each $s_a$ changes
by at most twice the payoff distance, the Lipschitz estimate follows.
The formulas commute with relabelings.

For general payoffs take $v_a=n^{-1}\sum_i u_i(a)$. This averaging is
nonexpansive, and $W^*(G)\le M$ implies $E(G,x)\le M-W(G,x)$.
The common-payoff cube supplies the lower bound. This extension concerns
welfare only.
\end{proof}

\subsection{A universal restriction on the modulus}

For $0<\alpha\le1$ write $\mathcal E_\alpha(L)$ for the infimum of $e(f)$
on $\mathcal U$ over product rules $f$ with $d_X(f(v),f(v'))\le L\|v-v'\|_\infty^\alpha$.
In particular $\mathcal E_1$ uses the ordinary Lipschitz budget.
We take $L\ge0$. All rates below are for fixed action counts and fixed
$\alpha$ as $L$ tends to infinity. With at most one player having more than
one action, $I_*=0$ and the global formula still applies. If all lists are singletons this value is attained trivially. With just one active player a continuous zero-loss rule is impossible, by approaching the all-tied table through different unique maximizers. This agrees with the support criterion below, since every law maximizes $I$ in these cases. For the rest of
the rate analysis assume at least two players have two or more actions.
Then $I_*>0$, witnessed by a shared fair bit at those two players.

\begin{proposition}[Curvature at a forced game]\label{prop:curvature}
Choose any maximizing $Q$, let $S=\operatorname{supp} Q$, and write
$\mu=\min_{a\in S}Q(a)$. For $1/2<\alpha\le1$ set
\[
 \beta=2\alpha-1,\qquad b=\left(\frac{d_*\mu}{32|S|n^2}\right)^{1/\beta}.
\]
Then
\begin{equation}\label{eq:curvature}
 \mathcal E_\alpha(L)-e_*\ \ge\
 \frac{d_* b^{2\alpha}}{(1+L)^{2/\beta}} .
\end{equation}
Thus no rule of exponent strictly greater than $1/2$ attains $e_*$.
\end{proposition}

\begin{proof}
Write $x=(Q_i)_i$. Differentiating $I$ along the face $\Delta(S)$ at $Q$
shows that $\log(Q(a)/P_x(a))$ is constant there on $S$. Indeed the
coordinate derivatives differ from this expression by $1-n$, and
unused marginal coordinates stay identically zero on the face. Averaging
gives
\begin{equation}\label{eq:critical-product}
 P_x(a)=d_*Q(a)\quad(a\in S).
\end{equation}
For any $y$ with $\rho=\max_i\TV(y_i,x_i)$ and $n\rho\le1/2$ we have
\begin{equation}\label{eq:quadratic}
 P_y(S)\le d_*+|S|n^2\rho^2,\qquad
 P_y(a)\ge d_*\mu-n\rho\quad(a\in S).
\end{equation}
For the first estimate expand the products about $x$. The coefficient of
$y_i(j)-x_i(j)$ in the linear term is $d_*$ if $x_i(j)>0$, by summing
\eqref{eq:critical-product} over the slice $a_i=j$ and dividing by $x_i(j)$.
It is zero for unused actions. Hence the linear term is nonpositive.
The higher orders for each cell have absolute sum at most
$\exp(n\rho)-1-n\rho\le(n\rho)^2$. The second estimate follows by telescoping
the product.

Suppose a rule satisfies $g=e(f)-e_*\le d_* b^{2\alpha}/(1+L)^{2/\beta}$.
In particular $0\le g\le d_*/2$. The game forced by
Lemma~\ref{lem:force} satisfies, by \eqref{eq:entropy-budget},
\begin{align}
 \sum_i\operatorname{KL}(Q_i\|p_i)+
      \sum_{a\in S}Q(a)(-\log v_a)
 &\le -\log(1-g/d_*)\le 2g/d_* ,\label{eq:close-budget}\\
 d_X(p,x)&\le\sqrt{g/d_*},\qquad
 1-v_a\le 2g/(d_*\mu)\quad(a\in S).\label{eq:forced-close}
\end{align}
Here we used Pinsker's inequality and $1-z\le-\log z$.
Put $h=b/(1+L)^{2/\beta}$. Since $2b^\beta\le\mu$,
every gap on $S$ is at most $h$. Change to the game $v'$ equal to one on
$S$ except for a single cell $a_0$ of value $1-h$, and zero elsewhere.
As $|S|\ge2$, its maximum remains one. Its distance from $v$ is at most $h$.
Writing $y=f(v')$, we get
\[
 \rho=d_X(y,x)\le\sqrt{g/d_*}+Lh^\alpha
 \le 2 b^\alpha(1+L)^{-1/\beta}.
\]
Because $b^\alpha\le b^\beta$, this gives $n\rho\le d_*\mu/2$.
By \eqref{eq:quadratic},
\[
 W(v',y)\le d_*+4|S|n^2 b^\beta h-\tfrac12 d_*\mu h
          =d_*-\tfrac38d_*\mu h < d_*-g.
\]
The strict inequality uses $g\le d_* b^\beta h$.
This contradicts the loss bound at $v'$.
\end{proof}

\subsection{Equal action counts}

\begin{theorem}[Equal counts and exact attainment]\label{thm:square}
Suppose each player has $m\ge2$ actions. Then $d_*=m^{1-n}$.
An equivariant $1/2$-H\"older product rule attains $e_*$.
For every $1/2<\alpha\le1$,
\[
 \mathcal E_\alpha(L)-e_*=\Theta\bigl(L^{-2/(2\alpha-1)}\bigr).
\]
In particular the Lipschitz excess is of order $L^{-2}$. Explicitly, with
$C=8N$, $\beta=2\alpha-1$ and $A_\alpha=2^{1-\alpha}NC$, the upper bound is
$2d_*(A_\alpha/L)^{2/\beta}$ for $L\ge 4^\beta A_\alpha$.
Equation~\eqref{eq:curvature} gives the lower bound with $|S|=m$, $\mu=1/m$.
\end{theorem}

\begin{proof}
For a random vector $Z$ of law $q$, write $U$ for the uniform law on $m$
actions. For each coordinate $i$ the entropy chain rule gives
\begin{equation}\label{eq:entropy-deficit}
 D=(n-1)\log m-I(q)=
 \sum_{j\ne i}\operatorname{KL}(q_j\|U)+H(Z\mid Z_i)\ge0 .
\end{equation}
The uniform diagonal law realizes equality, giving the stated $d_*$.
This entropy maximum is also the equal-size case of Ay and Knauf (2006,
Corollary~4.10). Varying $i$ shows that each marginal divergence and
each indicated conditional entropy is at most $D$.

For $0\le t\le1/4$, take
\[
 z_a=[1-C(\sqrt{s_a+t^2}-t)]_+,\qquad
 Z_0=\sum_a z_a,\qquad q(a)=z_a/Z_0,\qquad x=(q_i)_i .
\]
Thus $1\le Z_0\le N$ and $q_{\max}=1/Z_0$. The key estimate is
\begin{equation}\label{eq:atom-variance}
 \mathbb E_q[(q_{\max}-q(Z))^2]\le 6D .
\end{equation}
Indeed, for any fixed $i$ and any atom of positive mass,
\[
 q_{\max}-q(a)
 \le 2\TV(q_i,U)+q_i(a_i)-q(a).
\]
The first term bounds the range of $q_i$. The square of the last difference
is at most $-\log(q(a)/q_i(a_i))$, since $0<q(a)\le q_i(a_i)\le1$.
Squaring the sum, using $(u+v)^2\le2u^2+2v^2$, averaging and applying
Pinsker's inequality and \eqref{eq:entropy-deficit} gives
$4D+2D$, proving \eqref{eq:atom-variance}.

On the support, $r_a=\sqrt{s_a+t^2}-t=Z_0(q_{\max}-q(a))/C$.
Consequently $s_a=r_a^2+2tr_a\le 2r_a^2+t^2$ and
\[
 \mathbb E_q s_a\le 12N^2D/C^2+t^2 .
\]
Also $s_a\le C^{-2}+2t/C\le1/2$ on this support.
Apply Jensen as in \eqref{eq:jensen-cube}, now including the factor
$1-s_a$ on each cell, and use $\log(1-s_a)\ge-2s_a$ there. This gives
\begin{align*}
 1-E(v,x)&=\sum_a P_x(a)(1-s_a)\\
 &\ge \exp\bigl(-I(q)+\mathbb E_q\log(1-s_a)\bigr)\\
 &\ge d_*\exp\bigl((1-24N^2/C^2)D-2t^2\bigr)\ge d_*\exp(-2t^2).
\end{align*}
Hence the excess is at most $2d_*t^2$ and vanishes for $t=0$.

For payoff distance $u$, the normalization argument of
Theorem~\ref{thm:global} gives a profile distance at most $NC\sqrt{2u}$.
For $t>0$ the derivative of the square root as a function of the gap
also gives the bound $NCu/t$. The minimum of these bounds is at most
their weighted geometric mean with weights $1-\beta,\beta$, hence at most
$A_\alpha t^{-\beta}u^\alpha$. Taking $t=(A_\alpha/L)^{1/\beta}\le1/4$
and applying Proposition~\ref{prop:curvature} completes the proof.
\end{proof}

\subsection{A different rate with an extra action}

\begin{theorem}[Maximizers sharing a support]\label{thm:rectangle}
Suppose two distinct maximizers $Q,Q'$ of total correlation have the same
support $S$. Let $\mu$ be their smallest positive atom and
$\Delta=\max_i\TV(Q_i,Q_i')$. Then $\Delta>0$, no continuous product rule
attains $e_*$, and for every $0<\alpha\le1$, $L>0$,
\begin{equation}\label{eq:split-rates}
 d_*\min\left\{\frac{\Delta^2}{16},
          \frac{\mu}{2}\left(\frac{\Delta}{2L}\right)^{1/\alpha}\right\}
 \le\mathcal E_\alpha(L)-e_*
 \le 2N L^{-1/\alpha}.
\end{equation}
In particular, for counts $(m,\ldots,m,k)$ with $k>m\ge2$,
$d_*=m^{1-n}$, $\mu=1/(4m)$ and $\Delta=1/(2m)$ are available.
Here the Lipschitz excess is of order $L^{-1}$.
\end{theorem}

\begin{proof}
Identical marginals on the same support would imply $Q=Q'$ by
\eqref{eq:critical-product}. Force each law using Lemma~\ref{lem:force}.
For $g=0$, \eqref{eq:forced-close} forces the very same game, with payoff
one on $S$ and zero elsewhere, to have two different predictions. For
$0<g\le d_*/2$ the forced games differ by at most $2g/(d_*\mu)$ since
both are zero off $S$ and have gaps in that interval on $S$. Thus
\[
 \Delta\le 2\sqrt{g/d_*}+L\left(\frac{2g}{d_*\mu}\right)^\alpha .
\]
One summand must be at least $\Delta/2$. This gives the lower bound in
\eqref{eq:split-rates}, which also holds if $g>d_*/2$. For the upper
bound take $\delta=2N L^{-1/\alpha}$ in Theorem~\ref{thm:global} and use
$\min(1,2Nu/\delta)\le(2Nu/\delta)^\alpha$ at distance $u$.

For the indicated rectangular format, $I(q)=\sum_{i<n}H(q_i)-H(Z\mid Z_n)
\le(n-1)\log m$, with $Z$ of law $q$. Give mass $1/m$ to each diagonal
cell indexed by $j=2,\ldots,m$. Split the remaining $1/m$ between
$(1,\ldots,1,1)$ and $(1,\ldots,1,m+1)$ in ratios $1:3$ and $3:1$
respectively for the two laws. Both attain the entropy bound because
the first $n-1$ marginals are uniform and the last coordinate determines
every other coordinate. Their smallest masses and marginal distance are
as claimed.
\end{proof}

Thus even the $2$ by $2$ and $2$ by $3$ common-payoff cubes differ as to
attainment, although both have the same continuous infimum $1/2$.
The rate assertions also hold on the full general-sum cube for welfare
loss $E$ by the averaging argument of Theorem~\ref{thm:global}.

\subsection{An attainment criterion for every finite format}\label{sec:attain}

The two cases above admit a common test. In this subsection assume at
least two nontrivial players. The test refers only to a static optimization
on the joint simplex. It need not be cheap to compute.

\begin{theorem}[Attainment and the local shape of the information maximum]\label{thm:attain}
The continuous value $e_*$ is attained if and only if no two distinct
maximizers of $I$ have the same support. When attained, it is achieved
by an equivariant H\"older rule of some positive exponent.

More precisely, assume uniqueness per support. For each maximizer $Q$
write $S_Q=\operatorname{supp} Q$, and fix a small common $r_0>0$ so
that the closed $\ell^1$ neighborhoods of these finitely many laws are
disjoint and all their original positive atoms stay bounded away from zero.
Put $D(q)=I_*-I(q)$ and
\[
 B_0(u)=\max_Q\max\{\|p-Q\|_1:\ p\in\Delta(S_Q),\
                   \|p-Q\|_1\le r_0,\ D(p)\le u\}.
\]
For $0<\alpha\le1$, let $L_\alpha(g)$ be the infimum of H\"older
constants of product rules with loss at most $e_*+g$. As $g\downarrow0$,
\begin{equation}\label{eq:modulus}
 1+L_\alpha(g)\ \asymp\
 1+\sup_{g\le u\le1} B_0(u)u^{-\alpha}.
\end{equation}
Here the two multiplicative constants may depend on the format,
$\alpha$ and $r_0$. The same comparison holds under equivariance.
In particular an exponent $\alpha$ is possible at the optimum precisely
when $B_0(u)=O(u^\alpha)$ at zero.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:rectangle} proves necessity of uniqueness. Assume it
from now on. Every marginal of every maximizer has full support.
Otherwise split a used action into itself and an unused action in fixed
positive proportions at every opponents' tuple. The joint entropy and
that marginal entropy rise equally. Two different split ratios would
give distinct maximizers with the same support. 

On $\Delta(S_Q)$ the map to the list of marginals is injective.
A nonzero kernel vector tangent to this face would permit a perturbation
of $Q$ in both directions with fixed marginals. Strict concavity of joint
entropy would make one perturbed law have larger $I$. Thus there is a
constant $c>0$ such that $d_X((p_i),(Q_i))\ge c\|p-Q\|_1$
on each of these faces, by finite-dimensional linear algebra and
finiteness of the supports.

\emph{Lower estimate.}
Take $g\le u$ small and $p,Q$ realizing $B_0(u)$. Force each by
Lemma~\ref{lem:force} for a rule of loss at most $e_*+g$.
By \eqref{eq:entropy-budget}, the sum of divergence and payoff-deficit
terms for either law is bounded by
$u-\log(1-g/d_*)=O(u)$. Thus both tables are within $O(u)$ of the
same support indicator, and the predicted profiles are within
$O(\sqrt u)$ of the respective target marginals. A rule with constant
$L$ therefore has
\[
 B_0(u)\le C_1(\sqrt u+Lu^\alpha).
\]
When $\alpha\le1/2$ the first term divided by $u^\alpha$ is bounded.
Otherwise Proposition~\ref{prop:curvature} gives
$1+L\ge c_1 g^{1/2-\alpha}$, which also absorbs this term.
The remaining $u$ bounded away from zero cost a fixed constant.

\emph{Upper estimate.}
Construct a homeomorphism $T$ of the probability simplex as follows.
In its barycentric subdivision, move the barycenter of each maximizing
face $\Delta(S_Q)$ to $Q$. Keep all other barycenters fixed and extend
affinely on each small simplex. This is a face-preserving, equivariant,
bi-Lipschitz homeomorphism. Indeed each new center lies in the relative
interior of its face. Inductively triangulate each face by coning its
already triangulated boundary to this center. This gives the same
incidences, with nondegenerate simplices, and finite piecewise affine
maps in both directions. Uniqueness per support makes the vertex
assignment equivariant.

Near any $Q$, set $r=q(S_Q^c)$ and let $p$ be the renormalized restriction
of $q$ to $S_Q$. Uniformly in sufficiently small neighborhoods,
\[
 D(q)\ge D(p)+r .
\]
In fact each marginal entropy changes from $p$ to $q$ by $O(r)$ since
the marginal coordinates stay positive. The joint entropy increases
by at least $r\log(1/r)-r\log N$, by the entropy decomposition for
disjoint supports. This proves the inequality including $r=0$ by
continuity. Shrink the neighborhoods to ensure $D(q)\le1$ and
$\|p-Q\|_1\le r_0$.

Put $H_g=1+\sup_{g\le u\le1}B_0(u)u^{-\alpha}$. Normalize the weights
$w_a=[1-K H_g s_a^\alpha]_+$ to $z$, take $q=T(z)$, and output the
marginals of $q$. Here $K$ is a sufficiently large fixed constant.
By the normalization argument and the Lipschitz property of $T$, this
has H\"older constant $O(K H_g)$. All gaps on the common support of
$q$ and $z$ are at most $b=(K H_g)^{-1/\alpha}$.

When $q$ is near $Q$, set $u=\max(g,D(q))$. Then
\[
 \|q-Q\|_1\le2r+B_0(u)\le3H_g u^\alpha .
\]
Because $T^{-1}(Q)$ is uniform on $S_Q$, for $a\in S_Q$ we have
$1-w_a=(\max z-z_a)/\max z\le C_2 H_g u^\alpha$,
using $\max z\ge1/N$ and the Lipschitz inverse. Hence
$s_a\le(C_2/K)^{1/\alpha}u$ there. Outside $S_Q$ the contribution to
$\mathbb E_q s$ is at most $rb\le D(q)b$. Away from all neighborhoods
$D(q)$ has a positive minimum by compactness and $\mathbb E_q s\le b$.
Choosing $K$ large gives $b\le1/2$ and globally
$2\mathbb E_q s\le (D(q)+g)/2$. The weighted Jensen argument of
Theorem~\ref{thm:square} now gives
$1-E\ge d_*\exp(D(q)-2\mathbb E_q s)\ge d_*\exp(-g/2)$.
This suffices for loss $e_*+g$ and proves \eqref{eq:modulus}.

The same construction works with $g=0$ if $H_0$ (supremum over $u>0$)
is finite. Necessity follows from the lower estimate as $g\downarrow0$.
Finally, in relative coordinates on each maximizing face, $D$ is real
analytic near $Q$ and has an isolated zero. The classical
\L{}ojasiewicz distance inequality (see Feehan, 2019) yields
$\|p-Q\|_1\le C_3 D(p)^\gamma$ there for some $\gamma>0$.
A common positive exponent works by finiteness and compactness outside
these local neighborhoods on the indicated closed balls. This completes
the existence proof.
\end{proof}

In particular a negative definite Hessian of $I$ on each maximizing
face's tangent space, together with uniqueness per support, suffices for
the square-root rule's exponent by Taylor's theorem. The criterion
does not require a nonsingular Hessian.

\begin{corollary}[An algebraic test and rational rates]\label{cor:algebra}
The number $d_*$ is algebraic, and attainment is decidable from the
integer action counts. Under uniqueness per support there is a rational
$\gamma\in(0,1/2]$ such that the largest possible exponent at $e_*$
is $\gamma$, and for $\alpha>\gamma$,
\[
 \mathcal E_\alpha(L)-e_*=\Theta\bigl(L^{-1/(\alpha-\gamma)}\bigr).
\]
\end{corollary}
\begin{proof}
Enumerate the nonempty supports $S$. Require $Q$ to be a probability
positive precisely on $S$ and impose
$\prod_i Q_i(a_i)=d\,Q(a)$ for every $a\in S$. These are real polynomial
conditions. By \eqref{eq:critical-product} every maximizing law occurs.
Conversely every solution has $I(Q)=-\log d$ by summing the log ratios.
Thus the smallest feasible $d$ is $d_*$. Real quantifier elimination
gives its algebraicity and decides whether two distinct solutions at
that value share a support.

For each maximizing face use relative coordinates centered at $Q$.
The analytic distance inequality used above implies
$D(p)\ge c\|p-Q\|_1^M$ locally for some positive integer $M$.
The Taylor polynomial through order $M$ is between $D/2$ and $2D$
on a small closed ball, since the remainder has order $M+1$.
Using this polynomial in the definition of the radius $B_0$ on that
ball gives a semialgebraic function by projection. This positive
function tends to zero and has a positive rational leading exponent
by the one-variable growth dichotomy (Lee and Pham, 2020, Lemma 2.2).
Evaluating at $u/2$ and $2u$ bounds the original radius from both
sides. Taking the smallest exponent across faces yields
$B_0(u)=\Theta(u^\gamma)$. A tangent line in any such face gives
$D=O(\|p-Q\|_1^2)$ by stationarity, hence $\gamma\le1/2$.
Now use \eqref{eq:modulus} and invert the two bounds. No algorithmic
efficiency is asserted.
\end{proof}

\subsection{An explicit joint regret guarantee}

It is useful to price an actual incentive requirement at the welfare optimum.
Define $\rho(s)$ by $\rho(s)+\rho(s)^2/50=s$ with $\rho(s)\ge0$.
The global infimum on $\mathcal U$ is unchanged if $r(f)\le\varepsilon$
is imposed for any $\varepsilon>\rho(e_*)$. In the equal-size case even
$\varepsilon=\rho(e_*)$ allows continuous attainment. With a fixed strict
slack above this cutoff, the orders of the Lipschitz bounds just proved
are unchanged. This is a sufficient cutoff. It need not be optimal, as Section~\ref{sec:twoall} shows for two binary players.

\begin{lemma}[A uniform incentive improvement]\label{lem:polish}
On $\mathcal U$ there is a Lipschitz, equivariant update $(v,x)\mapsto x'$ such that
\[
 E(v,x')+R(v,x')^2/50\le E(v,x),\qquad R(v,x')\le E(v,x').
\]
\end{lemma}
\begin{proof}
Write $r=R(v,x)$ and let $\Delta_{ia}$ be the gain to player $i$ from
pure deviation $a$. For $r=0$ keep $x$. Otherwise put
\[
 b_{ia}=[\Delta_{ia}-r/2]_+,\quad \Sigma_b=\sum_{ia} b_{ia}\ge r/2,\qquad
 x_i'=x_i+\sum_a\frac{r b_{ia}}{3\Sigma_b}(e_a-x_i).
\]
Here $e_a$ is a pure action. For two inputs with
$0<\Sigma_b\le\widetilde\Sigma_b$, the $\ell^1$ difference of the two normalized
arrays is at most $2\|b-\tilde b\|_1/\Sigma_b$. Multiplication by the first $r$
bounds this contribution by $4\|b-\tilde b\|_1$, and the change in the
multiplier costs at most $|r-\tilde r|$. The zero case follows directly.
All unnormalized functions are Lipschitz on the compact cube.

Interpret the updates as independent switches with probabilities $\alpha_i$
summing to $r/3$. The probability of exactly one switch is at least
$(r/3)(1-r/3)$ by the union bound conditional on each player's switch.
Each single switch raises expected common payoff by at least $r/2$.
Two or more switches have probability at most $r^2/18$ and cost at most
one. Hence welfare rises by at least $r^2/18$. Changing marginals moves
the expected payoff and any deviation payoff by at most $r/3$ each, so
$R(v,x')\le5r/3$. This proves the inequalities and yields
$R(v,x')\le \rho(E(v,x))$. Composing with the preceding forecasts
preserves the H\"older exponent and multiplies $1+\operatorname{Lip}(f)$
by at most a format-dependent constant, proving the stated consequences.
\end{proof}

\section{How many public signals are necessary?}\label{sec:signals}

A public signal first draws a product profile. Players learn that profile and
then randomize independently. We require the regret bound after every
signal of positive probability. Stability and equivariance here concern
the resulting \emph{law of actions}. They impose no common labeling of
the signals at different games.

\begin{theorem}[The exact signal budget near full welfare]\label{thm:signals}
Order $m_1\le\cdots\le m_n$ and put $J=\prod_{i<n}m_i$.
On the whole common-payoff cube the following claims hold.
\begin{enumerate}
\item If a continuous outcome law has worst loss $\tau<1$ and is a mixture
of at most $k\le J$ products at each game, then
\[
 \tau\ \ge\ \frac{J-k}{2J-k}.
\]
This bound does not require incentives, symmetry or a continuous
decomposition.
\item For any $\tau,\varepsilon>0$ there is a Lipschitz, equivariant law
with loss at most $\tau$ implemented with at most $J$ public signals,
each selecting an $\varepsilon$-Nash profile. Consequently $J$ is exactly
necessary and sufficient when $0<\tau<1/(J+1)$ and $\varepsilon>0$.
\end{enumerate}
\end{theorem}
\begin{proof}
Use action indices starting at zero. Let $S$ consist of the $J$ cells
where the last index is the sum of all earlier ones modulo $m_n$.
Changing a single action leaves $S$. Such supports are used to witness
maximal nonnegative tensor rank (Sumi, Miyazaki and Sakata, 2018).
We need a bound even when probability leaks outside the support.

For any product $P$ choose a coordinatewise mode $a^*$. Each marginal
is a mixture of uniforms on nested sets containing its chosen mode.
Indeed, in decreasing order of probabilities $p_j$, give the first
$j$ actions weight $j(p_j-p_{j+1})$ as a uniform component, with a
terminal zero appended. Expand the product into uniform rectangles.
Unless all sides are singletons, at most half the cells in a rectangle
belong to $S$, by slicing along a side of length at least two. The sole
possible singleton rectangle is $\{a^*\}$. Thus
\[
 P(S\setminus\{a^*\})\le P(A\setminus S).
\]
For a $k$-component mixture $Q$ take the union $T$ of the chosen modes
and sum to obtain $Q(S\setminus T)\le Q(A\setminus S)$.

Apply Lemma~\ref{lem:force} with $q$ uniform on $S$. At its forced game
each cell in $S$ receives at least $(1-\tau)/J$, and all outside cells
together receive at most $\tau$. This gives
$(J-k)(1-\tau)/J\le\tau$. In fact every fixed set $T$ of at most $k$
modes faces the same forced game.

Conversely, choose $0<\delta\le\min(\tau,\varepsilon,1)$ and use the
normalized weights $[1-(M-v_a)/\delta]_+$ as the \emph{joint law}.
Every positive cell pays at least $M-\delta$. Reveal the first $n-1$
actions as the public signal. Those players use the specified pure actions
and the last player uses the conditional distribution. In every component
no unilateral deviation can give more than $M$, proving the conditional
incentive claim. Although the implementation designates a last player,
the output law is equivariant and $2N/\delta$-Lipschitz. If all players
have strictly dominant actions, the common payoff has a unique maximizer
at that profile, by consecutive strict improvements. For $\delta$ no
larger than the gap to the next cell the forecast is exactly that profile
(with the single-cell case automatic).
\end{proof}

\paragraph{A general resource consequence.}
For any continuous cost $C$ on the joint simplex, every continuous law
with loss $\tau<1$ must pay at least
$\max_q C(q)-\omega_C(\tau)$ somewhere, where $\omega_C$ is its uniform
TV modulus. This follows by forcing a maximizer in Lemma~\ref{lem:force}.
For $\kappa$ the modulus is at most $\tau$ by the distance inequality.
Thus the asymptotically required worst resource is exactly the maximum
over the entire simplex, even when one demands vanishing conditional
regret, by the construction above. In particular a \emph{closed} class
of allowed laws permits arbitrarily small uniform loss precisely if it
is the whole simplex. This necessity applies even if the forecast changes
with the accuracy target. When $J>1$ no continuous law gives zero loss
on the full cube, since approaching an all-tied game with different
unique maximizing cells would force different limits.

\paragraph{Zero conditional regret is a different target.}
Assume some player has at least two actions and name this player first.
In the full cube, let the remaining players have a strict preference for
their own fixed actions, and vary a first player's strict preference
through a tie. This can be done with common payoff by summing positive
bonuses for those fixed actions and a small signed bonus for the first
player, shifting and scaling into $[0,1]$. Off the tie on either side
the unique CE is the played dominant profile. No continuous exact CE
law exists there. The positive $\varepsilon$ in the signal theorem matters.
On paths with two persistent strict equilibria we will instead obtain
sharp results even at zero regret.

\subsection{Stronger signal bounds and the largest distance to independence}
\label{sec:extra}
Keep the ordering and notation of Theorem~\ref{thm:signals}. Each public
signal contributes a product to the law. The following lower bounds also
apply when there is no incentive requirement on the components.

\begin{proposition}\label{prop:extra}
Suppose $1\le k<J$. A continuous law with at most $k$ products on
$\mathcal U$ must have
\[
 \tau\ge\frac{2}{J+2}.
\]
If $d\le m_1$ is a positive integer and $d=kb+r$ with $0\le r<k$, then also
\[
 \tau\ge 1-\frac{d}{(k-r)b^n+r(b+1)^n}.
\]
Under equivariance, equal counts imply $\tau\ge 2/(n+2)$ and the
two-player format $m_1\le m_2$ implies $\tau\ge1-1/m_1$, even without
continuity. In particular the exact infimum of loss for continuous
equivariant laws in the two-player case with unrestricted component
regret is $1-1/m_1$ for every $k<m_1$ and zero for $k\ge m_1$.
\end{proposition}
\begin{proof}
At the game forced by the uniform law on the modular support $S$
of Theorem~\ref{thm:signals}, select for each product $P$ a cell $t_P$
maximizing $P$ on $S$. There is some $s\in S$ missed by all representatives.
Let $D$ be the coordinates in which $s$ differs from $t_P$.
For $i\in D$, replacing $s_i$ by $(t_P)_i$ gives a distinct cell $s^i$
outside $S$. If $P(s)>0$, independence gives
\[
 \prod_{i\in D}\frac{P(s^i)}{P(s)}=\frac{P(t_P)}{P(s)}\ge1.
\]
Since $|D|\ge2$, the sum of the masses at all one-coordinate neighbors
of $s$ is at least $2P(s)$ by the arithmetic-geometric mean inequality.
This also holds for $P(s)=0$. Averaging gives
$\tau\ge 2(1-\tau)/J$. Hence the exact $J$-signal range in
Theorem~\ref{thm:signals} extends to $0<\tau<2/(J+2)$.

For the second bound force the uniform law on $d$ diagonal cells.
Suppose $\tau<1$ and put $a=(1-\tau)/d$. On each such cell $i$ reserve
mass $a$, divided into portions $u_{ji}$ no larger than the contributions
of the weighted products $j$. H\"older's inequality on each diagonal gives
\[
 \sum_{j=1}^k\left(\sum_{i=1}^d u_{ji}^{1/n}\right)^n\le1 .
\]
Indeed each summand is bounded by the corresponding mixing weight.
The left side is concave in the portions, since expanding the powers
gives a sum of geometric means, allowing repeated entries. Each such
mean of $n$ variables $v_i$ is the infimum of
$\sum_i c_i v_i/n$ over $c_i>0$ with $\prod_i c_i=1$ by the
arithmetic-geometric mean inequality and rescaling. Its minimum
over $u_{ji}\ge0$, $\sum_j u_{ji}=a$ is attained at a vertex.
Such a vertex assigns each cell wholly to a single component. Balancing
the resulting counts minimizes the sum of their $n$th powers, giving
$a((k-r)b^n+r(b+1)^n)\le1$.

For equal counts take common payoff $\mathbf 1_S$ directly and let $w$
be the probability of $S$. Modular translations preserving the defining
congruence act transitively on each residue class of the last index
minus the sum of the others. Thus each winning mass is $w/J$. Among
the neighbors of a missed cell $s$, each nonzero residue occurs $n$
times. The neighbor inequality proved above gives
$n(1-w)/J\ge2w/J$. For two players instead use payoff one on the
first $m_1$ diagonal cells and zero elsewhere. Simultaneous permutations
force the leading square block to have constant diagonal $w/m_1$ and
constant off-diagonal entries at most $(1-w)/(m_1(m_1-1))$, with $w$
now diagonal mass. If $w>1/m_1$, this block has full ordinary rank.
A sum of $k<m_1$ products cannot have that rank. The two-player infima
follow from Theorems~\ref{thm:global} and \ref{thm:signals}, since
$I_*=\log m_1$ by the entropy bound and the uniform diagonal witness.
\end{proof}

\begin{proposition}\label{prop:maxkappa}
Put $l=\lfloor J^{1/n}\rfloor$ and $H=l/J+(1-lJ^{-1/n})^n$.
Every law satisfies $\kappa(q)\le1-H$. For $n=2$ this is sharp on
every rectangular format. Thus the limiting worst-case resource for
continuous laws as loss and positive conditional regret tend to zero
is exactly $1-H$ in the two-player case.
\end{proposition}
\begin{proof}
Sort the $J$ probabilities $q_j$ of action tuples of the first $n-1$
players in decreasing order. Fill $p_j\le q_j$ in that order until their sum
is $H$. Their prefix sums are at least $\min(H,j/J)$, so $p$ majorizes
the vector with $l$ entries $1/J$, the positive residual if any, and zeros.
By concavity of the $n$th root,
$\sum_j p_j^{1/n}\le lJ^{-1/n}+(1-lJ^{-1/n})=1$.
Increase these roots to weights $t_j$ summing to one.
Play the first $n-1$ marginals of $t$ independently and use
$\sum_j t_j q(\cdot\mid j)$ for the last player, choosing arbitrary
conditionals on null tuples. On tuple $j$ this product dominates
$t_j^n q(\cdot\mid j)$, and hence overlaps $q$ by at least $p_j$.
Total overlap is at least $H$.

For two players use the uniform law on $J=m_1$ diagonal cells. The
square roots of the diagonal masses of any product sum to at most one
by Cauchy--Schwarz. Cap them at $J^{-1/2}$. The sum of their squares,
which equals overlap, is at most $H$ by filling the largest entries
first up to the cap. The limiting statement now follows from the
resource consequence of Lemma~\ref{lem:force}.
\end{proof}

\section{A joint frontier on a relabeling orbit and a payoff interval}
\label{sec:joint}
Fix $0<c<1$, $a=(1-c)/2$ and $0<B_0\le a$. Index each player's two actions by $1,0$.
For $|b|\le B_0$, the payoff matrices of $G_b$ are
\[
 U_1=\begin{pmatrix}a-b&a+c+b\\a+c-b&a+b\end{pmatrix},
 \qquad
 U_2=\begin{pmatrix}a+b&a+c+b\\a+c-b&a-b\end{pmatrix}.
\]
Each player's extra payoff depends only on the opponent's action. Thus the games have
exact potential $c\mathbf 1_{\{i\ne j\}}$. Each has two strict pure equilibria
of margin $c$ and one completely mixed equilibrium. The pure best replies to each pure opponent action
are unique and opposite, and either player mixing requires the opponent to play $1$ with probability $1/2$.
In particular all these bimatrix games are nondegenerate. The favored pure equilibrium
maximizes both players' payoffs, with either pure equilibrium doing so at $b=0$.

Let $p,q$ be the probabilities of $1$, and write $z=p-q$, $t=p+q-1$.
The profile set becomes $|z|+|t|\le1$, with metric half the $\ell^1$ distance.
Directly,
\begin{align*}
 W &=a+c(1+z^2-t^2)/2+bz, & W^*&=a+c+|b|,\\
 R &=c(|z|+|t|)(1-|z|+|t|)/2, & B&= E-|bt|.
\end{align*}
Indeed, when $z,t\ge0$ the second player's regret is $cq(2p-1)$.
It exceeds the first player's by $c(p-q)$ if $q\ge1/2$ and by $ct$ otherwise.
Player exchange and joint action complementation cover the other signs, as $b$ never enters regret.
The two individual payoffs are $W-bt,W+bt$, proving the common-improvement formula.

For $b>0$ let $\mathcal O_b$ be the full relabeling orbit of $G_b$.
Relabelings act on $(z,t)$ as all signed permutations, generated by player exchange,
joint action complementation and one player's action complementation.
There are four games, indexed by the signed coordinate $e\in\{+z,-z,+t,-t\}$
pointing to the favored pure outcome. Write $u$ for the coordinate along $e$ and $v$
for the other coordinate. The formulas above hold with $(z,t)$ replaced by $(u,v)$
and $b>0$. Games at opposite ends of one axis have distance $2b$.
On different axes the distance is $c+2b$. More generally, on the same axis
with signed parameters $b,b'$ the distance is $|b-b'|$, and across axes it is
$c+|b|+|b'|$. To see the latter, flip one player's labels in one array.
The matching term changes by $\pm c$ and the opponent-dependent terms differ in magnitude by
$|b-b'|$ for one player and $|b+b'|$ for the other. Varying that player's
own action aligns the signs.

\begin{theorem}[Finite orbit, all Lipschitz budgets]\label{thm:orbit}
Let $\varepsilon,L\ge0$ and $0\le\eta\le1$. Put
\begin{gather*}
D=L(c+2b),\qquad m(h)=\min(h,D),\qquad
g_\pm(h)=\frac{chm(h)\pm b(h+m(h))}{2},\\
K=\{0\le h\le1:h(1-m(h))\le 2\varepsilon/c\}.
\end{gather*}
Then $\Phi_{\mathcal O_b}(\varepsilon,\eta,L)=c/2+b-M$, where $M$ is the largest of
\begin{enumerate}
\item zero,
\item the maximum of $g_+(h)$ over $h\in K$ with $h\le2Lb$,
\item the maximum of $\min\{g_+(x),g_-(y)\}$ over $x,y\in K$ with $x+y\le2\eta$ and $|x-y|\le4Lb$.
\end{enumerate}
All optima are attained. With $B$ as loss the optimum always lies between $\Phi_{\mathcal O_b}-b$ and $\Phi_{\mathcal O_b}$.
If $D\ge1$ it lies in
$[\max(0,\Phi_{\mathcal O_b}-b^2/(2c)),\Phi_{\mathcal O_b}]$.
\end{theorem}

\begin{proof}
Measure welfare gain from the uniform product. For each game define
$h=|u|+|v|$, $k=|u|-|v|$. The gain is $(chk+\operatorname{sgn}(u)b(h+k))/2$,
and $R=ch(1-k)/2$. Consider rules of strictly positive minimum gain.
Across any two perpendicular games, the triangle inequality gives
$k_i+k_j\le2d_X(f_i,f_j)\le2D$. Thus on at least one axis both games have $k\le D$.
Use this antipodal pair. If the two own coordinates have the same sign, their absolute values
sum to at most $4Lb$ by Lipschitz continuity. At the smaller one, setting $v=0$ and
using the positive sign only improves welfare and weakly lowers regret.
This gives case 2 since $2Lb\le D$.

If the own signs differ, let $x,y$ be the respective $h$ values, positive sign first.
Lipschitz continuity bounds $|x-y|$ by $4Lb$. A relabeling sending one game to the other may choose
either sign of the perpendicular coordinate. The larger discrepancy is $(x+y)/2$.
Hence $x+y\le2\eta$. At the negative sign, positive gain forces $k>0$ and $ch>b$.
For either sign increasing $k$ to $m(h)$ weakly increases gain and decreases regret.
This gives case 3.

For attainment in case 2 use the vector $h$ along each favored direction, with perpendicular
coordinate zero. The rule is equivariant and obeys both distance bounds.
In case 3, in the fixed physical axes, use $h=x$ at $+z,+t$ and $h=y$ at $-z,-t$.
Use the nonnegative physical coordinate $(h+m(h))/2$ along the relevant axis and
$(h-m(h))/2$ on the other. Across different own signs the equivariance error is at most
$(x+y)/2$, and across equal signs it is at most $(h-m(h))/2\le\eta$.
Twice the profile distance on one axis is $|x-y|$ since $m(h)$ and $h-m(h)$
are nondecreasing. Across axes it is
$\max\{|h_i-h_j|,m(h_i)+m(h_j)\}\le2D$, by $|r|+|s|=\max(|r+s|,|r-s|)$.
Case 1 uses the uniform product. The parameter sets are compact.
For $B$, the gain to subtract from $c/2+b$ has the extra term $b|v|$.
If $D\ge1$, dropping $v$ costs at most $b^2/(2c)$ in this gain
by completing the square, and preserves all necessary same-axis inequalities. Specifically, the two resulting
absolute own coordinates differ by at most $4Lb$ and for opposite signs sum to at most $2\eta$.
The coarser bound follows from $B=E-b|v|$.
\end{proof}

\paragraph{Exact evaluation.}
The theorem needs only finitely many linear and quadratic roots. Split $K$ at $D$
and the roots of the defining inequality. Case 2 uses its largest feasible $h$.
For case 3 retain the intervals where $g_-\ge0$ for $y$, omitting isolated zeros
when seeking positive gains. On each rectangle so obtained, both relevant functions
are increasing wherever positive. Indeed for $y\le D$ positive $g_-$ needs
$cy>2b$, and for $y>D$ it needs $cD>b$. Intersect with the three linear constraints.
Evaluate the vertices and the positive crossings $g_+(x)=g_-(y)$ along $x+y=2\eta$.
This suffices because one can increase both coordinates from an interior point,
and only that descending edge trades off the two coordinates.

\subsection{An explicit joint obstruction and a full-dimensional neighborhood}
Take
\[
 c=1/2,\quad b=1/100,\quad L=3,\quad \eta=13/25,\quad
 \ell=89/200,\quad H=111/200,\quad \varepsilon=c\ell H/2 .
\]
Here $D>1$, $K=[0,\ell]\cup[H,1]$. Two high coordinates violate the sum constraint
in case 3. Thus the gain is at most $g_+(\ell)$, also bounding case 2 since $2Lb=0.06$.
The pair $(\ell,H)$ attains this bound since $H-\ell=0.11\le4Lb$ and
$g_-(H)>g_+(\ell)$. Hence
\[
 \Phi_{\mathcal O_b}=0.20604375 .
\]
The next table varies one requirement at a time. Pairs refer to case 3.
\begin{center}
\begin{tabular}{lll}
\toprule
Change & Witness & Worst loss or implication\\
\midrule
Remove Lipschitz bound & Favored pure equilibrium & $0$\\
Remove equivariance bound & $(1,1)$ & $2b=0.02$\\
Remove regret bound & $(0.50,0.54)$ & $0.1925$\\
Remove efficiency objective & Uniform product & $r=s=\operatorname{Lip}=0$\\
Tighten $L$ to $2.7$ & $4Lb=0.108<H-\ell$ & Strictly larger optimal loss\\
Tighten $\eta$ to $0.49$ & $2\eta<\ell+H$ & Strictly larger optimal loss\\
\bottomrule
\end{tabular}
\end{center}
Indeed to reach $g_+(\ell)$ one needs $x\ge\ell$ and $y\ge H$, so the sum bound
forces $x=\ell$ via the gap in $K$ when $\eta\le13/25$. Compactness makes the last two
inequalities strict. All displayed rules in the first four rows have perpendicular coordinate zero,
so $B=E$ there.

Let $\mathcal T_\delta$ be the union of the four closed payoff balls of radius
$0<\delta<b$ about these games. These are full-dimensional subsets of the normalized cube.
All best replies to pure actions persist with margin at least $c-2\delta$, and the favored
pure outcome still maximizes each payoff, since its initial advantage over any other cell
is at least $\min(c,2b)$. Every admissible rule on this union has, on an entire ball,
\[
 E\ge0.20604375-8\delta,\qquad B\ge0.20594375-8\delta .
\]
Indeed projecting each prediction at the four centers to $v=0$ respects the necessary
one-axis bounds in the theorem and lowers regret. At some center its projected loss is at least
$\Phi_{\mathcal O_b}$. Undoing projection only increases $E$ and decreases $B$ by at most
$b^2/(2c)$. Each individual payoff at the prediction changes by at most
$\delta+2L\delta$, by coupling the two marginals, and the favored pure payoff by at most
$\delta$. This proves both bounds on the same ball.
For $\delta=1/25000$ a feasible upper bound on the union is $0.206819$.
Use $(0.442,0.558)$ in case 3 and keep the rule constant on each ball.
The center regret plus $2\delta$ is below $\varepsilon$,
$0.116\le4L(b-\delta)$ and $L(c+2b-2\delta)>1$,
so inter-ball distances suffice. Relabelings permute the balls.
The upper loss is $c/2+b-g_+(0.442)+2\delta$.

\subsection{The connected parameter interval}
Let $\mathcal I=\bigcup_{|b|\le B_0}\mathcal O_b$, using the full orbit also at zero.
This comprises two disjoint line segments, each consisting entirely of nondegenerate games.
The same formula below holds on one segment if relabelings are restricted to its stabilizer.
Write
\[
 F_\pm(x,b)=c(1-x^2)/2+b(1\mp x)\qquad (b\ge0).
\]
If $\varepsilon<c/8$, set $\ell=(1-\sqrt{1-8\varepsilon/c})/2$
and use the intervals $[0,\ell]$ and $[1-\ell,1]$.
Otherwise set $\ell=1$ and use only $[0,1]$.

\begin{theorem}[Interval frontier]\label{thm:interval}
For $Lc\ge\eta$, the optimal loss on $\mathcal I$ is the minimum of
\[
 S=\max_{0\le b\le B_0} F_+(\min(\ell,2Lb),b)
\]
and, for every listed interval $[A_-,A_+]$ with $A_-\le\eta$, the value
\[
 N_{[A_-,A_+]}=F_-(s+\gamma(B_0),B_0),\quad s=\min(\eta,A_+),\quad
 \gamma(b)=\min(2Lb,b/c,s-A_-,A_+-s).
\]
All candidate rules attain their indicated costs and have $B=E$.
The restriction $Lc\ge\eta$ may be omitted on a single segment.
\end{theorem}

\begin{proof}
On the first segment drop $t$, preserving the necessary same-axis Lipschitz and symmetry
bounds and weakly improving both welfare and regret. Then $z(b)$ is $2L$-Lipschitz,
$|z(b)+z(-b)|\le2\eta$ and $|z(b)|$ lies in the listed intervals.
If $z(b_0)=0$, the loss there is $c/2+|b_0|$, bounding the terms in $S$ for
$b\le|b_0|$. Along the same side of zero, for $b\ge|b_0|$ the magnitude cannot exceed
$\min(\ell,2L(b-|b_0|))$ by continuity and the regret restriction. This proves the
remaining lower bound for $S$.

Otherwise reflect both the parameter and the prediction if needed so $z>0$.
Its range lies in one interval $[A_-,A_+]$ with $A_-\le\eta$ by the center constraint.
Put $x=z(B_0)$, $y=z(-B_0)$ and $Y=s+\gamma(B_0)$.
Then $x+y\le2s$ and $|x-y|\le4LB_0$.
If $y\le Y$, concavity gives
\[
 F_-(y,B_0)\ge\min\{F_-(A_-,B_0),F_-(Y,B_0)\}.
\]
If the first term is strictly smaller then $B_0>c(A_-+Y)/2$,
giving $F_-(A_-,B_0)\ge c/2+B_0\ge S$.
If $y>Y$, the bounds $y\le A_+,2s-A_-,s+2LB_0$ force $\gamma(B_0)=B_0/c$.
Then $x<s-B_0/c$ and $F_+(x,B_0)>F_+(s-B_0/c,B_0)=F_-(Y,B_0)$.

For $S$ take $z(b)=\operatorname{sgn}(b)\min(\ell,2L|b|)$.
For $N$ take $z(b)=s-\operatorname{sgn}(b)\gamma(|b|)$.
Both use $t=0$. On the latter rule $F_-(s+\gamma(b),b)$ dominates
$F_+(s-\gamma(b),b)$ since $c\gamma(b)\le b$.
The former expression is increasing in $b$ since $0\le\gamma'\le1/c$
on each smooth piece. Both rules satisfy the same-axis constraints, including
relabelings that reverse $t$. Copy them to the second segment by flipping one player's actions.
Across segments $|z(b)|\le\eta+2L|b|$ and $Lc\ge\eta$ give the requisite bound by
the cross-axis distance formula.
\end{proof}

The maximum in $S$ requires only endpoints, the clipping point and the vertex of
$b-2L(1+cL)b^2$ on the unclipped part, when present.
For continuous rules without a fixed Lipschitz bound replace $S$ by
$\max\{c/2,F_+(\ell,B_0)\}$ and omit $2Lb$ in $\gamma$.
The preceding lower bound uses only the zero and the endpoint for this version of $S$.
The corresponding value is approached as $L\to\infty$ and attained using
$z(b)=\operatorname{sgn}(b)\min\{\ell,\sqrt{2|b|/c}\}$,
since before clipping the loss is at most $c/2$. All remaining candidate rules
are Lipschitz. In particular for $\eta=0$ and $\varepsilon\ge c/8$, the optimal continuous
loss is $c/2$. No finite Lipschitz constant achieves it, as the positive linear term near zero shows.

\subsection{A rectangular extension}
Append a third column to every game on the first segment. It pays the row player
the mean of the first two columns and pays the column player that player's mean minus
$d_0=1/2-B_0>0$. Thus its entries are $(1/2,B_0\pm b)$.
This action is strictly dominated by a mixture and is distinct from each original column.
Close the family under row and column relabelings. The finite and interval formulas
remain exact provided
\[
 Lc\ge1,\qquad L\max\{c/2,a+c-3B_0\}\ge1 .
\]
For the finite version take $B_0=b$. Indeed splitting the extra mass equally between
the original columns contracts total variation, leaves row payoffs and regret unchanged,
raises the column payoff by $d_0$ times that mass, and reduces column regret by the same amount.
No Nash equilibrium uses the new action. Thus projection preserves the necessary lower bounds,
using joint complementation for the antipodal comparison and $D\ge1$ to drop
perpendicular coordinates. For attainment delete the extra column, retaining the original order
of the other two, apply the two-action rule and reinsert a zero at the deleted position.
Each relabeling induces one on the retained actions, so the defect bound is preserved. With the same extra column location, distances
are preserved because averaging is contractive and the originals remain present.
When the locations differ, the column that is extra in one game is genuine in the other.
The two row payoffs in that genuine column differ by $c$, and one column-player payoff
is at least $a+c-B_0$. The resulting distance is at least
$\max\{c/2,a+c-3B_0\}$. This proves the remaining Lipschitz inequalities.
The numerical example above satisfies both size conditions.

\subsection{Inverting the frontier on a regular path}
On a single segment set $B_0=c$ with $0<c\le1/3$.
The following exact inverse is independent of $\eta$. For $u=\tau/c$
and $a=\sqrt{4-2u}-1$ when $7/8<u<3/2$, one has
\[
 C_D(\tau,\eta)=
 \begin{cases}
 +\infty &u<1/2,\\
 c/8 &1/2\le u\le7/8,\\
 ca(1-a)/2 &7/8<u<3/2,\\
 0 &u\ge3/2 .
 \end{cases}
\]
Indeed, any rule of loss below $3c/2$ must have the favored sign at
both endpoints, since $F_-(x,c)\ge3c/2$ on $[0,1]$.
It must therefore cross zero. The attaining switching rules are
equivariant. Below regret $c/8$ their continuous loss divided by $c$
is $3/2-\ell-\ell^2/2$, with limiting value $7/8$.
At regret $c/8$ the loss drops to $c/2$. This proves the formula
including its endpoints. Removing the efficiency constraint gives
zero regret even for a constant rule. Removing continuity gives zero
loss and regret by choosing the favored convention off zero and, if
symmetry is dropped too, either convention at zero. If exact symmetry
is retained, the loss at zero is at least $c/2$, attained by the uniform
product there. The numerical threshold $1/8$ in the normalized ratio
here is an incentive cost conditional on welfare, while pure
continuous-selection regret on this path is zero.

\paragraph{A direct public comparison on the finite orbit.}
On $\mathcal O_b$, without a dependence cap, the exact least loss for
$L$-Lipschitz laws is
\[
 \frac c2(1-\min(1,L(c+2b)))+b(1-\min(1,2Lb)).
\]
The lower bound allows all laws. Average transported laws over the
group, preserving the Lipschitz cap and weakly improving worst loss.
At a fixed game write $f,o$ for probabilities of the favored and other
convention, and $d=(1-f-o)/2$ for each other cell, equal by the
stabilizer. Put $\lambda=2(f+o)-1$ and $\alpha=f-o$.
Antipodal TV is $|\alpha|$ and perpendicular TV is
$|f-d|+|o-d|=\max(|\lambda|,|\alpha|)$. The loss equals
$c(1-\lambda)/2+b(1-\alpha)$. Both variables can reach their respective
upper bounds simultaneously, by using weight $1-\lambda$ on the
uniform Nash product and $(\lambda\pm\alpha)/2$ on the pure equilibria.
These weights are nonnegative because $0\le\alpha\le\lambda\le1$ at
the indicated bounds. This gives exact conditional incentives and
equivariance. In the numerical example the optimal loss falls from
$0.20604375$ to $0.0094$.

\section{The exact price of correlation}\label{sec:repair}
We use joint total variation for stability.
Write $\kappa(q)=\min_{p\ \mathrm{product}}\TV(q,p)$. The minimizing product
may use different marginals from $q$. This resource measures dependence
in play. The public signal's entropy is a separate quantity. All paths below use the group generated by player
permutations and simultaneous interchange of the two actions, the latter
sending $z$ to $-z$. Their payoff metric is $|z-z'|$.

\subsection{A product approximation bound}
\begin{lemma}\label{lem:cap}
For $n$ players let $q$ give masses $X\ge Y$ to two profiles that differ in
every coordinate. Then
\[
 \kappa(q)\ \ge\ [Y-(1-X^{1/n})^n]_+ .
\]
\end{lemma}
\begin{proof}
For any product, the $n$th roots of its masses on these profiles sum to
at most one by H\"older. Cap the roots at $a=X^{1/n}$ and $b=Y^{1/n}$
respectively. The sum of their $n$th powers is the overlap on these two
cells. If $a+b\le1$ the bound is trivial. Otherwise the maximum subject
to the caps and the sum constraint is $a^n+(1-a)^n$. Indeed the sum
constraint binds and convexity gives an endpoint. The endpoint with
larger maximum coordinate wins since $a\ge b$ and $a\ge 1-b$.
Subtract the overlap from $X+Y$.
\end{proof}

\begin{proposition}\label{prop:repairbench}
In binary unanimity with common payoff one for unanimity and zero otherwise,
$n=2,3$, the least $\kappa$ under exact symmetry and welfare at least
$w\in[2^{1-n},1]$ is
\[
 t^n-(1-t)^n,\qquad t=(w/2)^{1/n}.
\]
This includes two-player anti-coordination after interchanging one player's
labels, with answer $\sqrt{2w}-1$. Below this welfare range the cost is zero.
For $n\ge2$ and $d\ge2$ actions the full-welfare cost under common action
permutations is
$1-k/d-(1-kd^{-1/n})^n$, where $k=\lfloor d^{1/n}\rfloor$.
All lower bounds allow arbitrary laws and all upper bounds use public
lotteries over exact equilibria.
\end{proposition}
\begin{proof}
The binary lower bound follows from the lemma and equal unanimous masses.
Mix the uniform product equilibrium and the fair lottery over pure
unanimous equilibria to reach welfare $w$. All disagreement cells are
equiprobable. The independent product with common first-action probability
$t$ dominates their masses cell by cell, since
$(2^n-2)t(1-t)^{n-1}-(1-2t^n)$ equals $2t-1$ for $n=2$ and
$(2t-1)^3$ for $n=3$. Its only deficit is on the second unanimous cell.
At full welfare with $d$ actions the law is uniform over unanimous outcomes.
Again the $d$ product roots sum to at most one. Cap each at $d^{-1/n}$.
Moving mass from a smaller to a larger unsaturated root increases the
sum of powers, giving $k$ saturated roots and one residual if positive.
Using precisely these roots as each player's marginal probabilities
attains the bound.
\end{proof}

\subsection{Binary unanimity for every population size}
For $n\ge4$ the preceding two-cell estimate can miss the cost of symmetry on disagreement cells.
Here symmetry means invariance under player permutations and simultaneous action interchange.
For this result a public lottery reveals the selected Nash profile before independent play.

\begin{proposition}\label{prop:binaryall}
In binary unanimity with unit common payoff for unanimity and zero otherwise, let $n\ge2$ and $2^{1-n}\le w\le1$. Write $m=w/2$ and
\[
 A(t)=t^n,\quad C(t)=(1-t)^n,\quad
 J(t)=\Pr(Z>n/2)+\tfrac12\Pr(Z=n/2)-\tfrac12,\qquad Z\sim\mathrm{Bin}(n,t).
\]
Set $t_1=m^{1/n}$ and let $t_0\in[1/2,1]$ solve $J(t_0)+C(t_0)=m$.
The minimum $\kappa$ under exact symmetry and welfare at least $w$,
for arbitrary laws, exact correlated equilibria and public lotteries over exact Nash equilibria, is
\[
 \min_{t\in\{\min(t_0,t_1),t_1\}}
 \max\{2m-A(t)-C(t),\ m-A(t)+J(t)\}.
\]
\end{proposition}
\begin{proof}
A symmetric law meeting the welfare target has each unanimous mass at least $m$. Orient any comparison product
so its larger unanimous mass is $A=t^n$, with the other at most $C=(1-t)^n$ by H\"older.
Its count of actions matching that larger unanimous cell stochastically dominates $\mathrm{Bin}(n,t)$.
Indeed replacing two probabilities by their geometric mean preserves their probability
of two successes and decreases that of at least one, by arithmetic--geometric means.
For positive probabilities, repeatedly averaging the largest and smallest log probabilities
converges to their common mean since the sum of squared deviations decreases by half
the squared range. The zero case is immediate.

Test total variation against the indicators of unanimity and of the smaller unanimous cell,
and against the majority indicator with half weight at ties, with and without its top cell.
The product's majority expectation is at least $1/2+J$ and the symmetric law's is $1/2$.
The four resulting lower bounds are
\[
 2m-A-C,\qquad m-C,\qquad J,\qquad m-A+J .
\]
For $t<1/2$ both unanimous product masses are at most $2^{-n}$, giving at least the bound
at $1/2$. For $t\ge t_1$ the maximum is $\max(m-C,J)$, nondecreasing.
Below $t_1$ on $[1/2,1]$ only the two terms in the statement matter.
For $s=\lfloor(n-1)/2\rfloor$, differentiation of the binomial sum gives
$J'=(2s+1)\binom{2s}{s}[t(1-t)]^s$
(for even $n$, deleting a uniformly random vote gives the same majority
probability with ties counted half). Thus $J'/(-C')\ge1$ at $1/2$ and is
strictly increasing thereafter, so $J+C$ increases from $2^{-n}$ to $1/2$.
The first term decreases up to $t_0$, after which the second dominates.
Since $J'/A'$ is nonincreasing, $m-A+J$ has its minimum on any interval
at an endpoint. This proves the lower bound.

For either candidate $t$, compare to the independent product $P$ with common probability $t$.
Give both unanimous cells mass $m$. On each disagreement cell take the smaller of
$P$ and its action complement. These minima sum to $1-2J-2C$ since the two products
differ in total variation by $2J$. If this is at least $1-2m$, scale the minima down proportionally
to fill $1-2m$ (take zero when no mass is needed).
Then the only deficits of $P$ are at unanimity, giving distance $2m-A-C$.

If the sum is smaller, necessarily $t=t_1$. In this case $n\ge4$, since
$A-C-J$ is $t-1/2$ for $n=2$ and $(2t-1)^3/2$ for $n=3$.
We interpolate each minimum towards its complementary-pair maximum with a common
weight, except that for cells with just one dissenter the target is reduced to
$A r^k$, where $r=(1-t)/t$ and $k=\lfloor n/2\rfloor$.
This is the smallest of all pair maxima. The unadjusted disagreement maxima
sum to $1+2J-2A$. The reduction $2nA(r-r^k)$ is at most $2J$, so interpolation can
reach $1-2m$. Indeed
\[
 \frac{2J}{A}=\sum_{j=0}^{\lfloor(n-1)/2\rfloor}\binom nj(r^j-r^{n-j})
 \ge 2n(r-r^k).
\]
After subtracting the right side and dividing by $1-r$, the constant and linear
coefficients are $1,1-n$. The quadratic coefficient is at least
$(n-1)(n-2)/2$, and all higher coefficients are nonnegative. To see this, the coefficient
at degree $0\le i\le n-1$ before subtraction after division is $\sum_{j=0}^{\min(i,n-1-i)}\binom nj$,
and the subtraction costs $2n$ only at degrees $1$ to $k-1$.
The quadratic lower bound has nonpositive discriminant.
On every complementary pair the assigned value lies between the two product
masses and is repeated twice, including the unanimous pair. The total variation is therefore $J$.

In both constructions, cells with just one dissenter have a common smallest mass $v$.
This holds at both ends of the interpolation, and all disagreement masses are at most $A\le m$.
Use weight $2^n v$ on the uniform product equilibrium. The residual mass lies on
pure equilibria, since unanimity is optimal and a profile with at least two players on
each action cannot become unanimous by a unilateral change. This implements the law
publicly and in particular gives an exact correlated equilibrium.
\end{proof}

For example, $n=4$ and $m=(3/5)^4$ give $J(t_1)=0.148>m-C(t_1)=0.104$.
Here $t_0<t_1$ and both candidates strictly exceed the two-cell bound, since
$A+C$ increases strictly for $t>1/2$.

\paragraph{Large populations.}
For fixed $0<w\le1$ the price converges to $\min(w,1/2)$ as $n\to\infty$.
For $w<1$, $J(3/4)\to1/2$ by the law of large numbers, so eventually
$t_0<3/4<t_1$. At $t_0$ the objective is $w-A(t_0)-C(t_0)\to w$.
At $t_1$ it equals $J(t_1)\to1/2$ by monotonicity.
For $w=1$ use Proposition~\ref{prop:repairbench}.

\subsection{A sharp joint frontier with a discontinuous threshold}
Consider the two-player exact potential games
\[
 u_i(a)=h+\beta\,\mathbf 1_{\{a_1=a_2\}}+z\,\sigma(a_{-i}),
 \quad \sigma(A)=1,\quad \sigma(B)=-1,\quad
 |z|\le h,\quad 0<h\le\beta,\quad \beta+2h\le1 .
\]
The last term leaves all incentives unchanged, with potential
$\beta\mathbf 1_{\{a_1=a_2\}}$. The three independent
equilibria are the two strict conventions (margin $\beta$) and the uniform
product. The games are nondegenerate. For masses $x,y$ on $AA,BB$ write
$o=1-x-y$. For $z\ge0$ the best equilibrium is $AA$ and
\[
 E=(\beta-z)o+2z(1-x).
\]
Indeed $W=h+\beta(x+y)+z(x-y)$ and $W^*=h+\beta+|z|$. For player-symmetric
laws $B=E$, since the best convention attains this gain for both players.

\begin{theorem}\label{thm:repairfront}
Fix $\varepsilon,L\ge0$ and a resource cap $K\in[0,\sqrt2-1]$. Set
\[
 m=(1+K)^2/4,\quad g(x)=K+(1-\sqrt{x})^2,
 D=1-12K-8\varepsilon/\beta,
\]\[ 
 r=\begin{cases}
 ((3-\sqrt D)/4)^2 & D>0,\\
 1 & D\le0 .
 \end{cases}
\]
Over equivariant $L$-Lipschitz $\mathrm{CE}_\varepsilon$ laws with $\kappa\le K$,
the minimum worst loss is
\[
 {\ \max_{0\le z\le h}\big[(\beta-z)o_z+2z(1-x_z)\big]\ } ,
\]
where $x_z=\min(r,m+Lz)$, $y_z=\min(1-x_z,g(x_z))$ and $o_z=1-x_z-y_z$.
The same value holds for public lotteries over $\mathrm{NE}_\varepsilon$.
The displayed law splits $o_z$ equally and reflects at zero. It minimizes
loss at every game simultaneously. Larger caps have the same value as
$K=\sqrt2-1$. On the full relabeling closure the result holds for
$L\ge1/\beta$.
\end{theorem}
\begin{proof}
Write $X=\max(x,y)$ and $Y=\min(x,y)$. Symmetry at zero and
Lemma~\ref{lem:cap} give $X_0=Y_0\le m$, so $X_z\le m+Lz$.
For all $z$, $Y\le g(X)$. A deviation that switches only the action of
the smaller convention, by the player facing the larger disagreement
mass on that recommendation, gains at least $\beta(o/2-Y)$. Hence
\[
 0\le 3g(X)+X-1+2\varepsilon/\beta
 =4(\sqrt X-3/4)^2-D/4 .
\]
If $D>0$, then $K<1/12$, so $\sqrt m=(1+K)/2<3/4$. Also
$\sqrt D\le1-2K$, because $1-12K-8\varepsilon/\beta\le(1-2K)^2$.
Hence $\sqrt m\le(3-\sqrt D)/4$, that is $m\le r$. The symmetric
value $X_0\le m$ satisfies the quadratic inequality and has
$\sqrt{X_0}<3/4$, so it lies on the lower side of the forbidden
interval. Continuity therefore keeps $X$ there, so $X_z\le r$.
In particular $x_0=\min(r,m)=m$ and $y_0=g(m)=m$ in the displayed law.

For $z\ge0$ placing the larger mass on $AA$ weakly raises welfare.
If $X<m$, the pair $(m,m)$ dominates both masses. Above $m$, the
welfare upper bound from $Y=\min(1-X,g(X))$ is nondecreasing in $X$
because $-1\le g'(X)\le0$ and $\beta\ge z$. This proves the lower
bound on loss. Every public lottery as specified obeys the private
constraints by conditioning on the signal. For each product component
a deviation depending on one's independent action cannot outperform
a best pure reply.

For attainability, suppress the subscript $z$ in the proposed law.
Both $x$ and $y$ meet the required probability bounds, with
$y\ge(1-\sqrt x)^2$. The product with common marginal $\sqrt{x}$ has
masses $x,(1-\sqrt{x})^2$ and two off-diagonal masses each at least
$o/2$. Its distance is $y-(1-\sqrt x)^2\le K$. Both $y$ and $o$ are
nonincreasing in $x$ since $g'\ge-1$. Thus the TV change on the positive
half equals the increase in $x$. Reflection is continuous since $y_0=m$,
giving the global Lipschitz bound. Relabelings outside this path reverse
the sign of the unilateral payoff difference for a fixed opponent action,
so the two path copies are at least $\beta$ apart, enough when $L\ge1/\beta$.

To implement the law publicly at fixed $x$, it suffices to implement
\[
 y_{\min}=\max\{(1-\sqrt x)^2,\ (1-x-2\varepsilon/\beta)/3\}
\]
and then mix with the lottery on the two conventions having probabilities
$x,1-x$. Indeed $y_{\min}\le y$ by the quadratic inequality on
$[m,r]$. For $t=\sqrt{x}\ge1/2$ the product with common marginal $t$
has regret $\beta(1-t)(2t-1)$, at most $\varepsilon$ exactly when
the first term attains the maximum. When the second strictly dominates,
$t$ lies between
$t_\pm=(3\pm\sqrt{1-8\varepsilon/\beta})/4$.
The two products with marginals $t_\pm$ each have regret $\varepsilon$,
and their diagonal pairs lie on $3y+x=1-2\varepsilon/\beta$.
Interpolate their first masses $t_\pm^2$ to $x$. Every lottery used
splits disagreement equally. Finally, even without a resource constraint
one has $X_0\le1/2$, $Y\le1-X$ and $X_z\le1/2+Lz$.
These bounds are attained by the formula at $K=\sqrt2-1$.
\end{proof}

\begin{corollary}\label{cor:repairjump}
Take $h=\beta$, $\varepsilon=0$ and $L\ge7/\beta$. For $K<1/12$
the value is $2\beta(1-r)$, tending to $7\beta/8$ from above.
At $K=1/12$ it falls to $119\beta/288$.
\end{corollary}
\begin{proof}
Below the threshold $r\le9/16$ is reached by time $\beta/7$.
Before then $o\le1/2$ and $y\le x$ give $E\le\beta/2+z$.
Afterwards $E$ increases to its endpoint value. At the threshold,
while $o>0$ one has $o'\le-2L/13$, since $\sqrt m=13/24$.
Then $E'=1-x+y-2Lz+(\beta-z)o'\le0$.
After $o$ vanishes $E\le 1/(2L)$ by maximizing $2z(1-Lz)$
until saturation, and the maximum is $E(0)=\beta(1-2m)$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=27cm,y=2.45cm,font=\small]
\foreach \y in {0,.5,1,1.5}{
 \draw[black!13] (0,\y)--(.42,\y);
 \node[left] at (0,\y) {$\y$};
}
\draw (0,1.58)--(0,0)--(.42,0);
\foreach \x in {0,.2,.3,.4}{\draw(\x,0)--(\x,-.03)node[below]{$\x$};}
\draw[gray,densely dashed] (.083333,0)--(.083333,1.58);
\node[below,gray] at (.083333,-.015) {$1/12$};
\draw[line width=1.1pt,domain=0:1,samples=65,variable=\p]
 plot ({(1-\p*\p)/12},{2*(1-((3-\p)/4)^2)});
\draw[line width=1.1pt,domain=.083333:.4142136,samples=160,variable=\p]
 plot (\p,{max(1-(1+\p)^2/2,(1-(1+\p)^2/4)^2/14)});
\draw[fill=white,line width=1pt] (.083333,.875) circle(2pt);
\fill (.083333,.4131944) circle(2pt);
\node[right] at (.087,.89) {$7/8$ \ (left limit)};
\node[above right] at (.086,.41) {$119/288$};
\node[above] at (.24,1.45) {Worst loss divided by $\beta$};
\node[below] at (.235,-.26) {Permitted distance $K$ from independence};
\end{tikzpicture}
\caption{Public lotteries on exact equilibria, $h=\beta$ and $L\beta=7$.
At $K=1/12$ the two feasible ranges of the larger convention mass meet.
The open point is excluded. For larger $K$, the same derivative estimate
as in Corollary~\ref{cor:repairjump} bounds the loss while $o>0$ by
its initial value. The remaining parabola gives the plotted normalized
maximum $\max\{1-2m,(1-m)^2/14\}$, since before $o$ vanishes the
parabola is a lower bound on actual loss.}
\end{figure}

With continuity dropped one may choose the better pure convention
away from zero and the optimal symmetric law at zero, giving exactly
$\beta(1-2m)$. In contrast, a Hausdorff-continuous nonempty subset of
the three exact independent equilibria is constant, since its range
is finite. Under equivariance its best worst-member loss is
$\min(2h,\beta/2+h)$, by choosing both conventions or just the uniform
product. Keeping both achieves zero best-member loss. No lottery is
implied by a set.

\subsection{A common-payoff extension to every number of players}
For $n\ge2$ let the only nonzero common payoffs be $\beta+z$ at $A^n$
and $\beta-z$ at $B^n$, where $|z|\le h\le\beta/2$, $h>0$ and
$\beta+h\le1$. Both conventions are strict with margin at least $\beta-h$.
Here $B=E$. Define
\[
 T=(9/16)^{1/n},\quad 0\le\xi\le\min\{1/32,(1-T)^n\},\qquad
 m=(1-\xi)/2,\quad K=m-(1-m^{1/n})^n .
\]
\begin{theorem}\label{thm:repairn}
For $L\ge3/\beta$, equivariant $L$-Lipschitz laws with $\kappa\le K$
have minimum worst loss
\[
 F=\max\{\beta\xi,\ \max_{0\le z\le h} z(1+\xi-2Lz)\}.
\]
Public lotteries over exact equilibria attain this unrestricted-law
bound, also on the relabeling closure. Without equivariance the lower bound
$\min(h,F)$ still holds.
\end{theorem}
\begin{proof}
Write $x,y,o$ for the two unanimous masses and their remaining mass.
The same loss formula holds on the positive half. At zero $x=y\le m$
by Lemma~\ref{lem:cap}, yielding the first term. Then $x_z\le m+Lz$
gives the second. Without symmetry, loss below $h$ forces opposite
signs of $x-y$ at the endpoints, hence a tie at some $z_0$ with loss
at least $\beta\xi+|z_0|$. This dominates the second expression up to
$|z_0|$, and moving outward from $z_0$ gives the same Lipschitz bound
on the favored mass beyond $|z_0|$.

For $z\ge0$ set $x=\min(1,m+Lz)$, $t=x^{1/n}$,
$g(x)=K+(1-t)^n$, $y=\min(1-x,g(x))$. Reflect on the other half.
The remaining mass $o$ is distributed according to $\mu_z$, the
fully mixed equilibrium law conditional on disagreement. Its common
first-action probability $p$ before conditioning satisfies
$(p/(1-p))^{n-1}=(\beta-z)/(\beta+z)$ by indifference.
Since $t>2/3$, $-g'=((1-t)/t)^{n-1}\le1/2$.
Thus $o$ starts at $\xi$ and falls to zero by $x=m+2\xi\le9/16$.
While $o>0$, every disagreement mass of the product with marginal $t$
is at least $(1-T)^n\ge o$. As $y\ge(1-t)^n$ the product distance is
$y-(1-t)^n\le K$, also when $o=0$.

Since $1/4\le p\le3/4$, disagreement has probability at least
$2p(1-p)\ge3/8$. The required public weight on the mixed equilibrium
is at most $8\xi/3$. Both unanimous masses exceed this while $o>0$,
since $x\ge m$ and $y\ge1-9/16-\xi$. Fill the remainder with the
pure conventions. For a disagreement profile $a$,
\[
 |(\log\mu_z(a))'|\le n\,|(\log(p/(1-p)))'|
 \le 16/(3\beta),
\]
because the score in log odds is the number of $A$ actions minus
its conditional mean. Thus each $o\mu_z(a)$ decreases while positive,
as $o'\le-L/2$. Only $x$ increases, proving the TV bound. Distinct
relabeled pairs of conventions are disjoint and at least $\beta-h$
apart in game distance. Finally while $o>0$,
$E'\le1-2Lz-(\beta-z)L/2\le0$. Once $o=0$ the loss equals
$[z(1+\xi-2Lz)]_+$, as required.
\end{proof}

\section{Near-clones on reduced games}\label{sec:clone}
For a profile expansion with surjections $c_i:A'_i\to A_i$, write $c_\#$
for summation of marginal probabilities over fibers. An exact expansion has
$u_i'(a')=u_i(c(a'))$. A $\delta$-expansion allows absolute error at most
$\delta$ in each entry. The same symbols on sets mean images, with distances
measured by the Hausdorff metric $d_{\rm H}$ from $d_X$. At zero error,
payoffs and regret agree under projection since all deviations have lifts.
At positive error the changes are at most $\delta$ and $2\delta$ respectively.
For a mixed redundant action one may instead attach to each new action a
probability on old actions, retaining all original pure actions. If every
new payoff vector is the original expectation under the product of these
kernels, multilinearity gives the same projected payoffs. Deviations are
convex combinations of old deviations and all pure deviations remain,
so regret is preserved too.

The exact reduced game identifies two actions of one player only if their
\emph{entire payoff vectors} coincide at every opponents' tuple. One may
reduce all players at once since substitutions preserve every entry.
A point rule equivariant under all action labels must split mass equally on
identical labels. Expanding one of $k$ identical actions to $m$ copies then
changes its merged raw mass from $1/k$ to $m/(m+k-1)$, as in Atashbar
(2026a, \S11.3). Below the compared base actions always differ by a fixed
payoff amount. We compare projected sets without requiring every pair of
their members to match.

\begin{theorem}[Sharp Hausdorff defect with separated base actions]\label{thm:clones}
Use the two-player coordination path of Theorem~\ref{thm:repairfront}
with $h=\beta\le1/3$ and denote the games by $G_z$. Fix
\[
 0<\varepsilon<\beta/8,\quad
 \ell=\frac{1-\sqrt{1-8\varepsilon/\beta}}2,\quad
 0<\tau<\frac{\beta}{2}(1-\ell^2),\qquad
 a=\max\{1-\ell,\sqrt{[1-2\tau/\beta]_+}\}.
\]
Take $\delta_0<\min(\varepsilon/2,\tau/2,\beta/4)$ positive.
The domain comprises all normalized $\delta_0$-expansions of these
games, including the base games, with arbitrary finite multiplicities
and relabelings. Require nonempty compact $F(H)$ all of whose members
satisfy $R\le\varepsilon$ and $E\le\tau$ in their own game. Set
\[
 I_\delta(F)=
 \sup_{z,H,c}\ d_{\rm H}(c_\# F(H),F(G_z)),
\]
where $c$ ranges over \emph{every} proper expansion map to the indicated
base with entry error at most $\delta$, $0<\delta\le\delta_0$.
Then
\[
 \inf_F\lim_{\delta\downarrow0} I_\delta(F)=a .
\]
The lower bound holds even testing only expansions with all labels
strategically distinct and imposing neither symmetry nor exact invariance.
An attaining correspondence is equivariant, upper hemicontinuous at each
fixed format and exactly invariant under all exact clone projections.
\end{theorem}

\begin{proof}
Write $p,q$ for probabilities of $A$, $s=p+q-1$ and $t=p-q$.
By flipping the second player's action in Section~\ref{sec:joint}, or by
direct calculation, we have
\[
 R=\frac{\beta}2(|s|+|t|)(1-|s|+|t|),\quad
 E=\frac\beta2(1-s^2+t^2)+|z|-zs .
\]
In particular $|s|$ belongs to $[0,\ell]\cup[1-\ell,1]$.
The low interval violates the loss cap, and every admissible profile has
$|s|\ge a$. At $z=\beta$ only positive signs occur and at $-\beta$
only negative signs occur. Consequently, for every $\delta>0$ two points
$z,z'$ within $\delta/2$ have different sets of admissible signs
\emph{returned by $F$}, by subdividing the interval.

Duplicate an action and perturb the resulting table generically by less
than $\delta/2$ in the normalized cube so no two labels are identical
as payoff vectors. This is possible since finitely many proper equality
subspaces have empty interior. Use the same merging map from this game
to both base games. Some sign is present in one returned set and absent
in the other. For its member, either every projected output lacks the sign,
or some projected output has that weak sign and is compared to the
opposite set. To get the full distance, observe that for all projected
outputs the constraints in the first base hold with
$R\le\varepsilon+2\delta$ and $E\le\tau+2\delta$
\emph{provided the perturbed best Nash welfare stays high}.
For a general perturbation the latter deserves care. Choose the perturbation
so that one prescribed lift of the best convention remains a pure
equilibrium. In the original exact lift the only ties for deviations are
duplicates. Lower their payoffs at those deviations slightly, taking the
favored cell in the interior if necessary. All other deviations have gap
$\beta$. These strict inequalities persist on an open set of generic
perturbations. Thus the best Nash welfare at the perturbed game is at
least $W^*(G_z)-\delta$. The estimates follow by projection.
For small $\delta$ the strict cutoff on $\tau$ still excludes the low interval.
Projected magnitudes therefore exceed or equal $a_\delta$, defined by
replacing $\varepsilon,\tau$ by $\varepsilon+2\delta,\tau+2\delta$ in $a$.
Opposite signs cost at least $(a+a_\delta)/2$ in $d_X$ because $s$ is
$2$-Lipschitz. Passing to the limit proves necessity.

For sufficiency, for each game $H$ minimize the entry error over all
base parameters $w$ and all surjections to the binary lists. Denote
the minimum by $d$. For any minimizing description put
\[
 l_d=\frac{1-\sqrt{1-8(\varepsilon-2d)/\beta}}2,\qquad
 A_d(u)=\max\left\{1-l_d,\
 \sqrt{\left[1-\frac{2(\tau-2d-u)}{\beta}\right]_+}\ \right\}\wedge1 .
\]
Report both players' $A$ probabilities equal to
$(1+\operatorname{sgn}(w)A_d(|w|))/2$, taking \emph{both} signs at
zero. Return the union of all lifts over all minimizers. This is nonempty
and compact. At the fitted base $R\le\varepsilon-2d$ since
$A_d\ge1-l_d$. The loss is at most $\tau-2d$, by direct substitution
before clipping and zero after clipping. In the expanded game $W^*$
cannot exceed the maximum cell welfare, which is at most the fitted
base optimum plus $d$. The predicted welfare changes by at most $d$,
so the two original constraints hold.

Here is why no choice of a hidden matching is needed. In any description
of error at most $\delta_0$, two actions in the same fiber have own payoff
differences at most $2\delta_0$ against each opposing action. Different
fibers have differences at least $\beta-2\delta_0$, since the externality
does not depend on the player's own action. Thus the partition is
determined by the table. Which pairs coordinate is read from the strict
ordering of the two fibers' own payoffs against an opposing action.
The only possible ambiguity is simultaneous reversal, included in the
construction. Exact cloning cannot split the identified fibers, alter
the minimizing errors or change the possible class masses. All splits
are admitted, so exact projection equality holds, also for a base that
itself has repeated labels. Finite choices of maps, compact parameter
sets, continuity of the minimum error and inclusion of both signs at
zero give a closed graph at fixed format by taking subsequences. This
implies upper hemicontinuity since the output space is compact.

Finally, for an arbitrary comparison of error at most $\delta$, align
the fitted description with the comparison using the preceding partition.
Then $d\le\delta$ and $|w-z|\le 2\delta$. If the parameters stay away
from zero their signs coincide for small $\delta$ and projected masses
converge uniformly to the base masses. If they tend to zero, every
magnitude tends to $A_0(0)=a$ and the greatest limiting distance between
any two sign choices is $a$. Taking subsequences of the bounded parameters
makes this argument uniform even with unbounded multiplicities. This
proves the matching upper bound.
\end{proof}

For instance, take $\beta=1/3$, $\varepsilon=1/32$ and $\tau=1/10$.
Then $\ell=1/4$, the defect is $3/4$, and each base action changes its
owner's payoff by $1/3$ at every opposing pure action. The jump survives
after all exact duplicates are removed. The lower bound construction is
a forced change of convention along nearby reduced games, so it also
exposes a continuity obstruction. It makes no claim of instability
specific to the number of copies. At the tied base an equivariant
singleton would already fail the efficiency cap. Allowing a set avoids
that pointwise failure but cannot remove the uniform defect.

\paragraph{Two positive controls.}
If all games in a base class have a strictly dominant profile with
common margin $\Delta>0$, every $\delta$-expansion with $2\delta<\Delta$
has all equilibria concentrated on the winning fibers, by strict
domination of all other labels. Thus the full Nash correspondence has
zero projected defect there. More generally, for any game $H$ within
$\delta$ of an expansion of $G$ one has
\[
 c_\#\NE_\varepsilon(H)\subseteq\NE_{\varepsilon+2\delta}(G),\qquad
 \NE_\varepsilon(G)\subseteq c_\#\NE_{\varepsilon+2\delta}(H).
\]
The first assertion uses projection and the second any lift. These are
inclusions with slack, not same-tolerance Hausdorff continuity. No
transitive equivalence relation on approximate copies is assumed.

\section{Recovery on general games and on regular domains}\label{sec:recovery}

\subsection{A public construction on the full general-sum cube}

The conventional private benchmark is worth checking. For $\varepsilon>0$
the $\CE_\varepsilon$ constraints are finitely many linear inequalities on
the law. Any product Nash law has strict incentive slack relative to
$\varepsilon$. If $G_j\to G$ and a law is feasible at $G$, mix it with a
Nash law at $G$ using any positive weight. The result remains feasible at
all sufficiently late $G_j$. Letting the weight decrease to zero by a
diagonal choice proves lower hemicontinuity. The graph is closed by
continuity of every gain. Maximizing $W-\lambda\|q\|_2^2$ for $\lambda>0$
therefore gives a continuous unique optimizer by compactness and strict
concavity. It is equivariant and loses at most $\lambda$ relative to the
best feasible welfare, since $\|q\|_2^2\le1$. This argument imposes no
conditional public incentive constraint.

\begin{theorem}[Public forecasts with a quantitative modulus]\label{thm:grid}
For any fixed finite format, write $D=nN$ for the number of payoff entries.
For every integer $j\ge1$ there is an equivariant forecast on the entire
normalized cube of general-sum games, Lipschitz with constant at most $Dj$
in joint TV, implemented by public lotteries satisfying
\[
 \text{every realized profile has } R\le 4/j,\qquad
 \text{every realized profile has } E\le2/j.
\]
Its law is in $\CE_{4/j}$, and at most $N$ signals suffice at any game.
If the game has a strictly dominant profile with margin greater than $4/j$,
that profile is played surely. The inverse-linear rate as a function of
the Lipschitz budget cannot be improved in general, even for binary actions.
\end{theorem}
\begin{proof}
At each vertex $v$ of the regular mesh of width $1/j$ in the payoff cube,
maximize $W(H,x)$ over all games $H$ in the cube within $1/j$ of $v$
and all $x\in\NE(H)$. The feasible set is nonempty and compact by Nash
existence and continuity of regret. Store one maximizing product profile.
At $G$, round each coordinate independently to its adjacent mesh points
with probabilities making the rounding unbiased. Output the stored
product indexed by this public vertex. For every possible vertex, $G$
itself was available in the maximization, so the stored welfare in $H$
is at least $W^*(G)$. Since $d(G,H)\le2/j$, the forecast satisfies both
bounds, including when $W^*$ jumps. This maximization over nearby games
is essential to the proof.

In one coordinate the rounding law has TV slope $j$ on each interval,
hence global constant $j$ by addition along the line. Coupling coordinates
bounds the overall TV constant by $Dj$, which cannot increase under the
fixed kernel of stored outcomes. Uniformly randomize over the finite
relabeling group before applying this rule and undo the chosen relabeling.
Each conditional forecast still satisfies the two bounds, and the averaged
law is equivariant and retains the modulus. The CE conclusion follows by
conditioning. Carathéodory's theorem on the joint simplex compresses the
mixture to $N$ terms among its own product components. Only the induced
action law must vary continuously. Dominance with the stated margin persists
strictly at every stored game used, proving exact recovery.

For the lower rate use two binary players, each receiving $1/2+t$ for
choosing the first action and $1/2-t$ otherwise, independently of the
opponent. At $\pm t$ the first-action marginal of each player changes by
at most $2Lt$. Each player's two expected regrets sum to at least
$2t(1-2Lt)$. The same bound holds for the sum of the two average welfare
losses. Thus at $t=1/(4L)$, for $L\ge1/2$, worst welfare loss and worst
CE regret are each at least $1/(8L)$. A conditional regret cap must at
least cover this CE lower bound. The clipped first-action probability
$[1/2+Lt]_{[0,1]}$ attains the bound for the marginal metric on products.
For the joint metric put these same probabilities on the two unanimous
outcomes. This attains the welfare and CE bounds but need not attain the
conditional bound. The general upper rate follows with $j=\lfloor L/D\rfloor$
for $L\ge D$.
\end{proof}

This construction is an existence proof, with no polynomial running-time
claim. It also gives the usual zero-sum control in the normalized
constant-sum convention $u_2=1-u_1$. Use a mesh of row payoffs alone
and store a saddle point at each vertex. At a game receiving weight from
a vertex, its row strategy guarantees at least the current value minus
$2/j$ and its column strategy holds row payoff below that value plus
$2/j$, by the minimax theorem and the payoff distance. Averaging the
two security strategies separately preserves those inequalities, so
the resulting independent rule has regret at most $4/j$ and a finite
Lipschitz bound. Its average welfare is always $1/2$.

\subsection{What nondegeneracy removes}

A bimatrix game is nondegenerate if no mixed strategy of support size
$k$ has more than $k$ pure best replies. We give the details because the
distinction between a pure regret barrier and a welfare barrier matters.

\begin{proposition}[Selection by supports]\label{prop:support}
On a connected set of nondegenerate bimatrix games the list of equilibrium
support pairs is constant. Each pair gives a single continuous equilibrium
branch. On a compact such set $D$ the branches are Lipschitz. In particular
$C(D)=0$, and as $\varepsilon\downarrow0$ the best worst loss among
continuous $\varepsilon$-Nash product forecasts tends to
\[
 \min_{\text{support pairs }s}\ \max_{G\in D} E(G,x^s(G)).
\]
This statement imposes no equivariance.
\end{proposition}
\begin{proof}
Best-response counting in both directions forces equal support sizes
and strict inequalities for every outside action. For a proposed equilibrium
support, each marginal solves a square linear system consisting of
opponent indifferences and normalization. If singular at a solution,
move along a nonzero kernel vector until the first boundary of positivity
or an outside tie. Such a boundary exists by boundedness of the simplex.
At that point there are too many best replies for the remaining support.
Thus both systems are invertible. Their solutions and strict inequalities
persist locally. Conversely, if a pair occurs along a sequence approaching
an admissible game, compactness gives a limiting equilibrium. The listed
actions all remain best replies, so shrinking either support would
contradict nondegeneracy. Each pair therefore occurs on an open and
closed relative subset. The rational inverse formulas are Lipschitz on
a compact domain where denominators stay away from zero.

On compact $D$ the finitely many branches have positive mutual
separation if there is more than one. Choose $\gamma>0$ less than a third
of this separation, or arbitrary if there is one branch. The minimum
of $R$ outside their open $\gamma$-tubes is strictly positive by compactness
if that complement is nonempty. Below this regret a continuous forecast
must stay within a single tube by connectedness. Its welfare differs
from that branch by at most $2\gamma$ via coupling. Let $\gamma$ decrease
to zero and use exact branches for the reverse bound.
\end{proof}

More generally on any compact domain of fixed format with convex Nash
values, arbitrarily low continuous regret follows from the closed graph.
For each center choose an open relative ball of radius below $\varepsilon/8$
on which all equilibria lie within $\varepsilon/(8n)$ of the center's
Nash set in $d_X$. Otherwise compactness produces a contradicting limit.
Cover by finitely many concentric balls of one third the radii. Blend
chosen center equilibria with normalized positive distances to the
boundaries of these smaller metric balls, using weights
$[r_j/3-d(G,G_j)]_+$. The largest active original ball contains all
active centers by the triangle inequality. The blend is therefore
within $\varepsilon/(8n)$ of its convex Nash set. The regret estimate
in Section~\ref{sec:model} gives regret below $\varepsilon$.
This is the convex approximation argument of Cellina's selection
theorem (Cellina, 1969), also used in Atashbar (2026a). The interval in Section~\ref{sec:joint} shows exactly
how substantial efficiency losses can survive even when $C(D)=0$.

\subsection{How close to a product must the worst law be?}

The signal result has a useful implication when the population grows.
Let $H_*=1-\max_{q\in\Delta(A)}\kappa(q)$, the smallest overlap a
law can have with its best product approximation. Proposition~\ref{prop:maxkappa}
is exact for two players. The following bounds give the exponential
rate for large populations. Write $d_0=\sum_i m_i$, $m=\max_i m_i$ and
$K=\lceil\sqrt N\rceil$.
\begin{proposition}\label{prop:Hstar}
With $\mathrm e=\exp(1)$,
\[
 N^{-1/2}\le H_*\le
 \frac{4\mathrm e(\mathrm e-1)+1+d_0\log(1+nm)}{K}.
\]
Thus for a fixed common number $m\ge2$ of actions, the extreme overlap
is $m^{-n/2+o(n)}$.
\end{proposition}
\begin{proof}
For any law with largest mass $p$, a pure atom overlaps it by $p$ and
the uniform product overlaps by at least $1/(Np)$, since
$\min(q_a,1/N)\ge q_a/(Np)$. For the other direction sample $K$
uniform cells $A_j$ independently with replacement and form their
empirical law. Round every coordinate of every marginal of a comparison
product \emph{up} to the next multiple of $1/(nm_i)$, keeping grid values.
Each resulting product array $Q$ dominates the original and has total
mass at most $(1+1/n)^n\le\mathrm e$. There are at most
$(1+nm)^{d_0}$ arrays. For fixed $Q$ put
$Y_j=\min(1,KQ(A_j))$. The overlap with the original product is at most
$K^{-1}\sum_j Y_j$, even with repeated cells. Moreover
$\sum_j\mathbb E Y_j\le K^2\mathrm e/N\le4\mathrm e$.
By independence and $\exp(y)\le1+(\mathrm e-1)y$ on $[0,1]$,
$\mathbb E\exp(\sum_j Y_j)\le\exp(4\mathrm e(\mathrm e-1))$.
The exponential Markov inequality and a union bound give positive
probability that all sums are below the displayed numerator. This
establishes existence of a law with the required overlap.
\end{proof}

\paragraph{Interpretation.}
A welfare-maximizing convention exists in every common-payoff game.
Continuity forces an independent forecast to give up some of its value
even when incentives are unrestricted. If arbitrarily small uniform
welfare loss is essential, Lemma~\ref{lem:force} requires the range of
outcome forecasts to approach every joint law. The public construction
shows exactly how many signals this requires at high accuracy, while
Proposition~\ref{prop:Hstar} shows how far some of those outcomes must lie from
independence. These are different prices of the same permission to
coordinate actions.

\section{Explicit thresholds on full payoff cubes}\label{sec:twoall}
\subsection{The binary bimatrix cube}
Let $D$ be the full normalized $2\times2$ general-sum cube. Write
$p_i$ for the probability of action one and $g_i(G,p_{-i})$ for the payoff
of one minus that of zero against the other player's mixture. Define
\[
 s(z)=\min(1,Lz),\qquad u(z)=s(z)+z(1-s(z)),\qquad
 c_L=\max_{0\le z\le1}\frac{(1-s(z))u(z)}2.
\]
\begin{theorem}[Full binary regret threshold]\label{thm:fullbinary}
For every finite $L\ge0$, $C_L(D)=c_L$, attained with exact equivariance.
Consequently the joint welfare frontier is infinite below this threshold
and finite at and above it for every equivariance budget.
With continuity alone, for every $\eta\ge0$,
\[
 \Phi_D^{\,c}(\varepsilon,\eta)=
 \begin{cases}
 +\infty&\varepsilon\le1/8,\\
 1/2&\varepsilon>1/8.
 \end{cases}
\]
The finite value is attained by an equivariant $1/2$-H\"older rule.
\end{theorem}

\begin{proof}
For the lower bound use the two-player majority path in Atashbar (2026a,
\S11). At $z\ge0$ matching the opponent pays $1-z$ and action one pays
an additional $z$. Reverse the action names at $-z$. Opposite tables at
$\pm z$ are distance $z$ apart. At $+z$ the gain against probability $p$
is $z+(1-z)(2p-1)$, with the symmetric formula at $-z$.
Fix $s=s(z)<1$ and set $r=(1-s)/2$. If at $-z$ both probabilities
were below $r$ and at $z$ both above $1-r$, the movement would exceed
$Lz$. Otherwise, going outward on one side, either an endpoint has
regret at least $r$ or the largest disfavored probability crosses $r$.
At that crossing the opponent also uses the disfavored action with
probability at most $r$, so regret is at least $r[z+(1-z)s]$.
Maximize over $z$. The strict $1/8$ obstruction without a slope bound
follows by taking $r=1/4$ at the center. If the largest probability of
one there exceeds $r$, there is a negative crossing or an endpoint
loss. Otherwise the largest probability of zero exceeds $r$, giving
the same argument on the positive side. The nonzero crossing date
makes the regret strictly exceed $1/8$.

For the upper bound consider the compact convex set of equivariant
$L$-Lipschitz product rules in the sup norm, nonempty by the uniform
rule. Compactness follows by Arzel\`a--Ascoli.
For a candidate rule $y$ temporarily fix opponents' play at $y_{-i}(G)$.
Write $g_G$ for $i$'s gain. The probabilities with regret at most
$c_L>0$ form an interval $[l_G,h_G]$ where $l_G=[1-c_L/g_G]_+$ for
$g_G>0$ and zero otherwise, and $h_G=\min(1,c_L/(-g_G))$ for $g_G<0$
and one otherwise. These endpoints depend continuously on the gain.

If $d(G,H)=z$, couple the opponent's actions maximally.
With mismatch probability at most $s(z)$, each pure expected payoff
changes by at most $u(z)$, hence $|g_G-g_H|\le2u(z)$.
We claim $l_G-h_H\le Lz$. Only $l_G>0$, $h_H<1$ and $s(z)<1$
require examination. In that case
\[
 l_G-h_H
 =1-c_L\left(\frac1{g_G}+\frac1{-g_H}\right)
 \le1-\frac{4c_L}{g_G-g_H}
 \le1-\frac{2c_L}{u(z)}\le s(z).
\]
Thus the functions
\[
 a(G)=\sup_H(l_H-Ld(G,H)),\qquad b(G)=\inf_H(h_H+Ld(G,H))
\]
are $L$-Lipschitz and satisfy $l_G\le a(G)\le b(G)\le h_G$ by the
triangle inequality. Take their midpoint for each player. The resulting
map on the candidate rules is continuous in the sup norm, since the
gain and interval endpoints vary uniformly continuously and the envelope
operators are nonexpansive. It preserves equivariance since flipping
the player's actions exchanges the two envelopes under complementation.
Schauder's fixed-point theorem gives a rule in its own regret intervals.
This proves the finite-slope identity.

For the continuity assertion choose $0<\delta\le1$ and solve
\[
 2p_i-1=h(g_i(G,p_{-i})),\qquad h(v)=\frac{v}{1+\delta|v|}.
\]
The associated self-map of the strategy square is continuous, hence has
a fixed point. If two profiles differ by sup distance $a>0$, the gains
differ by at most $2a$ and $h$ strictly decreases nonzero distances,
so the map strictly decreases this distance. Uniqueness gives
equivariance and continuity by compactness. More quantitatively, for
an input interval of length $b$, the change in $h$ is at most
$b/(1+\delta b/2)$ since its derivative is even and decreases in
absolute argument. For fixed points at games of distance $z$, therefore,
$a\le(a+z)/(1+\delta(a+z))$, so $a\le\sqrt{z/\delta}$.

Putting $v=|g_i|$, the regret $v(1-h(v))/2$ is at most
$v(1-v)/2+\delta/2\le1/8+\delta/2$. For any pure outcome, rename
its actions one and write $p_i,g_i$ in this orientation. The individual
payoff improvement over the fixed point is at most
$(1-p_{-i})+(1-p_i)g_i$, by first replacing the opponent's random action
in the pure deviation payoff. Averaging bounds the welfare improvement by
the mean of $(1-p_i)(1+g_i)$. For every $-1\le g\le1$,
$(1-h(g))(1+g)\le1$, directly using $\delta\le1$.
Thus even the best pure welfare is within $1/2$. Choose $\delta$
small enough and apply Theorem~\ref{thm:global} for the matching lower bound.
\end{proof}

\subsection{Simultaneous optimality at every finite slope}

The same rule can attain the separate regret and welfare minima, even
though the two lower bounds use different paths.
\begin{theorem}[Full binary joint frontier, computer-assisted]\label{thm:binaryjoint}
For the full normalized $2\times2$ payoff cube, every $0\le L<\infty$
and every $\eta\ge0$, define
\[
 b_L=\max_{0\le z\le1}\left\{\frac{1-s(z)^2}{2}
                  +\frac{z(1-s(z))^2}{4}\right\}.
\]
Then
\[
 \Phi_D(\varepsilon,\eta,L)=
 \begin{cases}
 +\infty & \varepsilon<c_L,\\
 b_L & \varepsilon\ge c_L .
 \end{cases}
\]
The finite value is attained with exact equivariance. As $L\to\infty$,
$b_L=1/2+1/(32L^2)+O(L^{-3})$.
\end{theorem}

\begin{proof}
For the welfare lower bound use common payoffs on a diagonal path.
At $+z$ the two diagonal payoffs are $1,1-z$, and the off-diagonal
payoffs vanish. At $-z$ reverse the diagonal. Fix $s=s(z)<1$ and put
$r=(1+s)/2$. At one of these games the mean probability of the favored
action across players is at most $r$, since their individual movements
are bounded by $s$. Follow that side outward. Either the endpoint has
mean at most $r$, giving welfare at most $r^2$, or the mean equals $r$
at some parameter of magnitude $z'\ge z$. Both diagonal product
probabilities are then bounded above by the corresponding arithmetic
means squared. Welfare is at most $r^2+(1-z')(1-r)^2$.
Thus the loss is at least $1-r^2-(1-z)(1-r)^2$. Maximize over $z$.
For the expansion, set $s=Lz\le1$ and bound the excess above $1/2$
by $s/(4L)-s^2/2$. The choice $s=1/(4L)$ matches this bound's
maximum up to $O(L^{-3})$.

For the simultaneous upper bound use the fixed-point construction of
Theorem~\ref{thm:fullbinary}. In a player's table call a target action
$a$ and the opponent's target action $b$. Let $p$ be the probability
of $a$ being chosen, $x$ the opponent's candidate probability of $b$,
$g$ the payoff gain of $a$ over its alternative against this candidate,
and $D_b=u_i(a,b)-u_i(a,\bar b)$, where a bar denotes the other action.
In addition to regret, impose for every target cell
\begin{equation}\label{eq:binaryalloc}
 (1-p)(1+g)\le b_L+(1-x)(1-D_b).
\end{equation}
At a fixed point this gives
$(1-p)g+(1-x)D_b\le b_L+p-x$. The left side is the payoff gain
of moving to the target cell. Averaging over players cancels $p-x$.
The intervals have continuous endpoints since $b_L>0$, using a vacuous
constraint if $1+g=0$. Their construction respects every relabeling.

It remains to check pairwise consistency. Take games $G,H$ at distance
$z$ and opposing target actions of the same player. Write $M_G,M_H$
for the upper bounds on the respective missing probabilities $1-p$.
For regret this is $c_L/g$ when $g>0$, and for welfare it is the
right side of \eqref{eq:binaryalloc} divided by $1+g$ when positive.
Ignore vacuous constraints. We need
\begin{equation}\label{eq:binarypair}
 M_G+M_H\ge1-s,\qquad s=Lz<1.
\end{equation}
The case $G=H$ is included. Assume both ratios are strictly below one.
The regret--regret case is already proved. Opponent probabilities lie
in $[P,U]$ with $U=\min(1,(1+L)/2)$ and $P=1-U$, by comparison with
the constant half-payoff game, whose output is uniform.

Hold the opponent mixtures fixed. For each target row with entry $v$
in its own game minimize the same entry in the other game to $(v-z)_+$.
This only decreases the other ratio. In a welfare row, reduce the
off-target entry to zero, updating its copy in the other game.
The numerator and denominator fall by the same amount, so this ratio
also weakly decreases. Raise any remaining target-row entry below $z$
to $z$, except for off-target entries just set to zero. Its copy stays
zero and the ratio weakly decreases. These operations are bounds on
the scalar ratios and require no change to the candidate rule.

\emph{Two welfare constraints.}
Call the target payoffs $1-u,1-v$ with $0\le u,v\le1-z$ and target
column probabilities $x,y$. For different columns the sum of denominators is
\[
 2(x+y)+(2-x-y)z+(1-x-y)(u+v)\le2(1+s)+(1-s)z,
\]
by monotonicity in $x+y\le1+s$. For the same column the sum is
\[
 2+z(x+y)+(x-y)(v-u)\le2+z(1+L)+s(1-2z)_+
 \le2(1+s)+(1-s)z,
\]
using $x+y\le 2U-|x-y|$ and $|x-y|\le s$.
Since each numerator is at least $b_L$, the reciprocal sum bound gives
\eqref{eq:binarypair} by the definition of $b_L$.

\emph{One constraint of each kind.}
Use regret at $G$, welfare at $H$, and write $x,y$ for the probabilities
at $G,H$ of the welfare target column. Write the regret row at $G$ as
$(a,c)$ and the welfare row at $H$ as $(v,0)$, target column first.
Then $a,c,v\in[z,1]$ and, writing $w=v-a$, the gains are
\[
 g=x(z-w)+(1-x)c,\qquad h=yw-(1-y)c+z .
\]
Discarding the nonnegative correction in the welfare numerator, it
suffices to show
\begin{equation}\label{eq:mixedtarget}
 \frac{c_L}{g}+\frac{b_L}{1+h}\ge 1-s .
\end{equation}
Here $g>0$, $1+h>0$. Since $c_L\ge1/8$, $b_L\ge1/2$, only $s<5/8$
needs checking.

For $L\le7/20$ let $\alpha=1-z$ and
$\kappa=\min\{1,P(2+1/(1+U))\}$. Then
\[
 2-g-(1+h)/(1+U)\ge\kappa\alpha .
\]
Indeed set $w=\alpha(2e-1)$, $c=1-\alpha f$ with $e,f\in[0,1]$.
The left side equals
\[
 \frac{U-y}{1+U}+\alpha\left[2xe+(1-x)f+
 \frac{2y(1-e)+(1-y)(1-f)}{1+U}\right].
\]
Multiply its first term by $\alpha$ for a lower bound. Minimizing the
resulting coefficient of $\alpha$ at the corners in $x,y,e,f$ gives
$\kappa$. In fact minimizing over $e,f$ gives
$(U-y)/(1+U)+2\min(x,y/(1+U))+\min(1-x,(1-y)/(1+U))$,
whose four corner values are at least $\kappa$.
At $z=1$ the defining maxima give $c_L\ge P$, $b_L\ge P(1+U)$.
Thus the left side of \eqref{eq:mixedtarget} is at least
$4P/(2-\kappa\alpha)\ge2P+P\kappa\alpha$ by Cauchy--Schwarz.
This suffices for $L\le3/10$ since $P\kappa\ge L$ there.

For all remaining $L$ use lower bounds $C\le c_L$, $B\le b_L$ given by
\[
 C=\begin{cases}(1-L)/2&L\le1/2,\\
 1/8+1/(16L)&L\ge1/2,\end{cases}
 \qquad B=(1-t^2)/2+t(1-t)^2/(4L),\qquad t=1/(4+4L)
\]
by evaluating the maxima at $z=1$ or $1/(2L)$, and at $z=t/L\le1$
(valid since $L\ge3/10>(\sqrt2-1)/2$), respectively.
On $3/10\le L\le7/20$ the previous denominator bound and
Cauchy--Schwarz suffice by the polynomial check below with
$(a_0,f_0,B_0)=(2-\kappa\alpha,1,B/(1+U))$.

Suppose $L\ge7/20$. In this range $U>s$. The sum
$J=g+h=z(1+x)+(y-x)(w+c)$ leads to the following list of bounds.
At least one of the next three pairs satisfies $1+h\le a_0-f_0g$,
unless the fourth case below applies.
\begin{align*}
 &(1+z(1+U),1),\qquad (1+z(1+U)+(1-2z)s,1),\\
 &(U/(U-s)+z(1+U),U/(U-s)).
\end{align*}
Indeed a nonpositive product in $J$ gives the first pair, while
$y<x$ and $w+c<0$ give the second since $w+c\ge2z-1$.
Otherwise $y>x$ and $w+c>0$. Use
\[
 w+c\le\min\{2-z,z+(1-g)/x\},
\]
omitting the second bound at $x=0$. For $x\ge U-s$ use $y-x\le U-x$
and the second bound, giving the third pair. On $[0,U-s]$ use
$y-x\le s$. The bound on $J$ using $2-z$ increases in $x$, and
that using $z+(1-g)/x$ is convex. Thus the maximum occurs at $U-s$
or at the switch $X=(1-g)/(2(1-z))\in[0,U-s]$ if present.
For $z=1$ use only $2-z$ and the endpoint. At $U-s$ the third
pair suffices. At the switch, the fourth case is
\[
 g=1-2X(1-z),\qquad 1+h\le A=(2-z)(X+s)+z.
\]
For $L\ge1$ this is also an affine bound with
$f_0=1+z/(2(1-z))$ and $a_0=f_0+2s+(1-s)z$.
In all these large-slope affine bounds take $B_0=B$.

\emph{Exact polynomial check.}
For an affine bound Cauchy--Schwarz gives the desired result if
$(\sqrt{Cf_0}+\sqrt{B_0})^2\ge (1-s)a_0$.
For the small-slope case the second denominator is normalized by $1+U$
as above. The following stronger polynomial inequality suffices:
\[
 4Cf_0 B_0-((1-s)a_0-Cf_0-B_0)^2\ge0.
\]
For the fourth case with $L\le1$, check instead
$CA+Bg-(1-s)gA\ge0$ with $X=q(U-s)$ and $0\le q\le1$.

The accompanying \texttt{check.py} verifies these inequalities by
integer arithmetic after clearing denominators of constant sign.
For reproducibility we specify the full subdivision test.
The small-slope box uses $L\in[3/10,7/20]$, $z\in[0,1]$,
$\kappa=P(2+1/(1+U))$. For the first three pairs use the following
boxes in $(L,z)$.
\[
 [7/20,1/2]\times[0,1],\quad [1/2,3/4]\times[0,1],\quad
 [3/4,1]\times[0,5/6].
\]
For the fourth case up to $L=1$, split $[7/20,1]$ at $1/2$
and allow all $z,q\in[0,1]$.
For $L\ge1$ use $(1/L,s)\in[0,1]\times[0,5/8]$ and $z=s/L$.
For its fourth case divide this rectangle into four triangles
by setting $s=1/4+\delta j$, $\delta\in\{-1/4,3/8\}$,
$(1/L,j)=(uv,u)$ or $(u,uv)$ for $u,v\in[0,1]$. Divide the
expression by $u^2$ after substitution and extend by continuity.

Rescale each box to the unit cube. In each variable independently,
the degree-$n$ Bernstein coefficients of a monomial $x^i$ are
$\binom{j}{i}/\binom{n}{i}$ for $j=0,\ldots,n$.
All coefficients nonnegative certify the bound by nonnegativity
of the Bernstein basis. Otherwise bisect at the midpoint, cycling
coordinates, and repeat on both children by de Casteljau subdivision.
The test succeeds on all boxes with at most 54 terminal
subboxes per starting box. This proves \eqref{eq:mixedtarget},
hence \eqref{eq:binarypair}. The midpoint envelope and fixed-point
argument of Theorem~\ref{thm:fullbinary} now applies unchanged.
\end{proof}

\paragraph{Evaluating the two thresholds.}
At $L=0$ they are $c_0=1/2$ and $b_0=3/4$.
For $L>0$ the maximizing values of $s=Lz$ in $c_L$ and $b_L$ are
respectively
\[
 s_c=\min\{L,(L+2-\sqrt{L^2+L+1})/3\},\quad
 s_b=\min\{L,(2+2L-\sqrt{4(1+L)^2-3})/3\}.
\]
Differentiate the two cubics on $[0,\min(1,L)]$ and take the first
stationary point if present, otherwise the right endpoint. In
particular $c_L=1/8+1/(16L)+1/(128L^2)+O(L^{-3})$.
At the minimum feasible regret for each large $L$, the excess
welfare loss above $1/2$ is asymptotic to $8(c_L-1/8)^2$.

\begin{center}
\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Slope cap & Regret threshold & Minimum loss & Threshold attained\\
\midrule
$0$ & 0.500000 & 0.750000 & Yes\\
$1/2$ & 0.264076 & 0.544331 & Yes\\
$1$ & 0.192450 & 0.516151 & Yes\\
$2$ & 0.157783 & 0.505283 & Yes\\
$4$ & 0.141056 & 0.501570 & Yes\\
$16$ & 0.128936 & 0.500115 & Yes\\
Continuity only & 0.125000 & 0.500000 & No\\
\bottomrule
\end{tabular}
\end{center}
Numbers are rounded to six decimals. For example at $L=1$ the exact
thresholds are $\sqrt3/9$ and $(13\sqrt{13}-19)/54$. Thus regret
$1/5$ and loss $13/25$ are jointly feasible, while either a regret
budget of $19/100$ or a loss budget of $51/100$ is individually
infeasible at this slope. In the last row the loss is attained for
every strictly larger regret budget.

\subsection{A uniform bound for many binary players}
Suppose $k\ge2$ players have two actions each and any remaining players
have one action. Denote the full normalized payoff cube by $D_k$.
For $0\le s\le1$ define
\[
 H_k(s)=\TV\left(
 \operatorname{Bern}((1+s)/2)^{\otimes(k-1)},
 \operatorname{Bern}((1-s)/2)^{\otimes(k-1)}\right),
\]
\[
 m_{k,L}=\max_{0\le z\le1}\frac{1-s(z)}2
 [z+(1-z)H_k(s(z))].
\]
For continuity alone set $m_{k,\infty}=\max_{0\le s\le1}(1-s)H_k(s)/2$.

\begin{proposition}\label{prop:manybinary}
For every finite $L\ge0$, writing $m=m_{k,L}$,
\[
 m\le C_L(D_k)\le c:=\tfrac12(\tfrac12+m)^2
 =m+\tfrac12(\tfrac12-m)^2.
\]
An equivariant rule guarantees regret at most $c$.
The same inequalities hold for the continuity infimum with $m=m_{k,\infty}$.
Every continuous rule has regret strictly above $m_{k,\infty}$,
even with arbitrary larger action lists for the $k$ active players.
In particular, uniformly in slope, the gap between the two bounds is
$O(\log k/k)$. For each fixed $L>0$, and also with continuity alone,
the optimal regret is
$1/2-(1+o(1))\sqrt{(\log k)/k}/2$ as $k\to\infty$.
\end{proposition}
\begin{proof}
The majority game in Atashbar (2026a, \S11) extends to all $k$ by
giving each action half credit for a tie among the opponents. The
difference in expected matching credit for the two actions, when each
opponent favors the first with probability $(1+s)/2$, is $H_k(s)$.
Indeed the first product law has larger mass precisely for strict
majorities of ones when $s\in(0,1)$, and the other is its reflection.
A coupling with independent uniform random variables shows the advantage
is at least this large if every such probability is at least $(1+s)/2$.
Mix the matching payoff with weight $1-z$ and the favored-action
bonus with weight $z$, favoring opposite actions at $\pm z$.
Fix $s=s(z)<1$ and $r=(1-s)/2$. At one of the two games the
largest disfavored probability is at least $r$ by the slope constraint.
Follow that side outward. Either this remains true at the endpoint,
where regret is at least $r$, or this maximum equals $r$ at some
magnitude $z'\ge z$. A player at this maximum then faces opponents
favoring the other action with probability at least $1-r$ each,
giving regret at least $r[z'+(1-z')H_k(s)]$. This proves the lower
bound for finite slope. With continuity alone apply the same argument
from zero for each $0<s<1$, choosing the side whose largest disfavored
probability at zero is at least $1/2$. For a maximizing interior
$s$ this is strictly above $r$, forcing a positive crossing magnitude
or an endpoint. Since $H_k(s)<1$, regret strictly exceeds
$m_{k,\infty}$ for every continuous rule.
The same lower bounds, including strictness at the continuous threshold,
carry to arbitrary action formats with $k$ nontrivial players by
partitioning each player's actions into two nonempty classes. Class
probabilities contract TV and preserve regret on the lifted path.

At $L=0$ the uniform rule gives $c=m=1/2$. For $L>0$ the maximum
$m$ is strictly below $1/2$, since $s=0$ forces $z=0$.

For the upper bound restrict the candidate rules and response intervals
of Theorem~\ref{thm:fullbinary} to probabilities in $[c,1-c]$. The intervals remain
nonempty because all pure gains are at most one. Pairwise compatibility
is immediate for $s=s(z)\ge1-2c$. Otherwise let $e=s/(2c+s)$.
Any opponent probabilities $p,q$ at games of distance $z$ satisfy
\[
 |p-q|\le e\min\{p+q,2-p-q\}
\]
since the minimum is at least $2c+|p-q|$ and $|p-q|\le s$.
Thus a single binary randomization takes the two centered Bernoulli
laws with biases $\pm e$ to probabilities $p,q$, respectively.
Its conditional probabilities of one are
$(p+q\pm(p-q)/e)/2$ when $e>0$, and the case $e=0$ is immediate.
Randomize independently across opponents. Contraction of TV gives
opponent product distance at most $H_k(e)$.

Put $V=z+(1-z)H_k(e)$. Since $e\ge s$, evaluating the defining maximum
at $\min(1,e/L)$ gives $(1-e)V\le2m$. Moreover
$e-s=1+2c-(2c+s)-2c/(2c+s)\le(1-\sqrt{2c})^2$.
Consequently
\[
 (1-s)V\le2m+(1-\sqrt{2c})^2=2c.
\]
The gain difference is at most $2V$ by maximal coupling. Thus the same
reciprocal-sum estimate gives pairwise consistency. Clipping the two
endpoints to $[c,1-c]$ preserves consistency by monotonicity and
nonexpansiveness. The midpoint envelope construction proves the claim.

Letting $L\to\infty$ gives the continuity upper bound since
$m_{k,L}\to m_{k,\infty}$ by substituting $z=s/L$ for $L\ge1$.
Finally $m_{k,L}\ge m_{k,\infty}$ for all $L$ by the same substitution
or evaluation at $z=1$ for $s>L$. The overlap $1-H_k(s)$ is bounded
by the sum of the geometric means of the two laws' atom masses,
$(1-s^2)^{(k-1)/2}$. Taking $s=\sqrt{(\log k)/(k-1)}$ proves
$1-2m\le(1+o(1))\sqrt{(\log k)/k}$ and the uniform gap estimate.

For the other direction let $j=k-1$, $T\sim\operatorname{Bin}(j,1/2)$.
Taking the smaller of the two masses at each atom gives for $s<1$
\[
 1-H_k(s)=(1-s^2)^{j/2}
 \mathbb E\left[\left(\frac{1-s}{1+s}\right)^{|T-j/2|}\right].
\]
Fix $0<\delta<1$. For $s\le(1-\delta)\sqrt{(\log k)/k}$ this overlap
is at least $k^{-(1-\delta)^2/2-o(1)}$ by restricting to
$|T-j/2|\le\sqrt j$, an event of probability at least $3/4$ by
Chebyshev's inequality. Indeed the power inside the expectation is
at least $\exp(-O(\sqrt{\log k}))$ there. For fixed positive $L$
one has $z=s/L=o(1)$ in this range, and for continuity use $z=0$.
Hence $s+(1-s)(1-z)(1-H_k(s))$ is much larger than
$\sqrt{(\log k)/k}$ in that range and at least
$(1-\delta)\sqrt{(\log k)/k}$ outside it. Minimizing and letting
$\delta$ decrease to zero proves the claimed asymptotic.
\end{proof}

\subsection{Many actions and approximate equivariance}
The following bound also accounts for the symmetry budget. It uses
only permutations of the selected action labels, so the players may
have different action counts.

\begin{proposition}\label{prop:plurality}
Suppose $k\ge2$ players each have at least $m\ge2$ actions.
For $0<\delta<1-1/m$ write
\[
 \gamma=\frac{m\delta-(m-2)\eta}{m-1},\qquad
 q=(m-1)\exp\left(-\frac{[k\gamma-1]_+^2}{2(k-1)}\right).
\]
Every continuous product rule on the full cube with equivariance defect
at most $\eta$ under all action permutations has worst regret at least
\[
 (1-1/m-\delta)[1-2q]_+ .
\]
In particular, with exact equivariance on the full $k$-player cube
with $m$ actions each, the optimum regret is within
$O(\sqrt{\log(km)/k})$ of $1-1/m$, uniformly in the slope cap.
\end{proposition}
\begin{proof}
Distinguish $m$ labels for the selected players. At the center each
receives one for choosing any distinguished label with the highest
count among the other selected players, counting only distinguished
labels and accepting all ties. All other payoffs are zero.
Choose a label $a$ whose mean forecast probability over the selected
players is at most $1/m$ at this game. Interpolate linearly to a game
paying the selected players one for $a$ and zero otherwise.
If the endpoint mean is at most $1/m+\delta$, some player incurs
regret at least $1-1/m-\delta$. Otherwise continuity gives a game
where that mean equals $1/m+\delta$.

Transposing any two distinguished labels other than $a$ simultaneously
for all selected players preserves every game along the segment.
Their probabilities for each player therefore differ by at most
$\eta$. Consequently the mean probability of each other label is at most
$(1-1/m-\delta+(m-2)\eta)/(m-1)$. Thus the expected count advantage
of $a$ over each rival, excluding any one player, is at least
$k\gamma-1$. These counts differ by a sum of $k-1$ independent
variables in $[-1,1]$. For such a variable $Y$,
$\log\mathbb E\exp(t(\mathbb E Y-Y))\le t^2/2$ because the second
derivative is a variance under exponential reweighting and hence at
most one. Multiplying these bounds and applying Markov's inequality
at $t=[k\gamma-1]_+/(k-1)$, then summing over rivals, gives probability
at most $q$ that $a$ fails to be the unique plurality among these
opponents. On the complementary event choosing $a$ pays
one and every other choice pays zero, throughout the interpolation.
Select a player whose probability of $a$ does not exceed the mean.
Deviation to $a$ gives the stated lower bound.

For the asymptotic, when $\eta=0$ take
$\delta=1/k+2\sqrt{\log(km)/k}$ whenever this is below $1-1/m$,
giving $q\le(m-1)/(km)^2$. Otherwise the order bound is immediate.
The uniform constant rule has regret at most $1-1/m$.
\end{proof}

\subsection{Exact regret thresholds for every even binary population}
\label{sec:binarylogit}
The binary majority lower bound is exact under ordinary continuity
whenever the active population is even. To establish this, a useful
intermediate stability measure is the slope of one fourth of the log
odds of each probability. This measure also has a sharp finite-slope
solution. Write $\ell(p)=\log(p/(1-p))$ for $0<p<1$ and
$\sigma(x)=1/(1+\exp(-x))$.

\begin{lemma}[Extremal product test]\label{lem:logittest}
Let $m\ge1$ and $d>0$. Put $K=m+1$, $j=\lfloor K/2\rfloor$,
\[
 q=\frac{\exp(jd/K)-1}{\exp(d)-1},
 \qquad p=\sigma(\ell(q)+d),\qquad
 V_m(d)=\Pr\{\operatorname{Bin}(m,p)\ge j\}
             -\Pr\{\operatorname{Bin}(m,q)\ge j\}.
\]
Set $V_m(0)=0$. Among two products of $m$ Bernoulli laws whose
corresponding parameters differ by at most $d$ in log odds, the
largest possible TV is $V_m(d)$. If $m$ is odd then
$V_m(d)=H_{m+1}(\tanh(d/4))$.
\end{lemma}
\begin{proof}
Reflect coordinates to write the parameters as $p_i\ge q_i$. Increase
each $p_i$ to $p_i'=\sigma(\ell(q_i)+d)$, keeping $q_i$ fixed.
This can only increase TV. Indeed the original pair is obtained by
independently keeping each bit with probability
$(p_i-q_i)/(p_i'-q_i)$ and otherwise redrawing from
$\operatorname{Bern}(q_i)$.

Write $t=\exp d$ and $a_i=1+(t-1)q_i$. Under the lower law, with $T$
the number of ones, the likelihood ratio is $t^T/\prod_i a_i$.
TV is the expectation of its positive excess over one.
Replace two of the $a_i$ by their geometric mean. The denominator
is unchanged. In the two coordinates the probabilities of both ones
and both zeros are
\[
 \frac{a_i a_h-a_i-a_h+1}{(t-1)^2},\qquad
 \frac{t^2-t(a_i+a_h)+a_i a_h}{(t-1)^2}.
\]
Both increase weakly, and the expectation of the likelihood ratio
conditional on all other coordinates remains fixed. Its three possible
values are unchanged. The conditional expectation of every convex
function of this ratio therefore increases weakly by convexity at
the middle point. Replacing the largest and smallest log parameters
by their average repeatedly gives convergence to a common value,
since each step decreases the sum of squared deviations by half the
squared range. Thus a pair of identically distributed Bernoulli
products suffices.

For a common lower logit $x$, the test attaining TV is a threshold
on $T$ because the likelihood ratio increases with $T$. For an integer
threshold $1\le h\le m$, the difference of the two upper tails is
the integral over $[x,x+d]$ of
\[
 f_h(u)=\frac{m!}{(h-1)!(m-h)!}
          \frac{\exp(hu)}{(1+\exp u)^K},
\]
by differentiating the binomial tail. The best interval has equal
endpoint densities since $f_h$ is strictly log-concave. Its left
endpoint has $\sigma(x)=(\exp(hd/K)-1)/(\exp d-1)$.
Let $W_h(d)$ be that maximum integral. Differentiating in $d$ gives
the common endpoint density. With $D=d/2$ and $a=h/K$ this is
\[
 W_h'(d)=\frac{m!}{(h-1)!(m-h)!}
 \frac{\sinh(aD)^h\sinh((1-a)D)^{K-h}}{\sinh(D)^K}.
\]
For fixed $D>0$ the function $v\mapsto v^2\coth(vD)$ is convex for
$v>0$. After putting $w=vD$, the sign of its second derivative is
the sign of
$\cosh w(\sinh^2 w+w^2)-2w\sinh w\ge0$.
Hence $a^2\coth(aD)+(1-a)^2\coth((1-a)D)$ increases with distance
from $1/2$. Logarithmic differentiation shows that
$W_h'(d)/W_j'(d)$ is nondecreasing. Both densities integrate to one
over $d>0$ since $W_h(0)=0$ and $W_h(\infty)=1$.
A single crossing thus gives $W_h(d)\le W_j(d)$ at every $d$.
When $K$ is even the optimizing probabilities are complementary and
their difference is $\tanh(d/4)$, giving the last assertion.
\end{proof}

\begin{theorem}[Even binary population]\label{thm:binaryeven}
On the full normalized binary cube $D_k$ with $k\ge2$ active players,
define
\[
 B_{k,L}=\max_{0\le z\le1}
 \frac{1-\tanh(Lz)}2\bigl[z+(1-z)V_{k-1}(4Lz)\bigr].
\]
For ordinary marginal stability $m_{k,L}\le C_L(D_k)\le B_{k,L}$.
When $k$ is even the following formulas hold.
\begin{enumerate}
\item Among rules with each $\ell(p_i)/4$ of slope at most $L$
and interior binary marginals, the optimal regret is exactly
$B_{k,L}$, attained by an equivariant rule.
\item With ordinary continuity, the infimum of worst regret is
\[
 C(D_k)=m_{k,\infty}=\tfrac12(1-s_*)H_k(s_*),
 \qquad (1-s_*)H_k'(s_*)=H_k(s_*).
\]
Here $s_*$ is the unique root in $(0,1)$.
A continuous independent rule with regret at most $\varepsilon$
exists exactly when $\varepsilon>m_{k,\infty}$, even if exact
equivariance is required. At every such budget a Lipschitz rule exists.
\item For the original marginal slope as $L\to\infty$,
define $a_L=L(C_L(D_k)-m_{k,\infty})$ and
$P_*=(1-s_*)[1-H_k(s_*)]/2$. Then
\[
 s_*P_*\le\liminf_{L\to\infty}a_L
 \le\limsup_{L\to\infty}a_L\le\operatorname{arctanh}(s_*)P_*.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Write $c=B_{k,L}\in(0,1/2]$. Use the compact convex space of
equivariant log-odds rules Lipschitz with constant $4L$ and values
in $[-M,M]$, where $M=\log((1-c)/c)$. Equivariance acts by sign
changes and coordinate permutations in these variables. For a
candidate rule and fixed player, let $g$ be the expected payoff
difference of one over zero against the candidate opponents.
If $g>0$, the regret condition is $p\ge1-c/g$, which in log odds
cuts out an interval with upper end $M$ and lower end
$\log((g-c)/c)$ clipped below by $-M$, using $-M$ if $g\le c$.
For a negative gain reflect this interval for $-g$. At zero gain
use the full interval. Endpoints are continuous and all intervals
are nonempty since $|g|\le1$.

To check the interval envelope condition of
Theorem~\ref{thm:fullbinary}, only opposite signs with both cuts
active need consideration. Write $g,-h$ for the gains, $g,h>c$,
and $z$ for the distance of the games. By
Lemma~\ref{lem:logittest} and maximal coupling,
$g+h\le2U$ where $U=z+(1-z)V_{k-1}(4Lz)$.
The difference of the lower and opposite upper endpoints is at most
\[
 \log\frac{(g-c)(h-c)}{c^2}
 \le 2\log\frac{U-c}{c}\le4Lz,
\]
since $c\ge U/(1+\exp(2Lz))$. The midpoint of the Lipschitz
envelopes gives a continuous self-map in log-odds rules, as in
Theorem~\ref{thm:fullbinary}. Schauder gives a fixed point.
As $\sigma'\le1/4$, its probability slopes are at most $L$.

In the even case take the majority path of
Proposition~\ref{prop:manybinary}. For opposite dates $\pm z$
choose the disfavored probability cutoff $r=(1-\tanh(Lz))/2$.
Moving from below $r$ to above $1-r$ needs a change of log odds
greater than $4Lz$. The same outward crossing therefore gives regret
at least $r[z+(1-z)H_k(\tanh(Lz))]$, proving the log-odds formula.

For $k=2h$ the derivative $H_k'(s)$ is a positive constant times
$(1-s^2)^{h-1}$ by the binomial tail derivative. Thus
$(1-s)H_k'(s)-H_k(s)$ decreases strictly from positive to negative,
giving the stated unique maximizer. In the upper bound substitute
$s=\tanh(Lz)$. Its objective becomes
\[
 \frac{(1-s)H_k(s)}2+
 \frac{(1-s)(1-H_k(s))\operatorname{arctanh}(s)}{2L}.
\]
The numerator of the correction extends continuously by zero at one.
Maximizers on $[0,\tanh L]$ therefore converge to $s_*$. The upper
limit follows by bounding the first term by its maximum, and the
lower limit by evaluating $m_{k,L}$ at $z=s_*/L$. The continuity
identity and nonattainment follow from the limit and the strict
crossing in Proposition~\ref{prop:manybinary}.
\end{proof}

\begin{center}
\small
\begin{tabular}{@{}crr@{}}
\toprule
Binary players & Critical regret (strict) & Optimal loss above cutoff\\
\midrule
2 & 0.125000 & $1/2$\\
4 & 0.173160 & $7/8$\\
6 & 0.203028 & $31/32$\\
8 & 0.224425 & $127/128$\\
10 & 0.240928 & $511/512$\\
\bottomrule
\end{tabular}
\end{center}
The critical values are rounded to six decimals. The loss column
uses Theorem~\ref{thm:evenwelfare} below. For example, with four
binary players a uniform regret guarantee of $0.17$ is impossible.
At $0.18$ the best worst loss is exactly $7/8$. These are worst
cases across payoff tables. They give no prediction about typical
loss at a randomly chosen game.

\subsection{The full continuous joint frontier for even binary populations}
\label{sec:evenwelfare}

\begin{theorem}[Simultaneous attainment, computer-assisted]\label{thm:evenwelfare}
On the normalized full cube of $k$ binary players, $k$ even, for every
symmetry budget $\eta\ge0$,
\[
 \Phi^c_{D_k}(\varepsilon,\eta)=
 \begin{cases}
 +\infty&\varepsilon\le m_{k,\infty},\\
 1-2^{1-k}&\varepsilon>m_{k,\infty}.
 \end{cases}
\]
The finite value is attained by an equivariant $1/2$-H\"older rule.
Here all players have two actions.
\end{theorem}
\begin{proof}
Theorems~\ref{thm:global} and \ref{thm:binaryeven} give the lower
bounds. Theorem~\ref{thm:fullbinary} treats two players. Write $m=k-1\ge3$,
$c=m_{k,\infty}$ and choose $c<\rho<\min(\varepsilon,1/2)$.
Restrict probabilities to $[1/10,9/10]$ and use log odds with modulus
$\Lambda\sqrt z$ at game distance $z$, where $\Lambda$ will be large.
Impose regret at most $\rho$. For every target pure cell $(a,b)$,
denote the own probability of $a$ by $p$ and the candidate opponent
probabilities of their respective actions in $b$ by $y_j$.
In addition impose the credit requirement
\begin{equation}\label{eq:credit}
 2^m[U_i+1-u_i(a,b)]\ge1+\sum_{j\ne i}\log(2y_j)-m\log(2p).
\end{equation}
Here $U_i$ uses the trial own probability and the candidate opponents.
At a fixed point the logarithms cancel on summing over players at the
same target, giving the loss bound even relative to best pure welfare.

Set $u=2(\prod_j y_j)^{1/m}$. The left side of \eqref{eq:credit}
is at least $p u^m$. Subtracting the right side leaves at least
$\log p+m\log(2p)$ by $a-1\ge\log a$.
Thus the constraint holds strictly for $p>p_0=2^{-m/(m+1)}$,
where $p_0<3/5$. The difference is strictly concave in $p$, hence
the test imposes a lower endpoint continuous in all the data, by
strict feasibility at $9/10$. Regret too has continuous endpoints
since $\rho>c\ge0.1704$ by evaluating at $s=2/5$ for $m=3$ and
discarding extra bits for larger $m$.

As in Theorem~\ref{thm:binaryeven}, it suffices to show pairwise
compatibility. If opposing tests at $G,H$ were incompatible, choose
$p,q\in[1/10,9/10]$ with $\ell(p)-\ell(q)=d=\Lambda\sqrt z$ so that both
tests fail strictly, the first at probability $p$ of the first target
action and the second at probability $1-q$ of its opposite. This fits
an interval of length $d$ strictly between incompatible endpoints in
log odds. Necessarily $z\le(2\log(9)/\Lambda)^2$.
Put $s=\tanh(d/4)$ and $V=H_k(s)$. Opponent product TV is at most
$V$ by Lemma~\ref{lem:logittest}. The regret--regret case is impossible
for large $\Lambda$ by the proof of Theorem~\ref{thm:binaryeven},
since $(V+z)/(1+\exp(d/2))\le c+z/2<\rho$.

\emph{Two welfare tests.}
Use $u$ at the first target in $G$, and define $v$ analogously for
the second target in $H$. Write
\[
 T(x)=x/(\exp d+(1-\exp d)x/2),\quad
 r=p-q,\quad t=p+q-1,\quad \lambda=q/(1-r).
\]
The scaled probability $2^m$ times the chance of the second opponent
target in the first game is at least $T(v)^m$. Indeed, for each
coordinate with probability $y$ in the second game its first-game
probability is at least $y/(\exp d+(1-\exp d)y)$. The geometric mean
of the denominators is bounded by their arithmetic mean, which is at
most $\exp d+(1-\exp d)v/2$. The reverse bound is $T(u)^m$.

Weight the first and second differences of left minus right in
\eqref{eq:credit} by $\lambda,1-\lambda$. In this weighted sum one
may bound both targets' own-game cell rewards as if equal to one,
charging at most $2^m z$ for their change across games.
Indeed the first cell's deficit from one contributes at least
$\lambda(1-p)$ per unit before scaling from its own test, and costs
at most $(1-\lambda)q=\lambda(1-p)$ in the other. The second cell
works in reverse. Drop all other nonnegative payoffs and use
$x^m\ge1+m(x-1)$. The weighted difference is therefore at least
$mF-2^m z$ with
\begin{align*}
 F={}&\lambda[p u+(1-p)T(v)-1-\log(u/(2p))]\\
 &+(1-\lambda)[(1-q)v+qT(u)-1-\log(v/(2(1-q)))].
\end{align*}
We show $F\ge r^2/2$. Use the convex tangent lower bounds for $T$
at $2p$ in the $u$ term and $2(1-q)$ in the $v$ term. Their values
are $2q,2(1-p)$ and slopes $q(1-q)/(p(1-p))$ and its reciprocal.
Minimize the resulting expression over $u,v>0$, using
$\min_{x>0}(a x-1-\log(x/b))=\log(ab)$. This gives
\[
 F\ge \lambda\log A+(1-\lambda)\log B-
 r(1-r)-\frac{rt^2}{1-r},\qquad
 A=1+r+(1+2r)t,\quad B=1+r-(1+2r)t .
\]
Indeed $A=2[p^2+q(1-q)]$ and $B=2[(1-q)^2+p(1-p)]$.
At fixed $r$ this expression is even in $t$, since
$\lambda=1/2+t/(2(1-r))$. For $t\ge0$ its derivative is
\[
 \frac{\log(A/B)}{2(1-r)}
 +\frac{2r^2(1+2r)t}{(1-r)AB}-\frac{2rt}{1-r}\ge0,
\]
using $\log(A/B)\ge2(1+2r)t/(1+r)$ and $r\le2p_0-1<1/5$,
since both tests fail. The value at zero is
$\log(1+r)-r(1-r)\ge r^2/2$. Since $r\ge0.09d$ by the logistic
derivative on the restricted range, $mF-2^m z\ge0$ for sufficiently
large $\Lambda$. This contradicts the two strict failures.

\emph{One test of each kind.}
Orient the probabilities so that welfare fails at $p$, hence
$p<p_0$. Regret failure at $q$ means that the action opposite the
first target has expected payoff greater than $\rho/q$ in $H$.
In $G$ this same action pays at least $\rho/q-V-z>c/q-V$
for large $\Lambda$. In particular $q\ge c$. Including this action's
contribution in the estimate after \eqref{eq:credit}, it suffices
to verify
\begin{equation}\label{eq:mixbinary}
 \log p+m\log(2p)+(1-p)2^m(c/q-V)\ge0
 \qquad(c\le q\le p\le p_0).
\end{equation}

For odd $m\ge9$, $c\ge0.24$ by evaluating at $s=2/5$ for $m=9$.
Set $K=m+1$, $h=1/(2K)$. First suppose $1-p-q\ge h$.
By the definition of $c$ and the arithmetic-geometric mean inequality,
\[
 c/q-V\ge c(1/q-1-\sqrt{p(1-q)/(q(1-p))})
       \ge \frac{c(1-p-q)}{2q(1-p)}.
\]
Thus the last term in \eqref{eq:mixbinary} is at least
$c2^{m-2}(h+[1-2p]_+)/q$. This dominates
$\log 2+K[1-2p]_+/(2p)$, which bounds the negative of the first
two terms by $\log x\ge1-1/x$. Indeed $c2^{m-2}\ge 2K$.
Otherwise $p_0=2^{1/K}/2\le1/2+h$ by convexity, so
$p-q\le3h$ and $p\ge(1-h)/2$. The binomial derivative gives
$H_k'(0)\le0.84\sqrt m$ by checking $m=9$ and observing that
$H_{m+3}'(0)/H_{m+1}'(0)=(m+2)/(m+1)$.
By concavity and the logit derivative,
\[
 qV\le0.84\sqrt m\,q d/4
      \le0.84\sqrt m\,(p-q)/(4(1-p))\le0.21 ,
\]
using $1-p\ge0.45$ and $\sqrt m/K\le3/10$.
Now $(1-p)2^m(c/q-V)\ge0.45\cdot2^m\cdot0.03$,
while $\log 2+K h/(1-h)<1.3$.

The remaining $m=3,5,7$ use the exact rational certificate
\texttt{check\_mixed.py}. Replace $c$ by
$c_0=3H_k(2/5)/10$, enlarge to $c_0\le q\le p\le3/5$,
and bound $\log x$ below by $(x-1)(5x+1)/(2x(x+2))$.
The difference has derivative $(x-1)^3/(x^2(x+2)^2)$ and vanishes
at one. On each box use the lower $p$ for both log terms, upper $p$
for $1-p$, upper $q$ for $c_0/q$, and upper $p$ and lower $q$ for
$V$. In
\[
 s=(p-q)/(p+q-2pq+2\sqrt{pq(1-p)(1-q)})
\]
round the radical down to the nearest multiple of $10^{-9}$ and cap
the result for $s$ at one. Certify a box when the bound on
$c_0/q-V$ and the total lower bound are both positive. Otherwise
bisect both coordinates and discard boxes with lower $q$ above upper
$p$. The test terminates with $316,28,19$ certified boxes respectively.
This proves \eqref{eq:mixbinary}.

All pairwise tests therefore hold. The interval midpoint envelope
proof applies in log odds with distance $\sqrt{d(G,H)}$, which is a
metric. It gives the asserted fixed point and completes the proof.
\end{proof}

\paragraph{Odd populations.}
For odd $k\ge3$ the continuous regret infimum is between
$m_{k-1,\infty}$ and $m_{k+1,\infty}$. For the lower bound, removing
a uniformly chosen vote from an even count leaves the majority
unchanged except at ties, where it implements half credit. Thus
$H_k=H_{k-1}$. For the upper bound append a binary player with
constant payoffs and let the other payoffs ignore its action.
Apply the even theorem and project away this marginal. This
projection preserves regret for the original players, but the
even welfare formula by itself need not give the lower odd welfare
value $1-2^{1-k}$.
\begin{corollary}[Welfare above the next even cutoff]\label{cor:oddwelfare}
For odd $k\ge5$ with all lists binary and
$\varepsilon>m_{k+1,\infty}$ the continuous frontier is exactly
$1-2^{1-k}$, attained with exact equivariance.
\end{corollary}
\begin{proof}
Retain the $m=k-1$ actual opponents in the welfare test
\eqref{eq:credit}. Bound their product TV at log-odds separation
$d$ by $V=H_{k+1}(\tanh(d/4))$ by adding an unused bit and
applying Lemma~\ref{lem:logittest}. Use $c=m_{k+1,\infty}$.
The regret pair and welfare pair in Theorem~\ref{thm:evenwelfare}
now work verbatim. For the mixed pair \eqref{eq:mixbinary} with
$m=4,6,8$ use the same certificate with $c_0=3H_{k+1}(2/5)/10$
and the new $V$, retaining the original $2^m$ factor. It verifies
$40,19,16$ boxes respectively. For $m\ge10$ the first large-$m$
case is unchanged. In the second case replace the bound on the
derivative by $0.84\sqrt{m+1}$. Since
$\sqrt{m+1}/(m+1)\le1/\sqrt{11}$, the resulting $qV$ is below
$0.22$, so the final positive term is at least
$0.45\cdot 2^m\cdot0.02>1.3$. The lower bound is Theorem~\ref{thm:global}.
\end{proof}

\subsection{The exact continuity cutoff for two rows}\label{sec:two-row-regret}
Write $D_{m,k}$ for the normalized bimatrix cube of format $m\times k$.
\begin{theorem}\label{thm:tworowregret}
For every $k\ge2$, the infimum of uniform regret over continuous
independent rules on $D_{2,k}$ is $1/8$, even with exact equivariance.
No continuous rule attains it. Every strictly larger tolerance admits a
Lipschitz equivariant rule with an unrestricted finite slope.
\end{theorem}
\begin{proof}
The binary path obstruction applies by partitioning the columns into
two nonempty groups of duplicates. For $k=2$ the upper bound follows
from Theorem~\ref{thm:fullbinary}, since $c_L\downarrow1/8$. For $k>2$, write $p$ for the probability of row one,
$v_j(p)$ for the column payoff of action $j$, $M(p)=\max_j v_j(p)$,
and $g_j$ for the signed row gain of one over zero against $j$. Fix
$c=1/8$. For each $p$ consider the interval
\[
 I(p)=[l(p),h(p)]=
 \{g\cdot q:q\in\Delta_k,\ v(p)\cdot q\ge M(p)-c\}.
\]
The endpoints are continuous jointly in the game and $p$. The feasible
correspondence has a closed graph and every feasible point can be
approximated by strictly feasible points by mixing toward a best
response, since $c>0$.

For $p,p'$ at distance $s>0$, take maximizing columns $j,j'$ respectively.
Their switch gaps $d=M(p)-v_{j'}(p)$ and $d'=M(p')-v_j(p')$ satisfy
$d+d'\le2s$ by the slope bound of one on each payoff line.
If either gap is zero there is a shared feasible column.
Otherwise the two feasible segments on the edge between $j,j'$ have
minimum TV separation
\[
 [1-c/d-c/d']_+\le [1-2c/s]_+\le s ,
\]
the last inequality following from $s(1-s)\le1/4$. Since $g_j\in[-1,1]$,
we obtain $l(p)-h(p')\le2s$. The midpoint of the lower and upper
envelopes
\[
 \sup_{p'}\{l(p')-2|p-p'|\},\qquad
 \inf_{p'}\{h(p')+2|p-p'|\}
\]
gives a selection $a(p)\in I(p)$, continuous in the game, $2$-Lipschitz
in $p$, and respecting action permutations and row reflection with
sign reversal.

Choose $0<\lambda<1$. The equation $2p-1=\lambda a(p)$ has a unique
solution by contraction and this solution depends continuously on the
game. For a prescribed tolerance $\varepsilon>c$, choose $\lambda$
near enough to one that $1/(8\lambda)<\varepsilon$. A distribution
$q$ realizing the gain $a(p)$ in the defining interval has column
regret at most $c$. Row regret is
$|a(p)|(1-\lambda|a(p)|)/2\le 1/(8\lambda)$.
Both caps thus hold with slack. At the chosen $p$ minimize
$\sum_j q_j^2$ over column distributions satisfying both regrets
at a fixed intermediate cap between $\max(c,1/(8\lambda))$ and
$\varepsilon$. These constraints are linear in $q$ with a strictly
feasible witness. By the same strict-feasibility argument the unique
minimizer is continuous, and uniqueness preserves equivariance.
Finally uniformly approximate the resulting continuous rule by
multilinear interpolation on a fine cubical grid. This commutes with
all coordinate relabelings, is Lipschitz and preserves the requested
regret by the remaining slack.
\end{proof}

\subsection{A welfare penalty from a third column}\label{sec:spectator}
\begin{proposition}\label{prop:spectator}
For every $k\ge3$ and every symmetry budget,
\[
 \Phi^c_{D_{2,k}}(\varepsilon,\eta)\ge
 \frac{1+(\sqrt{1/2}-\sqrt\varepsilon)^2}{2}
 \qquad(0<\varepsilon<1/2).
\]
In particular, the right limit at the regret threshold is at least
$9/16$. For every $\varepsilon\ge1/2$ the infimum is $1/2$.
\end{proposition}
\begin{proof}
Consider two diagonal matching outcomes with common rewards $1$ and
$1-|z|$ on $-1\le z\le1$, the first favored for $z\ge0$ and the second
for $z\le0$. Off-diagonal payoffs vanish. All extra columns pay the row
player zero and the column player $t=1/2+\sqrt{\varepsilon/2}$ independently
of the row. Best Nash welfare is always one.
At some point the two matching columns each give the column player
at most $1/2$ in expectation. Indeed this holds at a crossing where
the row probability is $1/2$, or at an endpoint if no such crossing
occurs, by choosing the endpoint favoring the less probable row.
At that point total mass $w$ on matching columns obeys
$w(t-1/2)\le\varepsilon$. The payoff sum is at most
$w+(1-w)t\le t+(1-t)\varepsilon/(t-1/2)$, giving the bound.
The last statement follows from Theorem~\ref{thm:highregime} below.
\end{proof}

\subsection{A high-tolerance plateau in rectangular games}
\begin{theorem}\label{thm:highregime}
Let $2\le m\le k$ with $k\ge3$. Define
\[
 b_{m,k}=\begin{cases}1-1/m& m<k,\\ 1-1/(m-1)&m=k.\end{cases}
\]
For every $\varepsilon\ge b_{m,k}$ and every symmetry budget,
$\Phi^c_{D_{m,k}}(\varepsilon,\eta)=1-1/m$.
The infimum can be approached by equivariant Lipschitz rules.
\end{theorem}
\begin{proof}
Use the public mesh with conditional regret and welfare loss at most
$\delta>0$. Write $Q$ for its law and $(p,q)$ for the marginals.
The total variation distance between $Q$ and $p\otimes q$ is at most
$1-\sum_i p_i^2\le1-1/m$, since each product cell has mass at least
$p_i Q_{ij}$. Every constant deviation payoff is unchanged. This proves
the desired welfare and rectangular regret bounds up to $\delta$.

Use also private recommendation regret at most $\delta$. Let $j$
be a best row against the pooled column and $V_{ai}$ the payoff of
action $a$ conditional on row recommendation $i$ under $Q$, assigning
arbitrary conditional laws to zero-probability events. Product row regret is
\[
 \sum_i p_i\left((1-p_j)V_{ji}-\sum_{a\ne j}p_a V_{ai}\right)
 \le 1-p_j-\sum_{i\ne j}p_i^2+\delta.
\]
Indeed for $i\ne j$ the bracket is at most
$(1-p_j-p_i)V_{ji}+p_i(V_{ji}-V_{ii})$, and positive errors cost
at most $\delta$ by deviating to $j$ precisely at the recommendations
where it helps. The right side is at most
$t-t^2/(m-1)+\delta$ with $t=1-p_j$, maximized at $t=1$ for
$m\ge3$ and at $1/2$ for $m=2$. The same argument applies to columns
with $k$ in place of $m$.

To attain the regret cap exactly, simultaneously move each player's
marginal by fraction $\lambda=\sqrt{2\delta}$ toward a continuous
equivariant $\delta$-best response to the current opposition, by
normalizing positive parts of $\delta$ minus the pure payoff gaps.
This response is Lipschitz for fixed $\delta$.
For any pure deviation expand the two mixtures. When neither player
moves, the gain is at most $b_{m,k}+\delta$. When only the deviator moves,
it is at most $\delta$, and when the opponent moves, it is at most one.
Consequently new regret is bounded by
\[
 (1-\lambda)^2(b_{m,k}+\delta)+\lambda(1-\lambda)\delta+\lambda.
\]
For $b_{m,k}>1/2$ this is below $b_{m,k}$ for all sufficiently
small $\delta$, by its strictly negative linear term in $\lambda$.

For $m=2<k$ move only the column marginal. This reduces column
regret to at most $(1-\lambda)/2+\delta\le1/2$ for small $\delta$.
Row regret was at most $1/4+\delta$ and increases by at most $2\lambda$.
Finally on the $3\times3$ cube, near saturation of the bound $1/2$,
the best reply is uniformly separated from the others. Indeed, along
any sequence with $\delta\to0$ and one player's regret tending to
$1/2$, the inequality above forces the probability of any best reply
to tend to zero and each of the other two probabilities to tend to
$1/2$. A vanishing gap to a second reply is impossible by taking a
subsequence of games and laws converging to an exact CE and applying
the same inequality to both best replies at the limit. Thus for
some $\xi>0$, for all sufficiently small $\delta$, whenever original
product regret for a player is at least $1/2-\xi$, its best response
is unique with gap exceeding $\xi$. The response update for that
player is pure and remains best after the other update. Therefore
new regret is at most
\[
 (1-\lambda)((1-\lambda)(1/2+\delta)+\lambda)
 =1/2-\lambda^2/2+(1-\lambda)^2\delta\le1/2.
\]
Players below $1/2-\xi$ stay below $1/2$ by the perturbation bound.
Extra welfare cost in every case is at most $2\lambda$. Let $\delta$
tend to zero and use Theorem~\ref{thm:global} for necessity.
\end{proof}

\subsection{An exact third-column cost with two welfare anchors}\label{sec:anchors}

Consider a set of two-row games with $k\ge3$. Assume that
at every game and for each pure row there is a column distribution
against which that row is a best response and the payoff sum at the
resulting profile is at least $S=2W^*$. There is no best-response
requirement on this column distribution.
\begin{proposition}\label{prop:anchors}
Under this assumption and $1/8<\varepsilon\le1/2$, the continuous
loss infimum is at most $[1+(\sqrt{1/2}-\sqrt\varepsilon)^2]/2$.
The upper bound holds even with exact equivariance on any invariant
such set. It is sharp under equivariance on the entire class of
games satisfying the hypothesis.
\end{proposition}
\begin{proof}
Work first at a single game with $1/8\le e\le1/2$, $f=(\sqrt{1/2}-\sqrt e)^2$
and $d=2-S$. For row probability $x$ let $M$ be the best column
payoff, $D=M+d$, and $g$ the expected row gain of one over zero.
Call $x$ negative if no column distribution simultaneously gives
column regret at most $e$, payoff sum at least $1-d-f$ and
$g\ge-e/x$. A zero denominator makes the last condition vacuous.
Call $x$ positive by reflecting the two rows.

We claim there is no negative $x$ followed by a positive $1-y$,
including coincidence. Here is a useful sufficient test excluding
negativity at $x$. Write $E=e/x$ and
$\Delta=[1-2x]_+[1/2-E]_+$. Interpret these expressions by limits
at zero. Suppose a column mixture has $g\ge-E$, column regret at most
$C\in[0,e]$, and row payoff at least $Z$. Either of
\[
 C=0,\quad Z\ge0,\qquad\text{or}\qquad Z\ge 3C+\Delta
\]
suffices to exclude negativity.

Indeed, mix the two anchors with weight
$\lambda=\min(1/2,(b+E)/(1+b))$ on the zero-row anchor, where
$b\in[0,1]$ is the one-row anchor's gain. This auxiliary mixture
has $g\ge-E$. Its column payoff plus $d$ is at least
$v=x+(1-2x)\lambda\ge1/2-\Delta$. Its payoff sum plus $d$ is at least
$1+T$, with $T=0$ if $\lambda=1/2$, and
$T=(1-x)E+x(1-2\lambda)$ otherwise. To see this use the two
lower bounds $2-2x$ and $1+x-(1-x)b$ on the anchor payoff sums
plus $d$. If $D-v\le e$ the auxiliary mixture suffices.
Otherwise mix it with the proposed distribution using weight
$(e-C)/(D-v-C)$ on the auxiliary mixture. The payoff target holds if
\[
 (D-v-e)(1-f-D-Z+C)\le(e-C)(f+T).
\]
Maximizing the left over $D\ge v+e$, it suffices that
$[a+\Delta-Z+C]_+^2\le4(e-C)(f+T)$, where
$a=\sqrt{2e}-2e$, $a^2=4ef$ and $a\le2e$.
For $Z\ge3C+\Delta$ this holds by convexity in $C$ and checking
zero and $e$. For $C=0$ only $\Delta>0$ needs checking. Then
$1/4<x<1/2$, $E\ge1/4$, $\Delta\le1/8$, and one can replace
$\Delta$ by $[1/2-v]_+$ in this calculation.
If $v<1/2$ then $T\ge1/8$, so
$2a\Delta+\Delta^2\le 5/64$ is a preliminary estimate.
More sharply put $l=1/2-\lambda>0$. Then
$1/2-v=(1-2x)l\le l/2$, $l\le1/4\le E$, and $T\ge l$.
Hence $2a(1/2-v)+(1/2-v)^2\le5l/16\le 4eT$, as needed.

Suppose now that the claimed adverse pair occurs. Choosing a best
column at each point and applying the $C=0$ test on both sides shows
their gains are $-a_1,b_1$ with $a_1>E=e/x$ and $b_1>F=e/y$.
Put $s=1-x-y$, $w=(a_1-E)/(a_1+b_1)$, $w'=(b_1-F)/(a_1+b_1)$.
Mix the two columns using weight $w$ on the second at $x$ and
$w'$ on the first at $1-y$. Their switch gaps sum to at most $2s$.
Thus on one side, say $x$, the resulting column regret is at most
\[
 C=2s/(1/w+1/w')\le s(w+w')/2
 \le s(1-2e/(1-s))/2\le e.
\]
The last inequality uses $s(1-s)\le 2e$. The gain is $-E$ and
row payoff is at least $Z=(1-x)E+w b_1$.

Write $U=(1-x)E$, $H=E+F$, $P=a_1-E$, $Q=b_1-F$.
Directly $\Delta\le U/4$, since
$4(1-2x)(4x-1)\le 1-x$ on $[1/4,1/2]$.
Using $1/P+1/Q\ge4/(P+Q)$,
\begin{align*}
 (Z-\Delta)(1/w+1/w')
 &\ge 3U(1+H/(P+Q))+P+Q+F\\
 &\ge 3U+F+2\sqrt{3UH}\ge6s .
\end{align*}
The final scalar bound has the following finite rational verification.
For $8\le i,j$, $i+j\le64$, put
$E_0=8/(i+1)$, $F_0=8/(j+1)$, $U_0=(63-i)/(8(i+1))$.
Then
$12U_0(E_0+F_0)\ge [6(64-i-j)/64-3U_0-F_0]_+^2$,
checked by the included script. These are lower bounds for $E,F,U$
and an upper bound for $6s$ on each corresponding box of side $1/64$
with lower corner $(i,j)/64$. All pairs are covered.
Thus $Z\ge3C+\Delta$, a contradiction.

At any game take the interval from the supremum of positive points
to the infimum of negative points, with defaults zero and one.
It is nonempty. For any point in the interval, both one-sided
tests are feasible. Indeed infeasibility is open in the row probability
by compactness, the zero point cannot be negative and one cannot
be positive. Convexity then supplies a common witness because the
two one-sided row inequalities overlap as intervals in $g$.

To implement the choice continuously, take the closure of the
pairs $(G,S)$ over the domain, including all allowed relabelings
on invariant domains. Both anchors persist by compactness of their
witnesses. Over each game in this compact projection use the highest
$S$ from the closed set, denoted by $\overline S(G)$. It is upper
semicontinuous, equals $2W^*$ on the original domain by the Nash
closed graph, and retains both anchors. The preceding interval
has closed graph in the pair $(G,S)$, since strict infeasibility
at a fixed probability persists locally. Further, increasing $S$
enlarges both strict-infeasibility sets and so shrinks the interval.

Cover the compact projection by balls of a small common radius.
For each ball choose an interval point at a game maximizing
$\overline S$ in the corresponding closed ball. Average these
row probabilities by a continuous partition of unity subordinate
to the open balls. Include group translates and transport the
choices, using group-averaged weights if equivariance is desired.
Every resulting row probability has a feasible column mixture
up to arbitrarily small slack as the radius tends to zero.
Otherwise along a failing sequence take a limit game $G_0$ and
a limit $S_0$ of the evaluated levels. The minimum and maximum
contributing row choices limit along a subsequence into the interval
at $(G_0,S_0)$, by closed graph and nesting since all contributing
levels are at least the evaluated level. The same holds for their
average. A column witness there then works at the alleged failures
with slack, by continuity.

For the chosen continuous row rule, use a second small slack to
keep such a witness valid locally, by upper semicontinuity of
$\overline S$. Patch the local choices by a partition of unity,
which works because all the column constraints are linear in the
column distribution. Average the resulting column rule over
relabelings when relevant. Let $e$ increase to $\varepsilon$ and
the slack decrease to zero. Finally the center game of
Proposition~\ref{prop:spectator} belongs to the class. The simultaneous
interchange of rows and the first two columns forces $x=1/2$
under equivariance, giving the matching lower bound.
\end{proof}

\section{The joint frontier in arbitrary finite formats}\label{sec:hierarchy}

The binary formulas have two features that are easily lost when the
action lists grow. Feasibility at a threshold matters, and welfare is
measured against the \emph{best} equilibrium, which can disappear after
a small perturbation. We give an exact characterization by nested
finite optimization problems, then bounds on the approximation error.
These apply to arbitrary player counts and asymmetric action lists.

\subsection{The finite problems}

Fix a nonempty compact game domain $D$, invariant under a specified
finite relabeling group $\Gamma$, possibly trivial. Let $\omega$ be a
nondecreasing continuous modulus with $\omega(0)=0$. Replace the slope
test by $d_X(f(G),f(H))\le\omega(d(G,H))$ and denote the value by
$\Phi_D^\omega(\varepsilon,\eta)$. For public forecasts define
$K_D^\omega(\varepsilon,\tau,\eta)$ to be the least number of signals
sufficing at every game with conditional regret cap $\varepsilon$,
\emph{ex ante} loss cap $\tau$, symmetry defect at most $\eta$ and
modulus $\omega$ in joint TV. Write $K_D^c$ for continuity alone,
and take infeasible values to be infinite. A public draw may use
game-dependent probabilities. Its realization is disclosed before
independent play. Only the law of play must be stable. Use $\eta=1$
to remove the symmetry constraint.

Set $h_j=2^{-j}$. In every closed dyadic payoff box of side $h_j$
meeting $D$, store a game maximizing $W^*$ over its intersection with
$D$. This is possible since the graph of Nash play is compact and
$W$ is continuous. Include all earlier lists and all relabelings, giving
a nested finite set $F_j$. For every $G\in D$ some $H\in F_j$ satisfies
\begin{equation}\label{eq:anchors}
 d(G,H)\le h_j,\qquad W^*(H)\ge W^*(G).
\end{equation}
Merely taking a dense list without this second property can miss a
welfare constraint at a game with extra equilibria.

On $F_j$ the following tests use only finitely many real variables.
\begin{enumerate}
\item For each $G$ choose $x^G\in X$ with $R(G,x^G)\le\varepsilon$.
Require
\[
 d_X(x^G,x^H)\le\omega(d(G,H)),\qquad
 d_X(x^{\pi G},\pi x^G)\le\eta
 \quad(G,H\in F_j,\ \pi\in\Gamma).
\]
Minimize $\max_{G\in F_j} E(G,x^G)$ and call the answer $v_j^\omega$.
\item For a trial integer $k=1,\ldots,N=|A|$ choose
$\lambda^G\in\Delta_k$ and $k$ profiles $x^{Ga}\in X$. Require
\[
 R(G,x^{Ga})\le\varepsilon,\qquad
 Q^G=\sum_{a=1}^k\lambda_a^G P_{x^{Ga}},\qquad
 W(G,Q^G)\ge W^*(G)-\tau .
\]
Impose the preceding pair and symmetry tests on $Q$ in TV. Unused
slots can repeat any admissible profile. Write $k_j^\omega$ for the
first feasible $k$.
\end{enumerate}
For algebraic data and compact semialgebraic $D$ these are real
quantifier-elimination problems whenever the required modulus values
are effectively algebraic. One can use lexicographic tie breaking in
the box maximizations. Encode $W^*$ by requiring an equilibrium attaining
it and no equilibrium exceeding it. Products and absolute values give
polynomial and piecewise linear expressions. No support regularity is
required.

\begin{theorem}[General frontier and signal count]\label{thm:hierarchy}
At all nonnegative budgets, including equality cases,
\[
 {\quad \Phi_D^\omega(\varepsilon,\eta)=\sup_j v_j^\omega,
 \qquad K_D^\omega(\varepsilon,\tau,\eta)=\sup_j k_j^\omega .\quad}
\]
Both finite values are attained. For a fixed modulus the integer
sequence is eventually constant, allowing infinity. Every excluded
signal count has a finite obstruction.

For continuity alone range over strictly increasing sequences $\ell$
of positive integers and set
\[
 \omega_\ell(t)=\min\left(1,\inf_{i\ge1}
                 \{2^{-i}+2^{\ell_i}t\}\right).
\]
Then
\[
 {\quad
 \Phi_D^c(\varepsilon,\eta)=\inf_\ell\sup_j v_j^{\omega_\ell},
 \qquad K_D^c(\varepsilon,\tau,\eta)=\min_\ell\sup_j k_j^{\omega_\ell} .
 \quad}
\]
A welfare cap $\tau$ is attained in the independent problem precisely
when \emph{one} sequence makes every finite value at most $\tau$.
\end{theorem}
\begin{proof}
Restriction gives one direction. At a fixed modulus, all finite
problems have compact feasible sets when nonempty. If the supremum
is finite, take optimal assignments on ever larger lists, padding the
public ones to the common integer bound. Extract a diagonal subsequence
on the countable union of the lists. The limiting predictions obey
the modulus, hence extend uniquely and continuously to $D$. Pair
and symmetry tests persist by continuity. At any game take the
anchors in \eqref{eq:anchors}. Passing to limits preserves the required
welfare comparison, including at upward jumps. Regret passes by
continuity in the independent case. For a public law at this game,
extract a convergent subsequence of its anchors' weights and component
profiles. The limiting decomposition works by continuity of the product
map and regret. This argument needs no continuous choice of decompositions.
Carathéodory gives the bound $N$, since the laws lie in an
$(N-1)$-dimensional simplex. Monotonicity of the finite lists proves
stabilization of the integer sequence.

Each displayed modulus is continuous, including at zero by first
fixing a sufficiently large $i$. For $t>0$ only a finite prefix matters
since $\ell_i\ge i$. Conversely uniform continuity gives integers
$\ell_i$ so that input distances at most $2^{-\ell_i}$ imply output
distances at most $2^{-i}$. Enlarge them to be strictly increasing.
At greater distances the corresponding linear term already exceeds
one. Thus the rule has this modulus. Taking the union of these classes
proves both formulas and the attainment test. The integer infimum
is a minimum.
\end{proof}

The same construction with objective $r$ and a constraint on $e$
gives $C_D$ and $C_{D,L}$ without inverting an unattained value.
Requiring $E(G,x^{Ga})\le\tau$ separately gives the alternative
signal count under a conditional welfare cap. At a single game one
signal always suffices for the two economic caps if symmetry is free.
For a \emph{specified} law the count instead equals its minimum
product decomposition length with each factor profile in
$\NE_\varepsilon(G)$, exactly the second test with $Q^G$ fixed.
For $k=1$ the joint and marginal metrics satisfy
$d_X\le\TV(P_x,P_y)\le n d_X$, so ordinary continuity agrees, while
the same numerical Lipschitz constant need not.

\paragraph{Bits of public randomness.}
The formulas also apply to the infimum of the worst Shannon entropy of
the public draw, replacing the integer objective by the maximum over
the list of $-\sum_a\lambda_a^G\log_2\lambda_a^G$, with $0\log 0=0$.
Use an infimum over moduli. In any finite lottery with more than $N$
positive weights, the component laws have a nontrivial affine dependence.
Moving weights in both directions to the endpoints of the feasible
line segment preserves the law and eliminates a weight at either end.
Concavity ensures at least one endpoint does not increase entropy.
Iterate. The fixed-modulus proof now uses continuity of entropy on
$\Delta_N$. Logarithms take this objective outside the polynomial
decision claim. A fixed-length binary message identifying one of $k$
signals instead costs $\lceil\log_2 k\rceil$ bits. Neither measure
requires the probabilities to be dyadic.

\subsection{Finite error bounds at a fixed Lipschitz cap}

\begin{theorem}[Two-sided finite bounds]\label{thm:mesherr}
On the full cube let $d_0=nN$, $h=h_j$, $\omega(t)=Lt$ and choose any
$b>0$. Put $a=L(b+2h)+d_0h/b$ and denote the first finite optimum at
regret budget $r$ by $v_j(r)$. Then
\[
 v_j(\varepsilon)\le\Phi_D(\varepsilon,\eta,L)
 \le v_j(\varepsilon-2h-2na)+h+na ,
\]
with negative budgets infeasible. The upper estimate comes from a
rule attaining the same $L$ and symmetry cap. Thus every feasible finite
pair of regret and welfare budgets yields an actual pair with respective
increases at most $2h+2na$ and $h+na$. Taking $b=\sqrt h$ gives
order $\sqrt h$ for fixed format and $L$. With only binary or singleton
lists one may take $a=Lh$ instead.
\end{theorem}
\begin{proof}
Extend a finite assignment to a bounded measurable function $f_0$ on
the ambient Euclidean space by clipping the input to the cube and
averaging the assigned profiles of \emph{all} nearest list points in
sup distance. This respects the symmetry bound by invariance of the
list and convexity of the metric. For any two inputs,
\[
 d_X(f_0(u),f_0(v))\le L(\|u-v\|_\infty+2h)
\]
by comparing every pair of contributing list points. Average $f_0$
over a cube of radius $b$ around the input. We claim this average has
slope at most $L(1+d_0h/b)$.

Indeed, couple two such uniform cubes translated by a vector $v\ne0$.
Keep their overlap fixed and couple the remaining lengths on each line
parallel to $v$ by translation in the direction of $v$. On each line
the two intervals have equal lengths and the leftover intervals are
translates. The expected sup distance is $\|v\|_\infty$ because all
displacements are nonnegative multiples of $v$ and their mean is $v$.
The moved fraction is at most $d_0\|v\|_\infty/(2b)$ by the coordinate
overlap bound. Apply the last display only to moved mass, proving the
claim. This averaging preserves symmetry error since the noise cube
is invariant under coordinate permutations.

Mix the average in profile space with the uniform profile, retaining
weight $(1+d_0h/b)^{-1}$ on the average. This restores the slope cap
and moves it at most $d_0h/b$. For $G$ and its anchor $H$, every
contributing list point was within $b+2h$ of $H$. Thus the resulting
profile is within $a$ of $x^H$. The payoff and coupling estimates in
Section~\ref{sec:model}, together with \eqref{eq:anchors}, give the
claimed losses. In the binary case extend each probability separately
by the midpoint of its lower and upper Lipschitz envelopes, clipped
to $[0,1]$. These are exact extensions in the maximum metric.
Average the group conjugates of the extension for exact equivariance
when $\eta=0$. For arbitrary $\eta$ one may instead use the envelope
midpoint itself. It commutes with action complementation and is
nonexpansive in the sup norm of the data, preserving the defect
bound. Comparison to $H$ now costs only $Lh$.
\end{proof}

For unrestricted public mixtures there is also a constructive bound.
Use the second finite problem with $k=N$, average nearest \emph{laws}
and smooth as above. Instead of mixing with a uniform law, precompose
the smoothed function with contraction toward the central constant
game by factor $(1+d_0h/b)^{-1}$. This restores the slope, preserves
the symmetry cap and moves inputs by at most $d_0h/b$. Every contributing
list game lies within $w=b+h+d_0h/b$ of $G$. Thus conditional regret
rises by at most $2w$. The resulting law is within $L(w+h)$ of the
anchor law, so welfare loss rises by at most $h+L(w+h)$. Compress to
$N$ signals among the finitely many contributing components.
This interpolation need not preserve a smaller signal budget.
The finite tests in Theorem~\ref{thm:hierarchy} still apply to each
smaller budget.

\subsection{One sequence for the entire limiting frontier}\label{sec:closure}

For vanishing regret, and more generally for approach to any budget
from above, there is a simpler answer than the search over continuity
moduli. It uses ordinary finite optimizations without any slope input.
At a proposed point $(\varepsilon,\tau)$ put
\[
 d_\eta(\varepsilon,\tau)=
 \inf_{f\ {\rm continuous},\ s(f)\le\eta}
 \max\{0,r(f)-\varepsilon,e(f)-\tau\}.
\]
This is the smallest common relaxation in the two economic caps,
as an infimum. Keep the lists and anchors of Section~\ref{sec:hierarchy}
and for a finite assignment $x$ put
\[
 A_j(x)=\max_{G,H\in F_j:\ d(G,H)\le4h_j}d_X(x^G,x^H).
\]
Calculate the finite number
\[
 D_j(\varepsilon,\tau)=\min_{x:\,s_{F_j}(x)\le\eta}
 \left[
 \max\{0,\max_{G\in F_j} R(G,x^G)-\varepsilon,
             \max_{G\in F_j}E(G,x^G)-\tau\}
 +2n A_j(x)+2h_j\right],
\]
where $s_{F_j}$ uses the same relabelings as on the domain.

\begin{theorem}[A finite sequence without a prescribed modulus]\label{thm:distance}
For arbitrary compact invariant $D$ of any fixed finite format,
\[
 D_j\ge d_\eta,\qquad
 D_j\longrightarrow d_\eta\quad\text{uniformly on }[0,1]^2 .
\]
Taking running minima gives decreasing upper bounds. In particular
\[
 {\quad
 \lim_{\delta\downarrow0}\Phi_D^c(\varepsilon+\delta,\eta)
 =\min\{\tau\in[0,1]:\lim_j D_j(\varepsilon,\tau)=0\} .
 \quad}
\]
The empty minimum is infinite. Setting $\varepsilon=0$ determines the
low-regret frontier. The whole right-limit curve is determined by
one sequence of finite problems on the same lists.
\end{theorem}
\begin{proof}
Given the finite assignment interpolate its profiles with weights
proportional to $[2h_j-d(G,H)]_+$ for $H\in F_j$. The denominator
is at least $h_j$ by \eqref{eq:anchors}. This Lipschitz rule has
symmetry error at most $\eta$, since the weights commute with
relabelings. Every contributing point is within $3h_j$ of the
benchmark anchor of $G$. The interpolated profile is therefore
within $A_j$ of its assigned profile. Comparing with the anchor
gives regret increase at most $2h_j+2nA_j$ and loss increase at
most $h_j+nA_j$. This proves the upper-certificate assertion.

Conversely restrict any continuous admissible rule to the lists.
Its oscillation term tends to zero by uniform continuity. Taking
the infimum proves convergence. Each $D_j$ and its limit are
$1$-Lipschitz in the budget pair in the maximum metric, giving
uniform convergence by a finite net. Finally $d_\eta=0$ precisely
when for every positive slack there is a rule satisfying both
relaxed caps with the original symmetry budget. Monotonicity in
regret and approximation of an infimum give the displayed formula.
\end{proof}

Thus the zero set of a continuous function obtained from finite
optimizations gives the entire closed upper region of simultaneously
approachable budgets. It is important to keep the oscillation cost
\emph{inside} the minimization. A finite list can otherwise jump
between locally incompatible choices at no cost. At a right-continuity
point of the frontier the formula also gives its value at the target.
At a jump use Theorem~\ref{thm:hierarchy}. For instance the formula
above returns $1/2$ at regret $1/8$ on the binary cube, whereas the
unrelaxed value is infinite.

\subsection{Finite witnesses for strict feasibility}\label{sec:strict}

The order of the quantifiers over moduli and lists in
Theorem~\ref{thm:hierarchy} is important. A fixed modulus can give a
finite certificate of failure. With free continuity we can obtain
finite certificates in the other direction under slack.

\begin{theorem}[Semialgebraic witnesses]\label{thm:strict}
On a compact semialgebraic domain of a fixed finite format, suppose
a continuous independent rule or a continuous public law with at most
$k$ signals meets \emph{strict} uniform regret and welfare budgets.
Allow either exact equivariance or a strict positive symmetry budget.
There is a continuous semialgebraic rule of the same kind, arbitrarily
close uniformly, meeting these requirements with the same $k$.
With algebraic input data, strict feasibility therefore has a search
that terminates with a finite verifiable witness whenever feasible.
\end{theorem}
\begin{proof}
Take intermediate budgets strictly between the actual worst costs and
the given bounds. Use a sufficiently fine semialgebraic triangulation
of the domain. For every closed simplex image $C$, let $B_C$ consist
of outputs feasible at \emph{every} $H\in C$ for the intermediate
economic budgets. At each $H$ a public decomposition may depend on
$H$. These are closed sets by compactness at fixed $H$, and
semialgebraic by real quantifier elimination. The original forecast
$f$ maps $C$ into $B_C$. Indeed for $G,H\in C$, the decomposition at
$G$ remains within the intermediate regret cap at $H$ by the payoff
bound. For welfare compare $f(G)$ directly to $f(H)$ at $H$ by
uniform continuity. The latter already satisfies the comparison to
$W^*(H)$. This avoids any continuity assumption on that benchmark.

Triangulate the output space compatibly with all the $B_C$, making them
subcomplexes, and refine to arbitrarily small image diameter. Here
we use the semialgebraic triangulation theorem (Coste, \S1.4).
The triangulations may respect the relabeling group. To see this in
the present setting, in the ambient coordinate cube first sort the
coordinates into one weak ordering. Triangulate this closed chamber
compatibly with its equality faces, the intersections with every
coordinate permutation of the space in question, and every permuted
marked set. Reflect this triangulation into all chambers by coordinate
permutations. Where coordinates tie, the differing permutations of
the tied block fix the common face pointwise. Hence the copies glue
along matching subcomplexes. Restrict to the desired space. One
barycentric subdivision ensures that a group element stabilizing a
simplex fixes its vertices, since they correspond to a chain of faces
of distinct dimensions. Subdivisions can be made arbitrarily fine by
uniform continuity of the triangulating homeomorphisms.

Subdivide the input further until for each input vertex $v$ the image
of its open star lies in the open star of some output vertex $w(v)$.
This follows from a Lebesgue number for the pullback star cover.
For exact equivariance choose on orbit representatives and transport.
The stabilizer of $v$ fixes $w(v)$ because it stabilizes the unique
open simplex containing $f(v)$ and $w(v)$ is one of its vertices.
At any point $G$, the images of all vertices having positive input
barycentric coordinates are vertices of the simplex carrying $f(G)$.
Their affine interpolation in triangulation coordinates therefore
defines a simplicial map whose output remains in every $B_C$ containing
$f(G)$. The physical output is uniformly close, sufficient also for a
strict symmetry budget. This proves the assertion after transporting
back by the semialgebraic homeomorphisms.

Finally enumerate finite polynomial descriptions of possible graphs,
allowing existentially chosen real coefficients. Totality, single
valuedness, continuity, symmetry, and the economic tests with uniform
positive slack are first-order conditions over the reals. Eliminating
quantifiers verifies a successful description and permits algebraic
sample coefficients. No upper bound on description size is asserted.
\end{proof}

\begin{corollary}[Arbitrary accuracy along a tolerance ray]\label{cor:ray}
Take compact semialgebraic $D$ and require exact equivariance under
any chosen group, including the trivial group. Fix $k$ and enumerate
semialgebraic graph descriptions with real coefficient parameters.
Among the first $j$ descriptions take the infimum $d_{k,j}$ of
the common nonnegative relaxation of $(\varepsilon,\tau)$ needed
by a continuous equivariant law with at most $k$ signals described
by one of them. Include the constant uniform product law from the start.
For algebraic input each number is a finite real-algebraic optimization.
Then
\[
 \lim_{s\downarrow0}K_D^c(\varepsilon+s,\tau+s,0)
    =\min\{k\le N:\lim_{j\to\infty}d_{k,j}=0\}.
\]
On any ray where both economic budgets increase strictly and are
positive, the test gives the actual count except possibly at up to
$N-1$ transition points. At those points Theorem~\ref{thm:hierarchy}
gives the inclusive test. At the origin the formula gives the eventual
high-accuracy count for \emph{all} sufficiently small pairs of positive
tolerances, regardless of their ratio.
\end{corollary}
\begin{proof}
The law is the object described by the graph. The conditional
profiles are separately quantified at each game. At any extra positive
slack Theorem~\ref{thm:strict} supplies a semialgebraic witness when
there is a continuous one, proving both directions of the limit test.
Theorem~\ref{thm:grid} and monotonicity make the positive-budget
count an integer between one and $N$. Hence it changes at most
$N-1$ times on such a ray. Strict increase here means a straight
ray with both direction coordinates positive, so approaching along
it or the positive diagonal gives the same right limit by comparison.
Near the origin, squeeze between the counts on the diagonal at the
smaller and larger of the two budgets.
\end{proof}

\section{What happens as regret tends to zero?}\label{sec:rigidity}

On the full cube with two or more active players there is no continuous
independent low-regret limit. The obstruction of
Theorem~\ref{thm:fullbinary}, lifted to arbitrary action lists as in
Proposition~\ref{prop:manybinary}, applies whatever welfare loss is allowed.
For a single active player the unrestricted continuous limit on the
full cube is zero. For example assign weights proportional to
$[u_i(a)-\max_b u_i(b)+t]_+$ for $t>0$, where opponents have singleton
lists. This incurs regret at most $t$, but need not select the best
social outcome at indifference. To ensure welfare as well, use the
public mesh of Theorem~\ref{thm:grid}. Every mixture with only one
active coordinate is a product, and averaging preserves the two
bounds by linearity of each deviation gain and of welfare.
The no-active-player case is immediate.

\begin{proposition}[General limit tests]\label{prop:limit}
On every compact $D$ and for fixed $\eta$,
$\lim_{\varepsilon\downarrow0}\Phi_D^\omega(\varepsilon,\eta)
=\Phi_D^\omega(0,\eta)$ for each fixed modulus, including infinite
values. With continuity alone the limit is at most $\tau$ exactly
when the following holds for every $\rho>0$. There is a continuous
$f$ with $s(f)\le\eta$ such that for \emph{every} $G\in D$ and
$y\in\NE(G)$, the triple $(G,f(G),y)$ lies within $\rho$ of
\[
 Z_\tau=\{(H,x,z): H\in D,\ x,z\in\NE(H),\
                     W(H,z)-W(H,x)\le\tau\}
\]
in the maximum of the three metrics.
\end{proposition}
\begin{proof}
At fixed modulus use compactness of the class in the uniform norm
and the uniform Lipschitz bound $n$ for welfare loss in the profile
at a fixed game. For the forward implication with free continuity,
take rules of regret tending to zero and worst loss at most
$\tau+o(1)$. If the distance test failed along a subsequence,
compactness would give a limiting triple in $Z_\tau$, a contradiction.
In the other direction, proximity gives regret at most $(2+2n)\rho$
and comparison to each equilibrium within $\tau+(2+2n)\rho$, by
the coupling inequalities. Let $\rho$ decrease to zero.
\end{proof}

\begin{theorem}[Rigidity and rates for finite equilibrium sets]\label{thm:rigid}
Suppose $D$ is compact and locally connected, and $\NE(G)$ is finite
at every $G\in D$. For every $\eta$, either continuous rules of
symmetry defect at most $\eta$ have regret bounded away from zero, or
\[
 \lim_{\varepsilon\downarrow0}\Phi_D^c(\varepsilon,\eta)
 =\min_{\substack{f\ \mathrm{continuous},\ s(f)\le\eta\\ f(G)\in\NE(G)}}
                   \ \sup_{G\in D}E(G,f(G)).
\]
The same alternatives hold if each Nash set is totally disconnected.
If $D$ is compact semialgebraic with finite Nash sets, there are only
finitely many exact continuous selectors. The alternatives and finite
limit can be determined by a finite procedure for algebraic data.
If moreover $D$ is compact semialgebraic, then in the finite-limit case
there are constants $A,\gamma>0$ such that for all sufficiently small
positive $\varepsilon$,
\[
 0\le\Phi_D^c(0,\eta)-\Phi_D^c(\varepsilon,\eta)
                  \le A\varepsilon^\gamma .
\]
This allows singular games, changing numbers of equilibria, and any
number of players.
\end{theorem}
\begin{proof}
Take continuous $f_j$ with $r(f_j)\to0$. For any desired diameter,
at each center $G$ cover its finite Nash set by disjoint open
neighborhoods of smaller diameter. For a compact totally disconnected
metric set the same step follows by a finite partition into relatively
clopen sets of small diameter and disjoint ambient neighborhoods.
For completeness, intersect all clopen neighborhoods of a point.
This intersection is connected. Otherwise separate its two compact
parts by disjoint open sets, and use compactness of the complement
of their union to find a finite intersection of clopen neighborhoods
lying in that union. Its part on the side of the point is clopen and
excludes the other part, a contradiction. Total disconnectedness
therefore makes the intersection a singleton. Compactness now gives
arbitrarily small clopen neighborhoods, and a finite cover can be
refined to a disjoint partition.

All sufficiently low-regret profiles at all sufficiently nearby games
belong to that union of open sets, by compactness and continuity of
regret. Shrink the input neighborhood to a connected open neighborhood.
For large $j$ its entire image lies in one member of the disjoint
cover. A finite input subcover and its Lebesgue number give
equicontinuity of the tail at the chosen scale. The finitely many
initial maps present no problem. Arzel\`a--Ascoli now gives a uniformly
convergent subsequence with exact continuous Nash limit. Symmetry and
worst welfare loss pass to uniform limits. Applying this argument to a
minimizing sequence proves the dichotomy and attainment.

\emph{Finite procedure.}
Use Hardt's semialgebraic triviality theorem on the equilibrium graph
projected to $D$, then a compatible triangulation of $D$ (Coste,
\S\S1.4 and 1.6). Each open simplex image $C$ is connected and
admits a finite list of distinct continuous semialgebraic branches
exhausting the Nash sets there. An exact continuous rule chooses one
index on each such cell by local separation. Enumerate these finite
assignments and keep precisely those with global continuity and
$s\le\eta$. Both tests and the worst welfare comparison use real
quantifier elimination. A constructive alternative for finding the
cells is to enumerate semialgebraic descriptions of a finite partition,
homeomorphisms from open simplices and disjoint exhaustive continuous
branch lists. These requirements are first-order and the two theorems
ensure a successful finite description. This explains effectiveness
without requiring an oracle for connectedness.

\emph{Uniform control of oscillation.}
We detail the quantitative step since isolated equilibria may coalesce.
We use the elementary growth property that a positive one-variable
semialgebraic function near zero has a power lower bound, and one
tending to zero has a positive-power upper bound (Lee and Pham, 2020,
Lemma 2.2). In semialgebraic families the relation of belonging to
the same connected component of a fiber is semialgebraic. Indeed,
trivialize over finitely many parameter pieces and pull back the
finitely many components of each model fiber.

For small $t>0$, take $r(t)$ to be $t$ plus the supremum over pairs
$G,H\in D$ at distance at most $t$ of the least radius, interpreted
as an infimum, for which they belong to the same component of
$D\cap\overline B(G,r)$. Nearby pairs have such a radius uniformly
tending to zero by the finite-cover argument with connected open sets
of small diameter. The function is semialgebraic by the component
relation. The image of this component under any continuous rule of
regret at most $t$ lies in a component of
\[
 \{x:R(G,x)\le t+2r(t)\}.
\]
The supremum of the diameters of these latter components over $G$
is semialgebraic and tends to zero. Otherwise take centers converging
to $G_0$ and use disjoint small neighborhoods of $\NE(G_0)$ as
before. Hence there are $M,\alpha>0$ such that
\begin{equation}\label{eq:osc}
 d_X(f(G),f(H))\le Mt^\alpha
 \quad\text{if }r(f)\le t,\quad d(G,H)\le t
\end{equation}
for continuous $f$ and sufficiently small $t$. An identically zero
bound is harmless.

\emph{Matching branches.}
In each open simplex take the compact connected core on which all
barycentric coordinates are at least $t$, and transport it to $C$.
These cores increase to exhaust their cells. Their union approaches
$D$ in Hausdorff distance at most $M_1 t^\beta$ for some $\beta>0$,
by compactness and semialgebraic growth. On all cores take the minimum
separation of distinct branches, capped at one, using one if there
is no pair. It is positive at each $t$. Let $\rho(t)$ be the smaller
of $t$ and a quarter of this separation. Over the cores, the minimum
regret outside the open $\rho(t)$-tubes of all branches is positive
by compactness, using one if empty. It is semialgebraic and hence
at least $c t^d$ for some $c,d>0$ and small $t$.

Set $t=\varepsilon^{1/(d+1)}$. Every continuous rule of regret
$\le\varepsilon$ is then within $\rho(t)$ of one fixed branch index
on each core by connectedness. For all sufficiently small $\varepsilon$,
any index assignment so obtained with $s(f)\le\eta$ must define a
global continuous exact selector with defect at most $\eta$. Otherwise
one failing assignment would recur on a sequence tending to zero.
A uniformly convergent subsequence as above would agree with those
branches on every cell by exhaustion, contradicting failure.
Compare the rule to this exact selector at a nearest core point, then
apply \eqref{eq:osc} to both at scale $\max(\varepsilon,M_1t^\beta)$.
Their uniform distance is bounded by
$t+2M\max(\varepsilon,M_1t^\beta)^\alpha$. Multiplying by $n$ bounds
the welfare difference and gives the claimed rate.
\end{proof}

\paragraph{Why the hypotheses matter.}
Take two players, the first with two tickets paying $1/2\pm t$,
the other with one ticket and constant payoff. On $[-1/2,1/2]$ the
limit with free continuity is zero by a shrinking ramp, while no
exact continuous selector exists. If the first ticket is favored
for $t>0$, the choice $[1/2+Lt]_{[0,1]}$ has worst regret $1/(8L)$
for $L\ge1/2$. At zero there is an entire interval of equilibria.
Allowing every modulus separately at every positive regret is an
essential part of the limit question.

\section{Axioms for public randomization and exact recovery}\label{sec:publicaxioms}

Fix $n\ge2$ and $\varepsilon\ge0$. Allow all finite nonempty action
lists and payoffs in $[0,1]$. For each game a correspondence $F$ returns
a nonempty compact set of laws on the joint actions. A law is
\emph{accepted} if it belongs to this set. The public interpretation
of convex combinations of Nash laws at zero tolerance is classical
(see, for example, Lovo and Tomala, 2015, p.~12, and Kline and Tamer, 2024, n.~13). The aim here is to
identify the entire correspondence at any tolerance by tests on laws,
local changes of two action labels and elementary private decisions.
The axioms govern admissibility. They do not specify which permissible
law a forecaster chooses.

\paragraph{Axioms on laws.}
\begin{enumerate}
\item \emph{Public mixing.} A lottery between any two accepted laws
in the same game is accepted.
\item \emph{Public resolution.} Under an accepted law $q$, suppose that
observing an own-action event $B\subseteq A_i$ of positive probability
changes the probability of some event $C\subseteq A_{-i}$. Then $q$
can be split as a strictly positive mixture of two distinct accepted
laws in that game. The split need not be conditioning on $B$.
\end{enumerate}
The second test says that dependence cannot be irreducible when every
source of common variation can be disclosed. It refers to conditional
frequencies and decomposability. It assumes no incentive inequalities.

\paragraph{Axioms on independent forecasts.}
The remaining tests concern membership of $P_x=\bigotimes_i x_i$.
A private decision game has $u_i(a)=v_i(a_i)$ for every player.
\begin{enumerate}
\setcounter{enumi}{2}
\item \emph{Binary calibration.} In a private decision game with two
tickets per player paying $l_i\le h_i$, accept $P_x$ exactly when
$(h_i-l_i)x_i(\mathrm{low})\le\varepsilon$ for each player.
\item \emph{Ticket substitution.} In a private decision game, retain
the original tickets and allow additional tickets that pay the expected
reward of specified lotteries on them. Acceptance of a product law is
unchanged by replacing each additional ticket by its independent
lottery, aggregating probabilities on the old tickets. Renaming tickets
does not matter. A one-ticket list can be compared to a duplicate pair
by this same test.
\item \emph{Local averaging.} Fix distinct players $i,j$. Choose two
labels of $i$ and a row-stochastic matrix $T$ acting as the identity
outside their two-by-two block, with $x_i T=x_i$. In $j$'s payoff
table only, replace
\[
 u_j(a_i,a_{-i})\quad\text{by}\quad
 \sum_b T(a_i,b)\,u_j(b,a_{-i}).
\]
The same product law $P_x$ is accepted before this change if and only if
it is accepted afterwards.
\end{enumerate}
The last test permits changing the dependence of one player's payoff on
two labels of another, preserving the forecast frequencies. No such
invariance is required for dependent laws. The transformation may change
the game substantially at other forecasts.

\begin{lemma}[Finite averaging]\label{lem:localavg}
Given a probability vector $p$ and a real column vector $v$, finitely
many two-label transformations $T$ with $pT=p$ make $v$ constant at
$p v$. Already constant columns remain constant. The same statement
holds simultaneously for any finite list of columns.
\end{lemma}
\begin{proof}
Write $m=pv$. If the positive-weight entries are not constant, choose
$i,j$ with $p_i,p_j>0$ and $v_i>m>v_j$. Set
\[
 d=\frac{\min\{p_i(v_i-m),p_j(m-v_j)\}}{v_i-v_j}.
\]
Use off-diagonal entries $d/p_i,d/p_j$ in the two rows, filling the
diagonals to sum to one. They lie in $[0,1]$, preserve $p$, and put at
least one more positive-weight entry at $m$. Never move a settled entry
again while processing that column. Finally let each zero-weight row
copy one positive-weight row, leaving the latter unchanged. This also
preserves $p$. Process the remaining columns in turn. Constant columns
are fixed by every stochastic matrix, and the other columns retain their
original means. No rationality of the weights is required.
\end{proof}

\begin{theorem}[Public-law characterization]\label{thm:publicaxioms}
The unique nonempty compact-valued correspondence satisfying the five
tests on all games of the stated domain is
\[
 \mathcal P_\varepsilon(G)=
 \operatorname{conv}\{P_x:x\in\NE_\varepsilon(G)\}.
\]
It has a closed graph at fixed action counts, is equivariant, and
projects exactly under exact clone expansions. No closed-graph or
game-mixture axiom is needed for uniqueness.
\end{theorem}
\begin{proof}
First fix $x$. For one ordered pair $i,j$, use
Lemma~\ref{lem:localavg} on the columns of $u_j$ indexed by all
$a_{-i}$, with averaging weights $x_i$. This removes $i$'s effect on
$j$'s payoff. Proceed through all ordered pairs. Later operations
preserve constancy in any previously removed coordinate, and the
averages over different coordinates commute. By local averaging,
membership is equivalent to membership in the private decision game
with ticket values
\[
 v_j(b)=\sum_{a_{-j}}u_j(b,a_{-j})\prod_{i\ne j}x_i(a_i).
\]
For each list of size at least two retain a lowest and a highest ticket,
using distinct labels even when all values coincide. Every other
ticket is a lottery over the two in expected reward. Duplicate
singleton lists as needed. Ticket substitution and binary calibration
now give exactly
$\max_b v_j(b)-\sum_b x_j(b)v_j(b)\le\varepsilon$ for each $j$.
Thus the accepted products are precisely the stated generators.

An extreme accepted law satisfies independence of each coordinate
from the vector of all others by public resolution. Factoring off
one coordinate and repeating on the remaining marginal proves joint
independence. By the finite-dimensional extreme-point theorem the
compact convex set $F(G)$ is generated by these extremes. Conversely
it contains every mixture of its accepted products. This proves equality.

For existence, the indicated convex hull is nonempty by Nash existence
and compact by Carathéodory's theorem. The same finite bound on mixture
length allows a subsequence proof of closed graph, using continuity of
regret. Public mixing holds by construction. A dependent law cannot
be an extreme point since it has a finite decomposition into products,
so public resolution holds. Importantly, convexification introduces
no new accepted products. For each fixed player and constant deviation
the gain is linear in the joint law and is at most $\varepsilon$ on
every generator. At a product, these inequalities are exactly the
regret test. This proves binary calibration and ticket substitution.
The local averaging change preserves every player's expected payoff
from every own action against the others' product marginals, proving
the last axiom. Relabeling transports generators, and an exact clone
projection preserves their payoffs and regret in both directions by
arbitrary lifting. Projection is linear on joint laws, hence commutes
with the convex hull.
\end{proof}

\paragraph{Why each test has content.}
For $0\le\varepsilon<1$ each test can be violated while retaining
the other four. Without public mixing take only the generating products.
The two pure conventions in binary coordination witness failure.
Without public resolution take $\CE_\varepsilon$, whose product slice
is the same. In unit binary coordination the law
$(q_{AA},q_{AB},q_{BA},q_{BB})=((1-\varepsilon)/3,
(1+2\varepsilon)/3,0,(1-\varepsilon)/3)$ has recommendation regret
$\varepsilon$. In any decomposition into accepted products the zero
$BA$ cell forces each product to have either row always $A$ or column
always $B$. In the former case the column player's regret equals the
$AB$ mass, and in the latter the row player's regret equals that mass.
Thus any such mixture has $AB$ mass at most $\varepsilon$, a contradiction.
For more players append indifferent single-action players.

Without binary calibration accept all laws. Without ticket substitution
use tolerance one whenever some list has at least three actions and
the stated tolerance otherwise. Duplicating a ticket in a binary decision
with rewards zero and one then permits sure play of the losing ticket.
Without local averaging use the stated correspondence in private decision
games and all laws otherwise. For example, let one player be indifferent
with a uniform binary action and let a second player's two actions pay
zero and a reward taking values $1$ and $1-\delta$ according to the
first player's action, respectively, with $0<\delta<1-\varepsilon$. Averaging the two
labels creates a private decision where sure play of the first action
fails calibration, although it was initially allowed.

\begin{corollary}[When the public forecast reduces to independent play]
\label{cor:publicrecovery}
Fix $G,\varepsilon$ and put $M_i=\{x_i:x\in\NE_\varepsilon(G)\}$.
All publicly admissible laws are independent exactly when at most one
$M_i$ is nonsingleton. At $\varepsilon=0$ this is precisely equality
with the set of independent Nash laws. For any tolerance,
$\mathcal P_\varepsilon(G)=\CE_\varepsilon(G)$ exactly when every
vertex of the latter polytope is independent.
\end{corollary}
\begin{proof}
If only one marginal varies, averaging the generating laws preserves
the product form and the product-slice argument gives the incentive
bound. Conversely take two generators with different marginals at
$i$ and $j$. Their equal lottery has covariance of absolute size
$\TV(x_i,y_i)\TV(x_j,y_j)/4$ between indicators of events attaining
the two marginal distances. This precludes independence. If no pair
differs at two coordinates, compare all generators to a single one.
Any changes in two distinct coordinates by separate generators would
make those generators differ at both. This proves the first equivalence.
For the last, use the inclusion in $\CE_\varepsilon$, compact generation
by products and the product-slice identity. An extreme point of the
polytope belonging to the public hull must itself be a generator.
\end{proof}

\subsection{Quantitative recovery and positive tolerance}

For $M_i$ as above let $D_i$ be its TV diameter, and write
$d_i(x,y)=\TV(x_i,y_i)$. The two largest marginal diameters determine
the order of the maximal departure from independence.

\begin{proposition}\label{prop:diams}
For every game and tolerance, with $x,y$ ranging over $\NE_\varepsilon(G)$,
\[
 \frac{\max_{i<j}D_iD_j}{20}
 \le\frac14\max_{x,y}\max_{i<j}d_i(x,y)d_j(x,y)
 \le\max_{q\in\mathcal P_\varepsilon(G)}\kappa(q)
 \le \sum_{i<j}D_iD_j .
\]
With at least two nonsingleton action lists and $\varepsilon>0$,
the maximum is at least $\min(1,\varepsilon)^2/16$ at \emph{every}
game. Thus at positive tolerance exact equality with the independent
$\varepsilon$-Nash laws holds precisely for formats with at most one
active player.
\end{proposition}
\begin{proof}
For a pair $i,j$ choose profiles $a,b$ attaining $D_i$ and set
$r=d_j(a,b)$. Among a pair attaining $D_j$, some endpoint $c$ has
$d_j(a,c)+d_j(b,c)\ge D_j$ by the triangle inequality. Both summands
are at least $(D_j-r)/2$, and at least one corresponding $i$-distance
is at least $D_i/2$. The maximum product is therefore at least
$D_i\max(r,(D_j-r)/4)\ge D_i D_j/5$.

The equal lottery used in Corollary~\ref{cor:publicrecovery} has
indicator covariance of absolute value $d_i d_j/4$. This functional
is $1$-Lipschitz in TV. At event probabilities $a,b$ its derivative
on the four cells, in order $00,10,01,11$, has entries
$0,-b,-a,1-a-b$, whose range has length at most one. Integrate on the
segment between two laws. Products have zero covariance.

For the upper bound take a random generating profile $Y$ implementing
the law, let $Z=\bigotimes_{j>1}Y_j$, and use an independent copy
$(Y',Z')$. The signed difference between the law and the product of
its first marginal with its remaining joint marginal is
\[
 \tfrac12\mathbb E[(Y_1-Y'_1)\otimes(Z-Z')].
\]
Half of its $\ell^1$ norm is at most $D_1\sum_{j>1}D_j$ by coupling.
Repeat on the remaining coordinates. This bounds TV to the product
of the pooled marginals, hence also the minimum.

Finally start at an exact equilibrium. Independently construct two
new profiles, each by changing just one of two different active
players' marginals by $t=\min(1,\varepsilon)/2$ in TV. Mass can be
moved to any label of probability at most $1/2$. Every deviation
gain changes by at most $2t$, so both are generators and their two
marginal distances equal $t$. This proves the uniform lower bound.
\end{proof}

The quadratic order is sharp. In the binary private decision game
with rewards zero and one, a bad action has marginal probability at
most $\varepsilon$ in every generating profile. Both diameters are
at most $\varepsilon$. More generally, if every player has a strictly
dominant action of minimum margin $\Delta>0$, then
$D_i\le\varepsilon/\Delta$ since every marginal places at most that
mass outside the dominant action. The bound is quadratic for distance
to independence even though distance to the exact dominant profile
can be linear. At any fixed game $\mathcal P_\varepsilon(G)$ converges
in Hausdorff TV to $\mathcal P_0(G)$ by nested compactness and bounded
mixture length. Thus its maximal departure from independence tends to
zero exactly under the one-varying-marginal condition at exact Nash.

\paragraph{A welfare requirement.}
At zero tolerance, maximizing a linear welfare objective over
$\mathcal P_0$ selects precisely the convex hull of the welfare-best
Nash laws. The same marginal test applied just to that subset characterizes
whether every maximizing law is an independent Nash law. With a strictly
positive ex ante loss allowance at zero regret the original full-set
test is again necessary. If some Nash generator differs in two
marginals from a fixed best one, give it sufficiently small positive
weight beside the best one. If each differs in at most one coordinate
but two different coordinates vary, mix the two singly changed
generators with small positive weights $\alpha,\beta$ beside the best
one. The cross covariance of their distinguishing indicators has
absolute value $\alpha\beta d_i d_j>0$, where each distance is to
the best profile. Both constructions meet the allowance. Thus welfare
ties and a strictly positive welfare budget can give different answers.

\section{Why general-sum games can need more public signals}\label{sec:general-signal}
Here a public signal selects a product profile with regret at most
$\varepsilon$ conditional on that signal. The output law must be
continuous, and its \emph{ex ante} loss against the best Nash welfare
must be at most $\tau$. The bounds below allow arbitrary labeling,
discontinuous decompositions and even a different number of signals
at different games.

\begin{lemma}[Forcing simultaneous use of isolated equilibria]\label{lem:branchforce}
Consider an interior normalized finite game with finitely many Nash
profiles. Suppose that on a neighborhood they are given by distinct
continuously differentiable branches, with no others. Suppose exactly
$k\ge2$ branches maximize welfare at the center, their product laws
are affinely independent, and their $k$ welfare values have Jacobian
of rank $k$ there. Then every continuous public forecast on that
neighborhood requires at least $k$ signals somewhere for all sufficiently
small positive $\varepsilon,\tau$.
\end{lemma}
\begin{proof}
By freezing all parameters except an invertible minor and using the
inverse function theorem, realize a compact simplex of nearby games
$G(\theta)$, $\theta\in\Delta_k$, where the designated welfares are
$w_0+\lambda\theta_j$ with $w_0$ their central value. Take $\lambda>0$
small enough that all other branches have welfare strictly below $w_0$
by a uniform margin. The designated product laws $P_j(\theta)$ remain
affinely independent. They have continuous affine coordinate maps
$T_\theta$ on the whole space of laws, summing to one and taking
$P_j(\theta)$ to the $j$th vertex. Indeed, project orthogonally onto
their affine span using the inverse Gram matrix of the differences
from the last branch, then take barycentric coordinates. Their
Lipschitz constants from TV to the sup norm are uniformly bounded
by some $C$.

For any $\delta>0$, small enough $\varepsilon$ forces each component's
law within $\delta$ of some equilibrium branch at the same parameter.
Otherwise a convergent subsequence would give an equilibrium at a
limit point separated from all continuous branches. Assign each
component to one such branch. Its welfare differs by at most $\delta$
from that branch's. Thus the total weight on branches of gap at least
$g$ is at most $(\tau+\delta)/g$. Take $g$ to be the smaller of
$\lambda/k$ and the uniform gap to the remaining branches, omitting
the latter if absent. In particular, on $\theta_j=0$ this estimate
includes the $j$th branch. If $Q(\theta)$ is the forecast law and
$p$ denotes the weights assigned to designated branches, then
\[
 \|T_\theta(Q(\theta))-p\|_\infty
 \le C\delta+M(\tau+\delta)/g ,
\]
where $M$ bounds the absolute coordinates of every remaining branch.
This follows by affine averaging. Put $M=0$ if none remain.

Take $\delta,\tau$ sufficiently small that the right side plus
$(\tau+\delta)/g$ is less than $1/k$. The continuous vector
$F(\theta)=T_\theta(Q(\theta))$ has sum one and $F_j<1/k$
on $\theta_j=0$. Its entries need not be nonnegative.
At a Brouwer fixed point of the projection of
$\theta+(1/k,\ldots,1/k)-F(\theta)$ onto $\Delta_k$, all positive
coordinates of $\theta$ maximize $1/k-F_j$. A zero coordinate would
have strictly positive difference, forcing the sum of differences
positive. Thus $F_j=1/k$ for every $j$, so all $k$ assigned weights
are positive. The proof uses continuity only of the law.
\end{proof}

\begin{theorem}[A quadratic signal requirement]\label{thm:general-signal}
On the entire normalized $m\times m$ bimatrix cube, for $m\ge2$ and
all sufficiently small positive $\varepsilon,\tau$, the minimum
worst-case number of public signals under continuity is at least
\[
 m+\lfloor m^2/4\rfloor .
\]
For $m=2$ the lower bound of three holds whenever
$0\le\varepsilon\le 2^{-24}$ and $0\le\tau\le 2^{-16}$.
\end{theorem}
\begin{proof}
Split the labels into high and low classes as evenly as possible.
Use raw payoffs
\[
 A_{ij}=a_i\mathbf1_{i=j}+u_j,\qquad
 B_{ij}=b_i\mathbf1_{i=j}+v_i,
\]
where $(a_i,b_i,u_i,v_i)$ is $(1,2,5,-8)$ on high labels and
$(2,1,0,-3)$ on low labels. Normalize each entry by $(x+9)/16$.
Each player's best replies are among the opponent's support, since
the matching bonuses are positive. Thus the supports coincide.
For any nonempty common support $S$ the equilibrium is unique there,
with row probabilities proportional to $1/b_i$ and column probabilities
proportional to $1/a_i$. All outside best-reply inequalities are strict.
The indifference and normalization systems are invertible on each
support, so all branches persist smoothly. No new ones can enter
arbitrarily close to the center, by compactness and the strict outside
inequalities at any limiting equilibrium.

For $h$ high and $l$ low labels in $S$, the raw payoff sum is
\[
 \frac{2+10h}{2h+l}+\frac{2-8h-6l}{h+2l}
 =-\frac{6[h(h-1)+l(l-1)]}{(2h+l)(h+2l)}.
\]
The optimal supports are the singletons and the high-low pairs.
Their laws are linearly independent, since each pair's off-diagonal
cells are used by no other designated law, and the singleton laws are
the diagonal atoms.
Vary each diagonal entry of $A$ and each high-row, low-column entry
$x$ of $A$. In raw units the singleton payoff sums have identity
derivative in the diagonal entries and zero derivative in the latter
group. On the corresponding pair the high-column probability becomes
$(2-x)/(3-x)$ and the raw row payoff is $2+3(2-x)/(3-x)$.
The column payoff is unchanged, so this derivative is $-1/3$ at
zero. No other designated pair uses this entry. The Jacobian has
full rank, which proves the first assertion by Lemma~\ref{lem:branchforce}.

For the numerical certificate let $(a,b,c)=\theta/32$, $\theta\in\Delta_3$,
and before the same normalization use
\[
 A=\begin{pmatrix}6+a&x\\5&2+b\end{pmatrix},\quad
 B=\begin{pmatrix}-6&-8\\-3&-2\end{pmatrix},\quad
 x=2+b-\frac{(1+a)(2+c-b)}{1-c}.
\]
Here $-1<x<1$. The two diagonal and the mixed equilibrium have
raw sums $a,b,c$ respectively. The mixed probabilities of the first
actions are $p_*=1/3$, $q_*=(2+c-b)/(3-b)\in[3/5,7/10]$.
The raw first-minus-second payoff differences are
$(1+a)(q-q_*)/(1-q_*)$ and $3(p-p_*)$.
Put $r=16\varepsilon$. If $p>1/2$ then $q\ge1-2r$, forcing
$p\ge1-2r$. If $p<1/6$ then $q\le2r$, forcing $p\le2r$.
Otherwise row regret implies $|q-q_*|\le3r$, hence
$q\in[1/4,3/4]$ and $|p-p_*|\le2r$. Thus $\delta=5r$ suffices
in joint TV. For any output law $Q$ take
\[
 F_3=Q_{12}/(p_*(1-q_*)),\quad F_1=Q_{11}-p_*q_* F_3,
 \qquad F_2=1-F_1-F_3 .
\]
Each coordinate is at most $13$-Lipschitz in TV.
On the corresponding missing face the welfare gap is at least
$1/3072$, and $13\delta+3072(\tau+\delta)<1/3$ at the stated
budgets. The preceding projection argument applies.
\end{proof}

The obstruction uses separate strict and mixed conventions that tie
in average welfare. In particular the common-payoff bound of $m$
signals does not extend to general-sum square games. This lower bound
alone does not establish the optimal count for every accuracy.

\subsection{A matching signal budget when one player has two actions}
\label{sec:binarysignals}
Here $k$ counts columns, with $k\ge2$. A $2\times k$ output law
has ordinary nonnegative rank at most two. The requirement that every
factor be incentive-compatible changes the signal count.

\begin{theorem}[Two rows and arbitrarily many columns]\label{thm:binarysignals}
For every $\varepsilon,\tau>0$, the full $2\times k$ cube admits a
Lipschitz action law with ex ante loss at most $\tau$ using at most
$2\lfloor k/2\rfloor+1$ public signals of conditional regret at most $\varepsilon$. It respects
row and column permutations. This count is necessary at all sufficiently small positive tolerances, even for continuous laws without symmetry.
\end{theorem}

\begin{proof}
Write $p$ for the probability of the first row and $q$ for the column
marginal. Column $j$ pays the affine function $b_j(p)$ of slope $d_j$
to its player. Put $M(p)=\max_j b_j(p)$ and $D_j(p)=M(p)-b_j(p)$.
Use the constants
\[
 e=\min(1,\varepsilon,\tau),\qquad r=e/128,\qquad
 \sigma=e/(32(k+1)),\qquad \delta=r\sigma/(64k^2),
\]
\[
 a=r/k,\qquad \chi=a/8,\qquad \beta=r\chi^k,\qquad h=r\beta a/(64 k).
\]

\emph{Preliminary forecast.}
Use the public mesh construction of Theorem~\ref{thm:grid} before
compression, with a fine enough mesh that every selected profile
has both regret and loss at most $h\delta/2$. The probabilities on a finite
list of profiles are Lipschitz. For any $b_0\ge0$ with $kb_0<1$, trimming $q$ at $b_0$ means
normalizing $([q_j-b_0]_+)_j$. Removing and replacing mass costs at
most $kb_0$ in TV. First trim $q$ at $h$, obtaining $q'$. Every retained
column has $D_j(p)\le\delta$, by the initial column regret bound.
Row regret after this trim is at most
$h\delta/2+2kh\le3kh$. Then trim $q'$ at $a$ to obtain $q''$ at
additional TV cost at most $ka=r$. Both trims are Lipschitz and
permutation-equivariant. The two stages are used separately below.

\emph{Flattening near slope changes.}
Let $[x]_{01}=\min(1,\max(0,x))$. Define
\begin{gather*}
 \alpha_j(p)=[2-D_j(p)/\delta]_{01},\quad
 c_{ij}=[2|d_i-d_j|/\sigma-1]_{01},\\
 g(p)=\left[\frac{\min(p,1-p)}r-1\right]_{01}
 \left(1-\max_{i,j}\alpha_i(p)\alpha_j(p)c_{ij}\right).
\end{gather*}
This continuous gate vanishes within $r$ of an endpoint and wherever
two $\delta$-optimal columns have slopes differing by at least $\sigma$.
Apart from endpoint intervals of total length $4r$, it differs from one
only if some two lines of slope difference more than $\sigma/2$ are
within $2\delta$ of each other. Each such pair accounts for length at
most $8\delta/\sigma$. Hence $\int_0^1(1-g)\le5r$. The nondecreasing map
\[
 T(p)=\frac{\int_0^p g(t)\,dt}{\int_0^1g(t)\,dt}
\]
has $|T(p)-p|\le5r$, by comparing the normalized density to uniform
in TV. It is Lipschitz in the game and $p$ since the integrand is
jointly Lipschitz and the denominator bounded below. Replace $p$
by $T(p)$ in each trimmed profile. The resulting law is Lipschitz
and equivariant under the asserted group, since reversing rows
reflects the gate about $1/2$. Its loss is at most
$h\delta/2+kh+ka+5r<\tau$.

\emph{Compression preserving the law.}
Keep as knots $0,1$ and those breakpoints of $M$ at which its slope
increases by at least $\sigma$. There are at most $k+1$ knots.
For original $p$ between consecutive knots $u_0,u_1$, split its mapped
probability $T(p)$ between $T(u_0),T(u_1)$, leaving $q''$ unchanged.
Use a single endpoint if its mapped value suffices. At a knot no
splitting is needed. This preserves the action law exactly.

For any endpoint used without splitting, column regret is at most
$\delta+10r$ by the bound on $|T(p)-p|$. In a genuine split the
active slopes on the open interval $(u_0,u_1)$ occupy an interval $[u,v]$
of length at most $k\sigma$. If a retained column had slope greater
than $v+\sigma$, its gap from the envelope would stay at most
$\delta$ from $p$ to $u_1$, by monotonicity of the difference there.
The gate would vanish on that interval, forcing $T(p)=T(u_1)$.
Similarly a slope below $u-\sigma$ forces $T(p)=T(u_0)$. Thus all retained
columns have gap at most $\delta+(k+1)\sigma$ throughout $[u_0,u_1]$ by
integrating the slope difference. At either mapped endpoint the gap
is at most $\delta+(k+1)\sigma+10r<\varepsilon$.

When $0<T(p)<1$ the original $p$ lies in $[r,1-r]$. The absolute
difference of row payoffs against $q'$ is at most $3kh/r$ by the first
row regret bound, and against $q''$ at most $3kh/r+2ka<3r$. Every
split respects that last bound on row regret.
When $T(p)$ is zero or one no split is needed and row regret is at most
$3kh+2ka+5r<\varepsilon$. Finally pool all signals with the same mapped knot
by averaging their column marginals. At fixed row marginal, each
player's regret is convex in the column marginal. This preserves the
cap and uses at most $k+1$ signals. Only the induced action law must
be continuous, so the knot list may change discontinuously.

\emph{The parity improvement.}
Suppose $k$ is odd and all $k+1$ distinct image knots receive
positive mass. Otherwise the desired bound already holds. Index the
lines in order of increasing slope. Every line has a nonempty interval
of unique optimality and every consecutive slope jump is at least
$\sigma$, since there are $k-1$ retained interior breakpoints.
Write the original knots as $t_0=0<t_1<\cdots<t_k=1$.

If $q'_j>0$ then $T(p)$ belongs to
$[T(t_{j-1}),T(t_j)]$. Indeed, if $p<t_{j-1}$ the gap $D_j$ decreases
on the way to $t_{j-1}$, with the active slopes separated from $d_j$
by at least $\sigma$. Thus the gate vanishes on this interval and
$T(p)=T(t_{j-1})$. The case $p>t_j$ is symmetric.
Consequently every contribution at image knot $i$ comes from a
$q'$ supported on $\{i,i+1\}$, dropping invalid indices at the ends.
This applies even when the contribution came from a split, since a
point strictly between consecutive image knots can use only the line
active in the corresponding original interval.

Write $z_j$ for the signed row payoff difference at column $j$.
Of the $k+1$ disjoint intervals
$(r\chi^{l+1},r\chi^l]$ for $0\le l\le k$, at least one contains no
$|z_j|$. Taking $\theta=r\chi^l\ge\beta$ for such an index, call a column
small if $|z_j|\le \theta\chi$, and large if $|z_j|>\theta$.
Each contribution at an interior image knot comes from $0<T(p)<1$.
Thus $|\sum_j q'_j z_j|\le 3kh/r< \theta a/8$. If one adjacent label
is small and the other large, the latter has $q'$-mass at most
$\chi+a/8<a$. The second trim eliminates it.

If a maximal consecutive block of $s$ small labels exists, the $s+1$
image knots touching that block now use only these labels. Replace
their contributions by at most $s$ signals, one for each column in
the block, averaging the row probabilities conditional on that column.
This preserves the law. Each such column had gap at most
$\delta+(k+1)\sigma+10r$ at each mapped knot carrying it. Convexity
of the gap in the row probability preserves this bound. The row
player's regret is at most $\theta\chi<\varepsilon$ there.
If all labels are large, the interior inequality forces opposite
signs at each consecutive pair. It also rules out genuine splits,
since those require a pure $q'$ at an interior $T(p)$. Both endpoint
contributions therefore come from directly mapped profiles.
At the left image endpoint the
first trim leaves only column one and $p\le5r$. Hence $z_1<0$,
since otherwise the row regret there before the second trim would be
at least $(1-5r)\theta>3kh$. The right endpoint likewise forces $z_k>0$.
This contradicts alternation for odd $k$. The upper bound follows.

\emph{Lower bound.}
Suppose $k$ is even. In raw units give column $j$ the line
$b_j(p)=jp-j(j-1)/(2k)$. The upper envelope $M$ follows these lines
in order on the intervals $[t_{j-1},t_j]$ with $t_j=j/k$, by the
successive intersections and increasing slopes. Row's payoff against
column $j$ is $u_j+(-1)^j s_j p$, where $s_j=1$ for even indices and
$s_j=1/(1+6/k)$ for odd indices. There are two pure equilibria at
$p=0,1$ and one equilibrium at each interior switch $p=t_j$, mixing
columns $j,j+1$ with probabilities proportional to $1/s_j,1/s_{j+1}$.
All branches persist smoothly and exhaust the equilibria nearby.
Indeed the signs, strict inequalities against inactive columns, and
strict ordering of the intersections persist.

Choose $u_1=-M(0)$ and successively solve
\[
 \frac{u_j+M(t_j)}{s_j}+\frac{u_{j+1}+M(t_j)}{s_{j+1}}=0
 \qquad(1\le j<k).
\]
This sets the first $k$ equilibrium payoff sums to zero. The last is
\[
 u_k+s_k+M(1)=s_k\left(1+\sum_{j=1}^k
       (-1)^{k-j}\frac{j}{k s_j}\right)=0 ,
\]
by telescoping and summing the odd and even indices. The first $k$
payoff sums have an invertible triangular Jacobian in the $u_j$.
After holding them fixed at zero by the recursion, the derivative of
the last sum in $s_k$ is $-1/s_k$ at the chosen point. The full rank
condition follows. The laws are linearly independent. In column one
the left pure profile and the first switch have distinct row marginals,
forcing both coefficients to vanish in a zero linear combination.
Each successive column then forces the next coefficient to vanish.
Apply a fixed common positive affine normalization into the interior
of the payoff cube and invoke Lemma~\ref{lem:branchforce}. For odd
$k$, append one strictly inferior column to the even construction
with $k-1$ columns before normalization. This leaves the equilibrium
branches and rank condition unchanged.
\end{proof}

\subsection{Player symmetry, entropy and intermediate accuracy}\label{sec:prices}

\begin{proposition}\label{prop:swap}
For $2\times2$ games the upper bound of three signals at any
$\varepsilon,\tau>0$ can preserve player exchange as well as all
action permutations. Each signal can even meet the welfare cap
separately.
\end{proposition}
\begin{proof}
We use a connected-set compression argument with a small refinement
to handle conditional welfare. In a $2\times2$ game, write $p$ for
row probability. If the column player's affine difference has one
root in $[0,1]$, split that interval into the root and the at most
two remaining intervals. On each remaining interval the column is
fixed and the row best-reply set intersects the interval in a convex
set. At the root, feasible column mixtures form an interval by the
row best-reply inequalities. Each of these pieces in profile space
is convex with one marginal fixed, and so is its closure. Without
a root there is just a fixed column and an interval. For an identically
zero difference the two endpoint rows and the interior rows give
at most three pieces. For interior rows the column distribution makes
the row indifferent. This fixes the column, unless row is identically
indifferent too. In the latter exceptional game \emph{all} products
are equilibria and welfare is affine in $(p,q)$ because each player's
payoff depends only on the opponent. Thus in every case the Nash
set above any welfare level is covered by at most three compact
connected sets. Intersect the closed pieces with the welfare half-space
in the affine cases.

There is a $\delta>0$ uniform over games $G$ and levels $w\in[0,1]$
such that the profiles with $R\le\delta$, $W\ge w-\delta$ can be
covered by at most three compact path-connected sets on which
$R\le\varepsilon$, $W\ge w-\tau$. Otherwise take a failing sequence
with $\delta\downarrow0$ and limit $(G_0,w_0)$. Take small closed
neighborhoods in the strategy square of the at most three convex
pieces for the limit game and level, intersected with the square.
They satisfy the relaxed bounds for all late terms by continuity.
They cover the shrinking-tolerance sets for all late terms by compactness,
since any limiting profile belongs to a limit piece. If no pieces
exist the shrinking sets must eventually be empty. This contradiction
proves the assertion.

Use the symmetric public mesh at tolerance $\delta$ and take
$w=W^*(G)$. Map the covering sets to product laws. In dimension three
every point of the convex hull of at most three path-connected
sets is a combination of at most three points (the Fenchel--Bunt
theorem; Hanner and R{\aa}dstr{\"o}m, 1951). Indeed, by
Carathéodory only the case of a strictly positive combination of four
affinely independent points needs attention. Two belong to the same
set. Move one along a path to the other until the first vanishing
weight or affine dependence. Coordinates vary continuously while
independence lasts. At dependence use a limit of the nonnegative
weights and eliminate a point. This compression leaves the symmetric
Lipschitz law unchanged.
\end{proof}

\begin{corollary}[Entropy cost]\label{cor:entropyprice}
With conditional regret and ex ante welfare caps both tending to zero
through positive values, the minimum worst public entropy on the
$2\times k$ cube under continuity converges to
$\log_2(2\lfloor k/2\rfloor+1)$ bits. For $m\times m$ the lower
limit is at least $\log_2(m+\lfloor m^2/4\rfloor)$, within two bits
of the upper bound $2\log_2 m$.
\end{corollary}
\begin{proof}
In Lemma~\ref{lem:branchforce}, at the point with uniform affine
coordinates the assigned weights converge uniformly over implementations
to the uniform vector on the distinguished branches, with leftover
weight tending to zero. Here the simplex is fixed while the profile
distance bound $\delta$ tends to zero by compactness. The assigned
branch, pooling all remaining branches into one label, is a function
of the public signal, so its entropy is a lower bound. Continuity
of finite entropy gives the claim, with upper bounds from the signal
counts and Theorem~\ref{thm:grid}.
\end{proof}

\paragraph{Using the tests away from the limit.}
On the full $2\times2$ cube under continuity and any symmetry budget,
the following cases are exhaustive. The finite tests for $k=2$ refer
to the second problem in Section~\ref{sec:hierarchy}.
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}Xl@{}}
\toprule
Condition in order of application & Minimum count\\
\midrule
Either economic cap is zero & Infeasible\\
$\varepsilon>1/8$ and $\tau\ge1/2$ & One\\
Some modulus code passes every list at $k=2$ & Two\\
All other positive budgets & Three\\
\bottomrule
\end{tabularx}
\end{center}
The first row follows from the private dominance line, where either
zero cap forces a discontinuous switch of the joint law. The second
uses Theorem~\ref{thm:fullbinary}. The last two use
Theorem~\ref{thm:hierarchy} and Proposition~\ref{prop:swap}.
For $\varepsilon\ge1$ and $0<\tau<1/2$, two suffice by conditioning
the public mesh law on the realized row. Conversely for
$0<\varepsilon\le2^{-24}$ and $0<\tau\le2^{-16}$ three are necessary.
Thus each finite answer occurs. For general formats the same ordered
tests run from one to $N$. Theorem~\ref{thm:signals} gives the additional
necessary condition $k\ge J(1-2\tau)/(1-\tau)$ for $\tau<1$ by
restriction to common payoffs. The countable criterion does not
supply explicit transition curves at every intermediate value.

\paragraph{A region where the count is exactly two.}
For $0<t<1/2$ and
\[
 t<\tau<1/2,\qquad
 \varepsilon>\max\{t,(1-2t)/(1-t)\},
\]
two signals suffice in every two-row format with arbitrary column
count, under row and column permutations. They are necessary by the
binary common-payoff subfamily (duplicate column actions if needed).
For example $t=1/3$ allows every $\varepsilon>1/2$ and
$1/3<\tau<1/2$.

To see sufficiency, take the public mesh at a small common tolerance
$\delta>0$. In every component clip the row probability $p$ to
$[t,1-t]$, at welfare cost at most $t$, then split the clipped
probability between the two endpoints while preserving the column
marginal. The law is equivariant under the specified group and Lipschitz
because the original component list is finite and fixed. For
$p\in[t,1-t]$ the absolute row payoff difference is at most $\delta/t$.
For $p<t$ only the left endpoint is used. A preference for the
zero row costs at most $t$ there, and a preference for the one row
costs at most the original regret. Reflect for $p>1-t$.
For the column player every used endpoint distribution on rows
is a mixture of the original row distribution with weight at least
$\min\{1-t,t/(1-t)\}$ and some other distribution. This follows by comparing
the two coordinates, including when clipping occurs. Each deviation
gain is therefore at most $\delta+\max\{t,(1-2t)/(1-t)\}$. Pool equal row
endpoints by convexity of regret in the column marginal. Choosing
$\delta$ small gives the stated budgets. The construction singles
out a player and makes no exchange-symmetry claim.

\subsection{The binary transition between two and three signals}
\label{sec:twothree}
The number of signals can change even at a fixed format as the two
budgets change. The next result locates a transition to leading order
with its constant, and gives explicit sufficient regions on both sides.
Only the forecast law must be continuous. Regret is conditional on each
public signal and welfare is measured before the draw.

\begin{theorem}[A cubic transition]\label{thm:twothree}
On the full $2\times2$ cube fix any symmetry budget. For
$\varepsilon,\tau>0$ let
\[
 h=(1-2\tau)_+,\qquad t=\min\{h/6,1/40\},\qquad
 L_*(h)=4t^3(1-30t),
\]
\[
 U_*(h)=\min\left\{\frac{h^3}{8},
       \frac{h^3}{54(1-h)(1-h/2)}\right\}.
\]
Three signals are necessary and sufficient if
$\varepsilon\le L_*(h)$. At most two suffice if
$\varepsilon> U_*(h)$, via a Lipschitz law with exact equivariance.
Consequently the infimum regret budget permitting at most two signals
at welfare loss $\tau$ satisfies
\[
 \varepsilon_2(\tau)\sim (1-2\tau)^3/54
                 \qquad(\tau\uparrow1/2).
\]
Equivalently the infimum loss permitting two signals at small positive
regret is $1/2-(54\varepsilon)^{1/3}/2+o(\varepsilon^{1/3})$.
For $\tau\ge1/2$ the minimum is two when $0<\varepsilon\le1/8$,
and one for larger regret.
For $0<\tau<1/2$ and $\varepsilon\ge1/8$ the minimum is two.
\end{theorem}

\begin{proof}
\emph{An upper bound by forecasts on two edges.}
Choose $0<\sigma<\min(1/2,\tau)$ with
$U_*(1-2\sigma)<\varepsilon$. Write $H=1-2\sigma$.
We first specify which product to store at each game in a public
mesh. At a game other than strict coordination, store any
welfare-best Nash equilibrium. At strict coordination, store a
welfare-best pure equilibrium unless its loss exceeds $\sigma$.
We detail the exception.

Use row and column labels $0,1$, chosen so that the two strict pure
equilibria are $00$ and $11$; this covers anti-coordination after
relabeling one player. Write $p,q$ for the probabilities of $1$.
Write the two pure equilibrium payoffs at $11,00$ as $(a,c),(b,d)$,
and those at $01,10$ as $(a-\alpha,d-\delta),(b-\beta,c-\gamma)$.
Here all four matching margins are strictly positive. Set
$A=\alpha+\beta$, $B=\gamma+\delta$.
The mixed equilibrium has $p=P=\delta/B$, $q=Q=\beta/A$.
The two gains of action one are $A(q-Q)$ and $B(p-P)$.
Reverse both labelings if necessary so $Q\ge P$.
Use payoff \emph{sums} and put $x=a-b$, $y=c-d$, $s=1-Q$, $v=P$.
The mixed advantages over $00,11$ are
\[
 D_0=Qx+Py-\alpha Q-\gamma P,\qquad
 D_1=-sx-(1-v)y-\alpha Q-\gamma P .
\]
Both exceed $2\sigma=1-H$. In particular $Q>P$, $x>0>y$.
Indeed $Q=P$ cannot give both advantages positive, and multiplying
the two inequalities respectively by $1-P,P$ and adding gives
$(Q-P)x>0$. Using $1-Q,Q$ gives $-(Q-P)y>0$.
Thus $D_i\le1$, $x>1-H$ and $-y>1-H$.

At $(0,Q)$ the row remains indifferent and the column payoff
increases relative to the mixed equilibrium by $P(-y+\gamma-BQ)>0$,
since $D_1>0$ implies $-y>\gamma P/(1-P)=\delta$.
At $(P,1)$ the column remains indifferent and the row payoff
increases by $(1-Q)(x+\beta- A(1-P))>0$, since
$D_0>0$ implies $x>\alpha$. Move the first projection toward
$00$ through fraction $2\sigma/D_0$, or the second toward $11$
through fraction $2\sigma/D_1$. Each resulting point stays on a
single edge and retains loss at most $\sigma$ by affinity.
Their respective regrets are
\[
 r_0=\delta Q(1-2\sigma/D_0),\qquad
 r_1=\alpha(1-P)(1-2\sigma/D_1).
\]
Store whichever has smaller regret, allowing either at equality.

For the first numerical bound set $\lambda=\min\{\delta Q,\alpha(1-P)\}$.
Then $\min r_i\le H\lambda$. Also
\[
 1-H<\min D_i\le
 (1-s-v)(1-\max(\beta,\gamma))-s\beta-v\gamma.
\]
Indeed the smaller advantage is at most
$(Q-P)\min(x,-y)-\alpha Q-\gamma P$ and the payoff bounds give
$x\le1-\beta$, $-y\le1-\gamma$.
For $s\le v$ this implies
\begin{align*}
 H&>s+v+(1-v)\beta+v\gamma\\
 &\ge s+v+\lambda\left(\frac{1-s}{s}+\frac{1-v}{1-s}\right)
 \ge 2s+\lambda/s\ge\sqrt{8\lambda}.
\end{align*}
The penultimate step uses $\lambda\le1-s$. Exchange $s,v$ and
$\beta,\gamma$ if $s>v$. Thus $\min r_i<H^3/8$.

For the sharper asymptotic use
\[
 D_0-2\sigma\le H-s-(1-H)v-\beta=:U-\beta,\quad
 D_1-2\sigma\le H-v-(1-H)s-\gamma=:V-\gamma .
\]
Since $\alpha\delta Q(1-P)=sv\beta\gamma$,
\begin{align*}
 \min r_i
 &\le\sqrt{r_0r_1}
 \le\frac{\sqrt{sv\beta\gamma(U-\beta)(V-\gamma)}}{1-H}
 \le\frac{\sqrt{sv}\,UV}{4(1-H)}\\
 &\le\frac{(s+v)[H-(1-H/2)(s+v)]^2}{8(1-H)}
 \le\frac{H^3}{54(1-H)(1-H/2)} .
\end{align*}
The final maximum is over $0\le s+v\le H/(1-H/2)$.
This gives the claimed uniform slack in both budgets.

\emph{Continuous implementation.}
In the mesh of Theorem~\ref{thm:grid} choose the nearby maximizing
game as before, replacing its maximizing profile by the stored
product just described. Symmetrize as before. Every contributing
game is within twice the mesh width of the evaluated game and
has benchmark at least that of the evaluated game.
Before mixing, replace each marginal probability $z$ by a continuous
piecewise linear function equal to zero on $[0,\omega]$, one on
$[1-\omega,1]$, and linear between. Choose $\omega>0$ small enough that the
regret and welfare costs, at most $4\omega$ and $2\omega$, leave strict slack.
This trimming commutes with all relabelings. For fine enough mesh,
all products satisfy both caps with uniform slack. Their weighted
law is Lipschitz and equivariant, even when the choices at different
mesh vertices were unrelated.

We show that two signals implement this same law with the required
regret, by contradiction along meshes of widths tending to zero at
failing games converging to $G$. All contributing storage games
converge uniformly to $G$. The following cases exhaust the limits.
\begin{enumerate}
\item If one player is identically indifferent in $G$, every stored
profile has regret tending uniformly to zero before trimming, since
the exceptional rule costs at most the smaller matching margin
$\min(\alpha,\delta)$. Condition on the other player's trimmed
action. Every such action had original probability at least $\omega$,
so its pure deviation loss against the original opposite marginal
tends to zero. The change of that marginal adds at most $2\omega$, plus
vanishing payoff error. Pooling at each action preserves the cap
by convexity. The indifferent player's regret tends to zero in any
profile. This uses at most two signals.
\item With a root of a nonzero gain at a boundary, the corresponding
player has a single strict best reply away from that boundary.
Thus all Nash profiles are on two fixed edges of the strategy
square. For example, if the row gain vanishes at $q=1$ and is
negative below, those edges are $q=1$ and $p=0$. Limits of
exceptional profiles also lie on the same two edges. Indeed,
along a subsequence keep their orientation fixed. Both limiting
slopes are positive in that orientation, and $Q-P\ge2\sigma$.
Hence the only possible boundary roots are $Q=1$ or $P=0$,
both giving those same edges. Fixed trimming puts every nearby
contribution exactly on one of the two edges for all sufficiently
late meshes. Average separately on each edge. At a fixed marginal
the product law is affine and each player's regret convex in
the other marginal.
\item Without a boundary root, strict dominance gives a locally
unique pure equilibrium. At strict coordination all nearby stored
points lie on two fixed edges if $P\ne Q$ and on the two pure
corners if $P=Q$, since exceptional selection requires
$|P-Q|\ge2\sigma$. In the remaining case there is a locally
unique interior mixed equilibrium varying continuously. All trimmed
contributions are then uniformly close to one common product
profile. Split each row probability linearly between the least
and greatest contributing row probabilities, retaining its column
marginal. Pool at each endpoint. The two resulting profiles are still
uniformly close to that common profile, so uniform slack preserves
the regret bound.
\end{enumerate}
This proves the upper bound. Pooling and splitting need preserve
only ex ante welfare since they leave the law unchanged.

\emph{A boundary loop for the lower bound.}
It suffices to exclude continuous two-signal laws when
$0<t\le1/40$, $\tau\le(1-6t)/2$ and
$\varepsilon\le4t^3(1-30t)$. Keep the same payoff notation,
with the fixed margins
\[
 \alpha=\delta=2t^2,\qquad \beta=\gamma=2t(1-t),
 \qquad P=t,\qquad Q=1-t.
\]
Put $U=1-\beta$, $V=1-\alpha$. Vary
$(x,y)\in[-V,U]\times[-U,V]$ continuously. These differences
are realized by $b=\max(\beta,\alpha-x)$, $a=b+x$,
$d=\max(\delta,\gamma-y)$, $c=d+y$. All entries lie in $[0,1]$.
Relative to the payoff sum at $00$, the four cell sums are
\[
 S_{00}=0,\quad S_{11}=x+y,\quad S_{01}=x-4t^2,\quad
 S_{10}=y-4t(1-t).
\]
Use $S$ for their average under the forecast law $Z$, and $S_M$
for the sum at the mixed equilibrium, in the same relative units.
Necessarily $S\ge\max(0,S_{11},S_M)-(1-6t)$.

Write $r=\varepsilon/(2t)$, $c_*=5t^2$ and
$\ell=r/[t(1-5t)]\le2t-50t^2$.
Every signal has one of three types:
\begin{align*}
 0&:\quad p\le c_*,\quad q\le\ell,\\
 1&:\quad 1-q\le c_*,\quad 1-p\le\ell,\\
 M&:\quad p\le t+\ell,\quad 1-q\le t+\ell .
\end{align*}
Indeed $q\le(1-t)/2$ forces $p\le 2r/(1-t)\le c_*$
by row regret and then $q\le r/(t-p)\le\ell$ by column regret.
Reflect and exchange players for $p\ge(1+t)/2$.
In the remaining region the two regrets first give
$p\ge t-c_*$ and $1-q\ge t-c_*$, then
$p\le t+\ell$ and $1-q\le t+\ell$.
In every case $Z_{10}\le16t^2$ after averaging.

Set $B_*=(t+\ell)/(1-t-\ell)\le3t-40t^2$.
Normalize the three quantities
\[
 F_0=[Z_{00}-B_*Z_{01}-c_*]_+,\qquad
 F_1=[Z_{11}-B_*Z_{01}-c_*]_+,\qquad
 F_M=[Z_{01}-\ell]_+
\]
by their sum. They cannot all vanish, since that would give
$1\le 2c_*+(1+2B_*)\ell+16t^2<1$.
A missing signal type makes the corresponding quantity zero.
For example a type $M$ product has both $00$ and $11$ masses
at most $B_*$ times its $01$ mass. A type $1$ product has
$00$ mass at most $c_*$ and $01$ mass at most $\ell$.
The analogous statements hold for type $0$.
Thus with at most two signals this normalization gives a continuous
map of the rectangle into the boundary of a triangle labeled
$0,1,M$. Only the law is used in constructing the map.

Traverse the rectangle from $(U,V)$ to $(U,-U)$ to $(-V,-U)$,
then via $(-V,V)$ back to $(U,V)$. We verify that these three
successive arcs omit vertices $0,1,M$, respectively.
On the first arc
$S_M\ge S_M(U,-U)=1-4t+2t^2$, so $S\ge2t+2t^2$.
At vertex $0$, however, $Z_{01}\le\ell$ and
$Z_{11}\le c_*+B_*\ell$, implying
\[
 S\le \ell+2(c_*+B_*\ell)+16t^2<2t+2t^2.
\]
The second arc follows by the symmetry
$(p,q)\mapsto(1-q,1-p)$, $(x,y)\mapsto(-y,-x)$, exchanging
the two pure labels. On the top edge $y=V$ we have
$S_{11}-S\ge Z_{01}-Z_{10}$.
At vertex $M$,
\[
 Z_{01}\ge\frac{1-2c_*-16t^2}{1+2B_*}
 \ge1-6t+54t^2,
\]
so the loss in sums exceeds $1-6t$. Reflect for the left edge.

At $(U,V)$, $S_{11}-S\ge1-Z_{11}$ forces
$Z_{11}\ge6t>B_*+c_*$, hence $F_1>0$.
At $(U,-U)$, $S\le Z_{01}$ forces $F_M>0$.
At $(-V,-U)$ the symmetry gives $F_0>0$.
Each marked corner image may therefore be joined to its named
vertex inside the adjacent edge containing it, without hitting the
other vertices. Insert these paths and their reversals at the three
corners. Each resulting arc has the named endpoints and avoids the
opposite vertex. The triangle boundary minus one vertex is an open
interval, so each arc is homotopic with fixed endpoints to the direct
edge. The whole loop winds once, impossible for a map extending
continuously to the rectangle. This proves the lower bound.

The three-signal upper bound follows from Proposition~\ref{prop:swap}.
The two numerical bounds are both asymptotic to $h^3/54$ as
$h\downarrow0$. Monotonicity gives the inverse asymptotic by
squeezing between constant multiples tending to one.
The one-signal cases follow from Theorem~\ref{thm:fullbinary}.
\end{proof}

\subsection{An exact algebraic transition on an open interval}
\label{sec:exacttransition}

The cubic constant can be sharpened to an exact threshold, including
attainment, on a one-sided neighborhood of $\tau=1/2$. The interval
in this result is existential. The explicit bounds of
Theorem~\ref{thm:twothree} apply without a smallness hypothesis.

\begin{theorem}[Contact between the two signal regimes]\label{thm:exacttransition}
For sufficiently small $h=1-2\tau>0$, let
$z$ be the unique root in $(0,1/2)$ of
\[
 T:=1-h= (1-z)^2(1-z-z^2),\qquad
 E_*:=\tfrac12 z^3(1-z).
\]
On the full normalized binary bimatrix cube, under any symmetry budget,
the minimum number of signals is three for $0<\varepsilon<E_*$
and two for $\varepsilon\ge E_*$. At equality the law can be taken
Lipschitz and exactly equivariant.
\end{theorem}
\begin{proof}
We use the notation of Theorem~\ref{thm:twothree}, reserving $z$
for the root above. The right side defining $T$ decreases strictly
near zero and on $(0,1/2)$, so $z=h/3+O(h^2)$ and
$E_*=h^3/54+O(h^4)$.

\emph{The lower obstruction.}
Put $t=z/2$, $v=P=t$, $Q=1-t$ and $A=B=z/Q$.
Thus $\alpha=\delta=t A$, $\beta=\gamma=z$.
Use the same rectangle of $(x,y)$ as before with
$U=1-z$, $V=1-\alpha$. Write $e=E_*/A=tQz(1-z)$.
Each product satisfying regret at most $E_*$ belongs to exactly
one of three separated closed classes
\[
 0:\ p\le tz,\ q\le Qz,\qquad
 1:\ 1-q\le tz,\ 1-p\le Qz,\qquad
 M:\ t(1-z)\le p,1-q\le t+Qz .
\]
Indeed if $0<p<t$, then $Q-e/p\le q\le e/(t-p)$ by the two
regrets, whence $p(t-p)\le t^2z(1-z)$. Thus either $p\le tz$
and $q\le Qz$, or $p\ge t(1-z)$ and $q\ge Q(1-z)$, with
the cases $p=0$ and $p\ge t$ immediate. Apply the same reasoning
to $(1-q,1-p)$.

At the corner $(U,-U)$ the payoff sum over $00$ at $(p,q)$ is
\[
 S(p,q)=(U-2\alpha)(q-p)-2Ap(1-q).
\]
For a type $0$ profile this is maximized uniquely at
$(p,q)=(tz,Qz)$. Indeed $q\le e/(t-p)$, and after substituting
this upper bound the derivative in $p$ is at least
$(U-2\alpha)(e/t^2-1)-2A>0$ for small $z$, since $e/t^2\to2$.
The contact point has both regrets $E_*$. Its sum is
$z(1-2z)-2E_*$, whereas the mixed equilibrium has sum $1-2z$.
The difference equals $T$. The same holds for class $1$ by reflection.
Consequently at any strictly smaller regret, no mixture solely
of classes $0,1$ meets the loss cap there.

Fix $0<\varepsilon<E_*$ and for each label $i=0,1,M$ let $J_i$
be the compact set of laws representable by at most two
$\varepsilon$-admissible products from classes other than $i$.
These sets do not depend on $(x,y)$. For a joint law $Z$ use
$p,q$ also for its marginal probabilities. On $J_M$ one has
$Z_{01}\le Qz$. On $J_1\cap J_M$ the total weight of class $M$
in a decomposition avoiding $1$ is at most $Qz/(1-t-Qz)^2$,
so $p=O(z^2)$ uniformly there. Likewise $1-q=O(z^2)$ on
$J_0\cap J_M$. Thus the triple intersection is empty for small $z$
since $Z_{01}\ge q-p$. For any continuous two-signal law, normalize
the three distances to $J_0,J_1,J_M$ by their sum. This gives a
continuous map into the triangle boundary, since some class is
omitted in each realization.

On the arc $x=U$ the image misses vertex $0$. At that vertex
$Z\in J_1\cap J_M$, which at the corner has a strictly excessive
loss as just proved. Increasing $y$ raises the mixed equilibrium
sum with slope $t$ and the sum at any such fixed $Z$ with slope
$p=O(z^2)<t$. The reflected arc $y=-U$ misses vertex $1$.
On $J_1$ one has
\[
 p\le m q+tz,\qquad m=\frac{t+Qz}{Q+tz}.
\]
Indeed class $0$ satisfies this inequality directly. In class $M$
put $r=1-q$. Column regret gives
$p/q\le(t+e/r)/(1-r)$, a convex function of $r$. Its maximum
on $[t(1-z),t+Qz]$ is at the left endpoint for small $z$,
since the endpoint values divided by $z$ tend to $3/2$ and $5/6$,
respectively. The left value is $m$. Reflecting and combining on
$J_1\cap J_0$ gives
\[
 q-p\ge 1-2(m+tz)/(1+m)=1-3z+3z^2+O(z^3)>T.
\]
On $y=V$ the loss in sums against $11$ is at least $q-p$,
by minimizing first over $x$ at $-V$ and using $2\alpha$ and
$2\beta$ as the two off-diagonal penalties. Hence this arc and
its reflection $x=-V$ miss vertex $M$.

At $(U,V)$ feasibility requires $Z_{11}\ge1-T$ since all other
cells lose at least one in sums against $11$. This excludes
$J_1$, where $p\le t+Qz<1-T$. At $(U,-U)$ feasibility excludes
$J_M$, and reflection excludes $J_0$ at $(-V,-U)$. The same winding
argument as in Theorem~\ref{thm:twothree} gives a contradiction.

\emph{Localizing the difficult upper bound.}
Write $\xi=(s,v,A,B)/h$ and
$\xi_*=(1/6,1/6,1/3,1/3)$. Within strict coordination orient
the labels as before. For any fixed radius $\rho>0$, for small
enough $h$ the previous edge method has strict regret slack relative
to $E_*$ whenever both $D_i>T$ and
$\|\xi-\xi_*\|\ge\rho$. In fact the ratio $\min r_i/E_*$
is uniformly bounded below one in this region as $h\to0$.
Otherwise along a sequence its upper bound in the geometric mean
calculation of Theorem~\ref{thm:twothree} would be asymptotically
tight. The variables $s/h,v/h,\beta/h,\gamma/h$ are bounded
by the inequalities preceding that calculation. Passing to a limit,
the final scalar maximum forces $(s+v)/h\to1/3$, equality in
$\sqrt{sv}\le(s+v)/2$ forces $s/h,v/h\to1/6$, and equality in
$\beta(U-\beta)\le U^2/4$ and its counterpart forces
$\beta/h,\gamma/h\to1/3$. This implies $\xi\to\xi_*$.
This localization holds also with a slightly tightened welfare
budget, using its corresponding $h$.

\emph{Two contact profiles.}
Fix a small closed Euclidean ball around $\xi_*$ inside the positive
orthant. In this ball define $w_i,l_i$ for $i=0,1$ by the small
solutions of
\[
 w_i(1-l_i)=E_*/(A d_i),\qquad
 l_i(1-w_i)=E_*/(B d_i),\qquad
 d_0=vQ,\quad d_1=s(1-v).
\]
These are positive, of order $h$, and analytic in $(h,\xi)$ up
to $h=0$ by the implicit function theorem, as the right sides
vanish analytically there and the Jacobian at zero is the identity.
Use the two products
\[
 (p_0,q_0)=(v w_0,Q l_0),\qquad
 (p_1,q_1)=(1-(1-v)w_1,1-s l_1).
\]
Both players have regret exactly $E_*$ at both products.
At $0$ their best replies are both zero and at $1$ both one.
Computing the mixed equilibrium sum minus the product sum via those
pure best replies gives, respectively,
\begin{align*}
 L_0&=Q(1-l_0)(x-\alpha)-v(1-w_0)(-y+\gamma)+2E_*,\\
 L_1&=(1-v)(1-w_1)(-y-\delta)-s(1-l_1)(x+\beta)+2E_* .
\end{align*}
Their sum is increasing in $x,-y$ for small $h$. At the largest
allowed $x=1-\beta,-y=1-\gamma$ put
$J_h(\xi)=(2-L_0-L_1)/(2h)$. This extends analytically to zero
and, writing $\xi=(\xi_1,\xi_2,\xi_3,\xi_4)$, gives
\[
 J_0(\xi)=\xi_1+\xi_2+(\xi_3+\xi_4)/2+1/(108\,\xi_4\xi_2)+1/(108\,\xi_3\xi_1).
\]
Its Hessian is positive definite because $1/(uv)$ has positive
definite Hessian in the positive quadrant. Hence $J_h$ is convex
throughout the fixed ball for all sufficiently small $h$, by
uniform convergence of second derivatives. It is invariant under
$(\xi_1,\xi_2,\xi_3,\xi_4)\mapsto(\xi_2,\xi_1,\xi_4,\xi_3)$ by reflection and player exchange.
Averaging with this image reduces the desired lower bound $J_h\ge1$
to $s=v=t'$, $A=B=A'$. Then $w_i=l_i=w$ and
$E_*=A't'(1-t')w(1-w)$. Both losses at these extremal payoffs equal
\[
 (1-2t')(1-w)-E_*\bigl(1/(t'w)-2\bigr).
\]
Putting $r=\sqrt{2t'w}$, this is at most
$(1-r)^2-2E_*(1-r^2)/r^2$. For small positive $r$ it is at most
$T$, because the function
\[
 \frac{r^2((1-r)^2-T)}{2(1-r^2)}
\]
is maximized there at $r=z$. Indeed its derivative has the sign
of $(1-r)^2(1-r-r^2)-T$, and its value at $z$ equals $E_*$.
Thus the equal lottery on the two contact profiles has the
required welfare whenever the mixed equilibrium is best.

\emph{Pasting without losing the boundary value.}
We give the details because mesh approximation alone would introduce
slack at equality. Choose $\rho>0$ so small that the closed
$3\rho$ ball satisfies the preceding convexity argument and the
strict derivative bound below. Put $D=\min(D_0,D_1)$. Work on
the open region $R$ with strict coordination,
$\|\xi-\xi_*\|<3\rho$ and $D>3/4$. Its closure lies strictly
inside the oriented coordination charts for each fixed small $h$.
Let $\psi$ be a Lipschitz cutoff taking values in $[0,1]$, one for
$\|\xi-\xi_*\|\le\rho$ and $D\ge9/10$, zero for
$\|\xi-\xi_*\|\ge2\rho$ or $D\le4/5$, chosen as a product of
piecewise linear cutoffs in radius and $D$.
Replace the first product by
\[
 p=\psi v w_0,\qquad q=E_*/[B(v-p)]
\]
and the second by the reflected construction. At $\psi=1$ these
are the contacts. Throughout the change column regret on the
first profile is $E_*$ and row regret $Ap(Q-q)$ increases with
$p$ to $E_*$, since $q=O(h)$ and $q'=E_*/[B(v-p)^2]=O(1)$.
The payoff sum increases strictly with $p$. Its derivative is
\[
 q'(x-\alpha)-(-y+\gamma)-A(Q-q)+Apq' >0 .
\]
Indeed $x>D>3/4$, $-y\le1$ and $q'$ is arbitrarily close to
two by taking $\rho$ and $h$ small, uniformly in the cutoff.
This follows from $q'\to1/(54db^2)$ in scaled variables.
The second profile has the reflected bounds.

At $\psi=0$ the first endpoint on the edge strictly improves
upon $00$ since $q>0$ and $x-\alpha-\delta>0$. It is at least as
good as the previous edge projection whenever that projection has
regret at most $E_*$, and strictly better for strict inequality.
The same holds at the other endpoint. Hence if $D\le T$ there is
a strict welfare choice, and if $D>T$ outside the $\rho$ ball,
localization again gives a strict choice. On the remaining region
the equal lottery works. To make these choices Lipschitz, take
the equal lottery on a slightly smaller neighborhood of possible
equality, for example $\|\xi-\xi_*\|\le\rho/2$, $D\ge 19/20$,
and use a cutoff to it supported where $\psi=1$. Elsewhere use
weights proportional to the positive welfare slacks of the two
profiles, normalized by their sum. The cutoff can be one throughout
the indicated smaller neighborhood and vanish outside
$\|\xi-\xi_*\|<3\rho/4$, $D>9/10$. Wherever the slack weights
are required their denominator is bounded away from zero on the
compact closure, using localization at radius $\rho/2$.
Both prescriptions use the same two products, so their blending
does not increase signal count. All formulas commute with relabeling,
since the only ambiguity of the oriented chart is simultaneous
reflection and player exchange, which interchanges the two products.

Finally remove the open set
$\|\xi-\xi_*\|<9\rho/4$, $D> 79/100$ within these charts.
On its closed complement the original mesh construction works
with strict slack. Indeed choose a slightly larger $h'>h$,
so close that any exceptional projection there with $D>1-h'$
has scaled radius at least $\rho$ at $h'$.
The strict uniform factor from localization then gives edge regret
strictly below $E_*(h)$, since $E_*(h')/E_*(h)\to1$ as
$h'\downarrow h$. Use anchors restricted to this compact complement,
or maximize on the intersection of each mesh vertex neighborhood
with the complement, using arbitrary choices if empty. The original
trimming and compression proof applies on it. In the overlap with
$R$, the orientation stays fixed locally and every nearby stored
point lies on the same two edges, uniformly by compactness.
Here $\psi=0$, so the local prescription also uses these two edges.
Blend the two laws by a Lipschitz cutoff equal to one for the local
prescription on the removed region and supported inside $R$.
Pooling separately on each edge preserves the regret cap and the
induced law. This gives exact attainment.

Finally one signal is infeasible by the welfare lower bound, and
Proposition~\ref{prop:swap} supplies three whenever required.
\end{proof}

\subsection{Multiplication across player groups}\label{sec:blocks}

\begin{theorem}[Signal growth for any number of players]\label{thm:blocks}
Partition the players into disjoint groups of the formats below.
Additional players may play strictly dominant actions, and additional
actions in any list may be ignored. Associate the indicated number
$K$ to each group, where $m,k\ge2$ and $r\ge1$.
\[
\begin{array}{c|ccc}
\text{format}&m\times m&2\times k&m\times m\times r\\ \hline
K&m+\lfloor m^2/4\rfloor&2\lfloor k/2\rfloor+1&r\lfloor m^2/4\rfloor
\end{array}
\]
On the full cube, for sufficiently small positive $\varepsilon,\tau$,
every continuous public forecast needs at least the product of these
numbers somewhere. For $n\ge2$ players with $m$ actions each, the
minimum worst count is thus $\Theta_n(m^n)$ in this regime. The
tolerance threshold may depend on the format. As both tolerances
vanish the minimum worst entropy is $n\log_2 m+O_n(1)$ bits.
\end{theorem}

\begin{proof}
The two-player groups are those of
Theorems~\ref{thm:general-signal} and \ref{thm:binarysignals}.
In each example every equilibrium has strict inequalities for
unused actions and an invertible system of support indifferences
and probability normalizations. We construct a three-player example
with the same properties. In all examples one may add unused actions
by making them strictly dominated, and apply a common positive affine
normalization into the interior of the cube.

\emph{Three players.}
Divide the first two lists into the same high and low classes as in
Theorem~\ref{thm:general-signal}. Write $H_i$ for the high-class
indicator of label $i$. The third player has $r$ distinct real labels
$t$ close to $1/3$. At $(i,j,t)$ the raw payoffs are
\begin{align*}
 A&=(2-H_i)\mathbf1_{i=j}+5H_j,\\
 B&=\big[(1-t)H_i+t(1-H_i)\big]\mathbf1_{i=j}-5H_i+4t,\\
 C&=2tH_i-t^2 .
\end{align*}
Write $s$ for the mean third label. The first two players again
have a common support with $h$ high and $l$ low labels. Their
probabilities are proportional to the reciprocals of the other
player's expected matching bonuses. In particular the probability
of a high row is $p=hs/(hs+l(1-s))$. The third player chooses labels
nearest to $p$.

If $h\ne l$, then at $s=1/3$ the value $p$ differs from $1/3$.
For labels sufficiently close to $1/3$, uniformly over these finitely
many supports, the nearest label is always the same extreme label for
that support. If $h=l$, then $p=s$, so the third player uses a pure
label or an equal lottery on two consecutive labels. All unused
actions have strict inequalities. For fixed third probabilities the
first two support systems are invertible as before. In the two-label
case the remaining indifference equation sets $p=s$ equal to the
midpoint of the labels, with nonzero derivative in the mixing weight.
This proves invertibility of the whole system by elimination.

If every label were $1/3$, the raw expected payoff sum minus four
would be
\[
 -\frac{8(h-l)^2+30h(h-1)+42l(l-1)}{9(2h+l)(h+2l)} .
\]
Thus all supports except $h=l=1$ stay strictly below four when labels
are sufficiently close to $1/3$, by continuity. On a high-low pair
the three payoffs are $4,-s^2,s^2-\operatorname{Var}(t)$.
Exactly the pure third labels on these pairs are optimal. Each
optimal law has its own high-row, low-column, third-label cell.
Varying the first payoff at that cell changes no other optimal
branch's payoff sum. On the chosen branch its derivative is $-1/3$
by the same row indifference calculation as in
Theorem~\ref{thm:general-signal}, since the row distribution stays
fixed. This proves both independence of the laws and full welfare rank.

\emph{Combining groups.}
Let each group's payoffs initially depend only on that group's
actions. The equilibrium list is the Cartesian product of the lists,
and the support systems have block diagonal Jacobian. Invertibility,
strict outside inequalities and compactness give distinct smooth
branches exhausting the equilibria on a neighborhood in the full
game space, as in Theorem~\ref{thm:general-signal}. The maximizing
branches are precisely tuples of maximizing branches. Their laws are
linearly independent tensor products.

To check full welfare rank, fix one group. For every tuple of optimal
branches in the other groups there is a function of their actions
with expectation one at this tuple and zero at the others, by linear
independence. Multiply a payoff perturbation of the chosen group by
this function. The other groups keep their original equilibria, so
the chosen group faces the original perturbation at exactly the
specified tuple and zero elsewhere. Its full welfare rank therefore
gives full rank over all maximizing tuples. The factor from averaging
over players is positive. Apply Lemma~\ref{lem:branchforce} when
the product exceeds one, with the case of one immediate.

Use pairs for even $n$ and one triple and pairs for odd $n$.
Since $\lfloor m^2/4\rfloor\ge m^2/5$ for $m\ge2$,
the lower count is at least $5^{-\lfloor n/2\rfloor}m^n$.
The upper bound is $m^n$ by Theorem~\ref{thm:grid}. The entropy
conclusion follows as in Corollary~\ref{cor:entropyprice}.
\end{proof}

\subsection{Arbitrary unequal action lists}\label{sec:unequal}

The preceding square examples lose a large factor when one action
list is much longer than another. Two intersecting best-reply
diagrams avoid that loss.

\begin{theorem}[General order of the public resource]\label{thm:unequal}
Let $n_0\ge2$ count players with at least two actions, and let $N$
be the total number of pure outcomes. On the full general-sum cube,
for every symmetry budget, at sufficiently small positive regret
and welfare tolerances for the given format,
\[
 16^{-\lfloor n_0/2\rfloor}N\ \le\
 K_D^c(\varepsilon,\tau,\eta)\ \le\ N .
\]
The lower bound also holds for all Lipschitz caps, and the upper
bound is available with a finite cap depending on the tolerances.
The analogous limiting entropy lies between
$\log_2 N-4\lfloor n_0/2\rfloor$ and $\log_2 N$ bits.
In particular the general-sum order is the full product of the
action counts for fixed $n_0$, without a balance condition.
\end{theorem}
\begin{proof}
We construct groups of two or three players. First take odd sizes
$a,b\ge3$ and an optional third player with $r\ge1$ labels. Set
$\lambda=1/(4\max(a,b))$, $q_i=i\lambda$, $p_j=j\lambda$ and
\[
 L_i(q)=i q-i(i-1)\lambda/2,\qquad
 M_j(p)=j p-j(j-1)\lambda/2 .
\]
Here $p$ is the probability of an even row and $q$ of an even column.
For each odd $i$ assign $u_i=-L_i(q_i)$ and the same value to $u_{i+1}$
if that row exists. For odd $j$ assign $v_j=-M_j(p_j)$ and $w_j=p_j$,
copying both to $j+1$ if it exists. These formulas include the
unpaired final labels.

First use the two-player payoffs $L_i(\mathbf1_{j\ {\rm even}})+v_j$
and $M_j(\mathbf1_{i\ {\rm even}})+u_i$. Consecutive lines on the row
envelope switch at $q_i$ for $i<a$, and consecutive column lines switch
at $p_j$ for $j<b$. Each interval between switches has a unique
maximizer, by increasing slopes. Pure replies at either extreme have
odd indices. Consequently the only pure equilibrium is $(1,1)$,
and every other equilibrium mixes adjacent pairs $(i,i+1),(j,j+1)$
with $q=q_i,p=p_j$. Indeed if one parity probability is at an endpoint,
the opposite player has a unique odd best reply, which forces both
parities to zero. At interior probabilities each player needs both
parities, and the two switches determine the unique mixtures.

At a switch the row part of the payoff sum is $L_i(q_i)+\mathbb E u$.
It vanishes for odd $i$. For even $i$ it is
\[
 p_j i\lambda-(1-p_j)(i+1)\lambda<0
\]
since $L_i(q_i)=i(i+1)\lambda/2$ and $p_j\le1/4$. The column part
has the corresponding formula using $q_i$. At the pure equilibrium
both parts are negative. Thus precisely the odd-odd switches maximize
welfare. Their support rectangles are disjoint.

For the three-player version take $r$ distinct real labels $t$ in
a sufficiently small neighborhood of zero. Put $P_i=\mathbf1_{i\ {\rm even}}$
and $Q_j=\mathbf1_{j\ {\rm even}}$. At $(i,j,t)$ use
\[
 A=L_i(Q_j)+v_j,\quad
 B=M_j(P_i)+u_i-jt-tP_i+tw_j,\quad
 C=2t(P_i-w_j)-t^2 .
\]
Writing $s=\mathbb E t$, the row switches stay fixed and column
switches become $p_j+s(1+w_j-w_{j+1})$, still interior and ordered.
The third player chooses labels nearest to $p-\mathbb E w$.
At an odd $j$ switch, $p=p_j+s$ and $\mathbb E w=p_j$.
Thus the third player uses a pure label or mixes equally on two
consecutive labels. At an even $j$ switch, at $s=0$ the target is
$-(1-2q_i)\lambda<0$, since the two $w$ values are $p_j-\lambda$
and $p_j+\lambda$. It stays strictly below the labels for sufficiently
small perturbations. At the pure first pair the target is $-\lambda$.
This exhausts the equilibria. Outside actions have strict inequalities.
The support equations are invertible by solving first for $q$, then
$p$ at fixed third probabilities, and, in a two-label tie, solving
$s$ equal to the midpoint with a nonzero derivative in the mixing
weight.

The strictly losing switches and the pure pair stay below zero by
continuity. At an odd-odd switch the sum of the first two payoffs
is $-s^2$, since the shift $js$ cancels and $-sp+sp_j=-s^2$.
The third payoff is $s^2-\operatorname{Var}(t)$. Hence precisely
the pure third labels at odd-odd switches maximize welfare.
At each such optimum vary just $A_{ijt}$ for its odd $i,j$ and
chosen label. The row indifference changes $q$ with derivative
$1-q_i$, holding $p$ and the third label fixed. The expected sum
has derivative $(i+1)(1-q_i)$, using the unchanged row $i+1$ and
constancy of $u,v,w$ on the paired labels. No other optimal support
uses this cell. This also proves full rank for the two-player example
by dropping $t$ and the last payoff. The optimal laws are independent
by disjoint supports. We have therefore constructed
$r(a-1)(b-1)/4$ distinguished branches, taking $r=1$ for a pair.

For two lists of sizes $m,k\ge3$, use the largest odd sizes not
exceeding them and append dominated actions. There are at least
$m/4$ and $k/4$ odd switches, respectively. This gives at least
$mk/16$ branches for a pair and $mkr/16$ for a triple. If a pair
includes a binary player use Theorem~\ref{thm:binarysignals}. For
a triple use its two largest lists in the construction whenever
both have size at least three. Otherwise use the $2\times2\times r$
example of Theorem~\ref{thm:blocks}. These meet the same factor.
Normalize all payoffs jointly into the open cube. Partition active
players into pairs and, if necessary, one triple. The multiplication
argument in Theorem~\ref{thm:blocks} gives the asserted count, and
the entropy proof of Corollary~\ref{cor:entropyprice} applies.
The public mesh supplies both upper bounds.
\end{proof}

\section{Limits of general formulas for specified families}\label{sec:hard}

A format specifies an entire payoff cube. A family $D$ can occupy
only part of that cube. We ask for one formula working for \emph{every}
such family. Even finite unions of rational polytopes homeomorphic to a
box rule out any uniformly computable formula; the undecidability is
imported from the extension problem for maps into the two-sphere
(\v{C}adek et al., 2014). These theorems say nothing about the full
payoff cubes indexed by action counts, where a formula remains open.

Use the trivial relabeling group in this section. Inputs are rational
piecewise affine parametrizations specified by finite rational
subdivisions and vertex values. Payoff entries or linear combinations
recover the parameters, so the images are finite unions of rational
polytopes with Lipschitz inverses to their parametrizations.
Write $u=(1/4,1/4,1/4,1/4)$.

\subsection{The extension problem}

We use the theorem of \v{C}adek, Kr\v{c}\'al, Matou\v{s}ek,
Vok\v{r}\'inek and Wagner (2014, Theorem 1.1(a), $k=2$).
Given a finite simplicial pair $A_0\subseteq X_0$ with
$\dim X_0=4$ and a simplicial map to a fixed triangulated two-sphere,
it is undecidable whether the map extends continuously over $X_0$.
We use the sphere $\partial\Delta_4$, the boundary of the probability
tetrahedron. One can compose with a fixed simplicial approximation
to a homeomorphism onto this boundary using rational subdivisions.
This preserves extendability since the approximation is a homotopy
equivalence. Here and below we use homotopy extension for a subcomplex
(Corollary 3.1 of the cited paper). If a restriction is homotopic to
the prescribed map, the latter extends. Write $f:A_0\to\partial\Delta_4$
for the rational piecewise linear input. Attach $A_0\times[0,1]$ at
$A_0\times\{0\}$ to form $Y$. Conditions imposed at the top of the
cylinder transmit a homotopy class to its bottom.

\begin{lemma}[Embedding in a box]\label{lem:box}
Embed $Y$ effectively as a rational polyhedron in $B=[0,1]^{11}$.
Given finitely many rational piecewise affine costs $0\le C_j\le M$
on $Y$ with rational $M>0$, there are rational piecewise affine
extensions $\widehat C_j$ to $B$, a piecewise affine $b:B\to[0,1]$
equal to one on $Y$, and a continuous retraction $\pi$ onto $Y$
defined on a neighborhood of $\{b>0\}$, such that
\[
 0\le\widehat C_j\le M,\qquad b=0\Rightarrow\widehat C_j=0,\qquad
 b>0,\ C_j(\pi(x))=0\Rightarrow\widehat C_j(x)=0 .
\]
A continuous rule on $Y$ can be pulled back on $\{b>0\}$ and
extended to $B$. For a law representable by at most $k$ products
one can preserve this count without choosing continuous decompositions.
\end{lemma}
\begin{proof}
Triangulate compatibly with the costs and place the vertices at
distinct points $(t,t^2,\ldots,t^{11})$ for rational $0<t<1$.
Any set of up to twelve is affinely independent by the Vandermonde
determinant. As $\dim Y\le5$, two simplices intersect exactly in
their common face. Cut the box by rational hyperplanes specifying
the affine spans and facet inequalities of the embedded simplices.
Triangulate the resulting cells by face barycenters, then barycentrically
subdivide so the subcomplex is full. Thus in each ambient simplex
its vertices in $Y$ span a face in $Y$ when nonempty.

With barycentric vertex functions $\lambda_v$ put
$\alpha=\sum_{v\in Y}\lambda_v$ and
$\pi(x)=\sum_{v\in Y}\lambda_v(x)v/\alpha(x)$ for $\alpha>0$.
Use $b=[2\alpha-1]_+$ and
\[
 \widehat C_j(x)=
 \left[\sum_{v\in Y}\lambda_v(x)C_j(v)-M(1-\alpha(x))\right]_+ .
\]
These functions have the stated properties. Keep a rule pulled
back along $\pi$ for $\alpha\ge1/2$. Otherwise independently replace
each player's action by label one with probability $1-2\alpha$.
This stochastic transformation acts continuously on laws and
preserves products. At $\alpha=0$ use the all-one point mass.
Convergence there is uniform by the union bound. Below we use
this operation only where all designated actions are admissible.
\end{proof}

Write $v(a)=f(a)-u$. Its components sum to zero and $v(a)\ne0$.
For any nonzero zero-sum vector $z$ let $P(z),Q(z)$ be its positive
and negative parts, each normalized to sum one. Their supports are
disjoint. Radial projection from $u$ identifies directions in the
zero-sum subspace with $\partial\Delta_4$.
Define the array $J$ to be zero on $X_0$ and on the cylinder put
\[
 J_{ij}(a,s)=\min\{[2s-1]_+,[-v_i(a)]_+\}
            +\min\{[2s-1]_+,[v_j(a)]_+\}.
\]
Thus $0\le J_{ij}\le1$ and $J_{ii}\le3/4$. Put
$H_{ij}=\mathbf1_{i=j}+J_{ij}$ and $H(p,q)=p^\top H q$.

\begin{lemma}[Disjoint supports]\label{lem:antitest}
If $f$ extends to $X_0$ there are continuous $p,q$ on $Y$ with
$H(p,q)=0$. Otherwise every continuous pair on $Y$ has
$H(p,q)\ge1/4$ somewhere.
\end{lemma}
\begin{proof}
An extension supplies directions on $X_0$ and the prescribed direction
$v$ along the cylinder. Take $P,Q$ of these directions. Both costs
vanish. Conversely if $H<1/4$ everywhere, $p-q$ never vanishes,
since $p=q$ would give $p\cdot q\ge1/4$. At the top,
$p-q=-t v$ for $t>0$ would imply $t\le4$ because some $v_i=-1/4$.
Moreover
\[
 p\cdot q=\|(p+q)/2\|_2^2-t^2\|v\|_2^2/4
 \ge1/4-t^2\|v\|_2^2/4,\qquad
 p^\top Jq\ge t\|v\|_2^2 .
\]
The latter uses $p_i\ge t(-v_i)$ on negative coordinates and
$q_j\ge t v_j$ on positive ones. This contradicts $H<1/4$.
Consequently $p-q$ at the top is homotopic through nonzero directions
to $v$ by linear interpolation. Follow the cylinder to the bottom
and apply homotopy extension to the direction map on $X_0$.
\end{proof}

\subsection{A fixed gap for the optimal welfare loss}

\begin{theorem}\label{thm:welfarehard}
For rational piecewise affine box families of common-payoff
$6\times6$ games with $W^*=1$ everywhere, it is undecidable which
of the following two promised alternatives holds.
\begin{enumerate}
\item A continuous rule attains zero regret and zero welfare loss.
\item At every regret cap $\varepsilon\ge1/32$ the optimal continuous
loss is $1/8$, attained. Even without incentives no lower loss is possible.
\end{enumerate}
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:box} to $H$ with $M=2$. The first four labels
of each player give common payoffs $1-\widehat H_{ij}/2$.
Record the eleven parameter coordinates divided by eight in eleven
of the remaining twenty cells, and put zero in the others. A cell
of payoff one always exists. On $Y$ take indices of opposite sign
of $v$ on the cylinder, positive first, or distinct indices on the
base. The zero-cost property persists under extension, and all
designated cells have zero cost where $b=0$.

If $f$ extends use Lemmas~\ref{lem:antitest} and \ref{lem:box}.
The product law always has welfare one, hence zero regret.
For the converse restrict a rule to $Y$, replacing each extra action
by the first one. This cannot lower welfare, since every payoff on the
first four labels is at least $1/8$ and every payoff involving an extra
action is at most $1/8$. Lemma~\ref{lem:antitest} implies loss at least
$1/8$ somewhere when $f$ does not extend.

For the matching upper bound use $p=q=u$ on $X_0$.
Along the cylinder use $p=(1-\beta)u+\beta P(v)$,
$q=(1-\beta)u+\beta Q(v)$ for $\beta=\min(2s,1)$.
When $\beta<1$ the penalty $J$ vanishes and
$p\cdot q=(1-\beta^2)/4$. Each player's minimum cost against the
other marginal before dividing by two is $(1-\beta)/4$.
Thus regret is $\beta(1-\beta)/8\le1/32$. When $\beta=1$
both costs vanish. Pull back as in Lemma~\ref{lem:box}. At points
with $\beta<1$ or over the base the extended array is a scalar
multiple of the identity with multiplier in $[0,1]$, directly from
the formula for $\widehat C$. At points with $\beta=1$ zeros are
preserved, and where $b=0$ all four labels can be used freely.
Extra actions cannot increase deviation gains. This proves attainment.
\end{proof}

\subsection{An exact dichotomy for regret alone}

A separate construction has constant social welfare. It prevents
a procedure from bypassing the difficulty by dropping welfare
entirely. Define
\[
 r_0=\frac1{16},\quad d_0=\frac{\sqrt{13}-2}{48},\quad
 h_0=\frac14-d_0,\quad e_0=\frac{h_0}{64}=\frac{14-\sqrt{13}}{3072}.
\]
In particular $d_0=12(r_0^2-d_0^2)$.

\begin{lemma}[Four-action matching]\label{lem:matchgap}
In a game where one player wants to match and the other to mismatch,
both with unit stakes, put $M=p\cdot q$ for the matching probability.
If both regrets are below $r_0$, then $M>h_0$.
Equality $M=h_0$ is possible with both regrets equal to $r_0$.
\end{lemma}
\begin{proof}
Write $d=1/4-M$, $x=1/4-\min_i p_i$ and $y=\max_j q_j-1/4$.
The two regrets are $y+d$ and $x-d$. We need only consider $d>0$.
If $x,y>0$, write $p=u+4x(P-u)$ and $q=u-4y(Q-u)$
for probability vectors $P,Q$. Then
$d=16xy(P\cdot Q-1/4)\le12xy$, also true when either variable
vanishes. Hence $d<12(r_0^2-d^2)$ under the strict bounds, so
$d<d_0$. For equality set $x=r_0+d_0$, $y=r_0-d_0$ and take
$P=Q$ the same point mass. These are valid marginals since
$x<1/4$ and $0<y<1/12$.
\end{proof}

\begin{theorem}[Regret gap on a box]\label{thm:regrethard}
There is an effective construction of rational piecewise affine
families of six-player games of format $4,4,4,4,2,2$, parametrized
injectively by a twelve-dimensional box, with average welfare
constant across outcomes. Their optimal continuous regrets satisfy
\[
 C(D)=
 \begin{cases}
 0 & f\text{ extends},\\
 (14-\sqrt{13})/3072 & f\text{ does not extend}.
 \end{cases}
\]
Both values are attained. No algorithm decides between them.
In particular no algorithm decides feasibility at the fixed
rational regret cap $1/512$ on this class.
\end{theorem}
\begin{proof}
Call the first two pairs of players $A,B'$ with actions
$(i,j),(k,l)$, and the last two players 5 and 6 with actions $(e,g)$.
Use $(x,t)\in B\times[-1,1]$. Apply Lemma~\ref{lem:box}
to $J$ with $M=1$ and put
\[
 D_{ij}=b(x)\mathbf1_{i=j}
       +\min(\widehat J_{ij}(x),[1-4|t|]_+).
\]
Then $D=H$ on $Y$ at $t=0$, and $D_{ij}\ge\mathbf1_{i=j}$
on $Y$ at every $t$. Always $0\le D_{ij}\le7/4$.
Let $I_A=\mathbf1_{i=j}$ and $I_{B'}=\mathbf1_{k=l}$.
The members of pair $A$ receive, before adding terms independent
of their own actions,
\[
 1/2\ \pm\ (2 I_A-1)D_{kl}/8,
\]
with plus for the matcher. Pair $B'$ has the analogous payoffs
with the pairs interchanged. Thus pair $A$ faces the unit matching
game with stakes $\mathbb E D_{kl}/4$ under independent play.
The analogous statement holds for $B'$.

Let $z=[2|t|-1]_+$ and let the preferred binary label be one
for $t\ge0$ and zero otherwise. Write $g_i(t)$ for the pure-outcome
payoff of player $i=5,6$ equal to $1-z$ times the indicator of
matching plus $z$ times the indicator of choosing the preferred label.
Pay these players
\[
 d_i=I_{B'}\min(b(x),g_i(t))/8 .
\]
Subtract $d_5$ from the first member of $A$ and $d_6$ from the
second. These terms do not affect their incentives. On twelve
distinct tuples $(k,l,e,g)$ with $k\ne l$ record the twelve box
coordinates, rescaling $t$ to $[0,1]$, divided by 64. Add this
code to the first member of $A$ and subtract it from the second,
using zero elsewhere. It can be read by averaging the first
player's payoff at $I_A=0,1$ and subtracting $1/2$ on these tuples.
Thus all payoffs are piecewise affine in the parameters, stay in
$[0,1]$ and sum to two. Every added term for pair $A$ is independent
of that pair's actions.

If $f$ extends, use the two disjoint marginals of
Lemma~\ref{lem:antitest} in each pair, extended by
Lemma~\ref{lem:box}. Each pair faces stakes zero, and either
$B'$ never matches or $b=0$. Both binary players are indifferent.
This gives a continuous exact equilibrium.

Suppose now that a continuous rule has regret strictly below $e_0$
and $f$ does not extend. At $t=0$ some $x\in Y$ has
$\mathbb E D_{ij}\ge1/4$ by Lemma~\ref{lem:antitest} for pair $A$.
Hold this $x$ fixed. Whenever either pair has expected $D$ at least
$h_0$, the other has unit-stake regret below
$4e_0/h_0=r_0$. By Lemma~\ref{lem:matchgap} that other pair
matches with probability strictly above $h_0$, hence also has
expected $D$ strictly above $h_0$. Apply this twice. The set of
$t$ where the larger of the two expectations is at least $h_0$
is closed and open, contains zero and thus is the entire interval.
The actual probability that $B'$ matches is everywhere above $h_0$.
Players 5 and 6 now face the binary majority path at stakes
above $h_0/8$. Their maximum unit-stake regret somewhere is at least
$1/8$ by the crossing in Theorem~\ref{thm:fullbinary}. The flat
part at zero bonus permits equality but preserves this lower bound.
Indeed from $t=0$ choose the side with maximum disfavored probability
at least $1/2$ and follow it to the endpoint or the crossing of $1/4$.
This contradicts regret below $e_0$.

For attainment let both pairs play uniformly for $|t|\le1/4$ and
both binary players use probability $1/2$. All are best replying.
As $|t|$ goes from $1/4$ to $3/8$, interpolate both pairs linearly
to the equality example of Lemma~\ref{lem:matchgap}, leaving the
binary players unchanged. At fraction $s$ of this interpolation
the match probability is $1/4-s^2d_0$, and the greater unit-stake
regret is $s r_0+s(1-s)d_0$. Thus actual regret is at most
\[
 \frac14(1/4-s^2d_0)(s r_0+s(1-s)d_0)\le e_0 .
\]
Indeed the product is increasing since its derivative before the
factor $1/4$ is at least $h_0(r_0-d_0)-2d_0r_0>0$.
Keep these marginals fixed thereafter. From $|t|=3/8$ to $1/2$
move the binary players together linearly from the fair mixture
to the preferred pure label. During that movement the binary game
is matching at stakes $b(x)h_0/8$, with unit regret at most $1/8$.
Afterwards the preferred pair remains optimal even after capping
the payoffs at $b(x)$. This attains $e_0$.
\end{proof}

\subsection{The exact signal count at intermediate accuracy}

\begin{theorem}[Three versus four]\label{thm:signalhard}
Fix $n\ge2$, a rational $c\in(0,1)$ and consider common-payoff
games with six actions per player. For rational piecewise affine
families parametrized injectively by the box $B$, the following
promise problem is undecidable. At \emph{every} pair of budgets
in the range
\[
 \varepsilon\ge0,\qquad
 0\le\tau<(1-c)\left(1-\frac4{2^n+2}\right)
\]
the minimum continuous public signal count is either always three
or always four. Decide which. The sufficient signals implement
exact equilibria of welfare one after each draw.
For two players alone one may take any fixed $\tau<1/3$ by choosing
$c$ small enough. For every fixed $0<\tau<1$ there are $c$ and $n$ such
that the format with $n$ players and six actions each has this
undecidability, for every regret tolerance. The
lower bounds allow unrestricted component regret.
\end{theorem}
\begin{proof}
Adjoin to both $X_0$ and $A_0$ the same disjoint closed triangle,
mapping it by $f$ identically onto the first three-coordinate face
of $\Delta_4$. This leaves extendability unchanged. Use the cylinder
and the box of Lemma~\ref{lem:box} for the enlarged pair.

On $Y$ the four unanimous profiles on labels $1,\ldots,4$ pay one
on $X_0$ and on the cylinder pay, respectively,
\[
 b_i(a,s)=\max\{1-s,\min(1,4 f_i(a))\}.
\]
All other profiles using only these labels pay zero. Apply the box
lemma to the costs one minus each of these payoffs with $M=1$.
On eleven profiles involving extra actions record the box coordinates
multiplied by $c$, with all other extra profiles paying zero.
Some designated cell always pays one. In particular on the cylinder
$\max_i f_i\ge1/3$, and a cell of zero cost retains zero cost
under the extension. Hence $W^*=1$ everywhere.

Define $g_i(a)$ by normalizing $[f_i(a)-1/4]_+$ across labels.
It is supported on the face carrying $f(a)$ and homotopic to $f$
there by straight segments in the boundary. Suppose $f$ extends.
Extend $g$ into $\partial\Delta_4$ over $X_0$ and keep $g$ constant
up the cylinder. Use its probabilities on the unanimous profiles.
There are at most three positive entries, all paying one.
Without extendability one can always extend $g$ into the solid
tetrahedron. Use the following direct formula on $X_0$. Subdivide so $A_0$ is full,
let $\alpha$ be the total weight on its vertices, and let $\pi$
normalize these weights as in Lemma~\ref{lem:box}. Set
$\alpha g(\pi(x))+(1-\alpha)u$, using $u$ where $\alpha=0$.
This yields the four-signal bound with $g$ on the entire cylinder.
In both cases pull back and extend by the box lemma. Wherever
the private actions are subsequently randomized, all profiles on
the first four labels pay one. The extra actions cannot improve payoffs.

For necessity let $Q$ be the observable continuous law and put
$z_i=b_i Q(i,\ldots,i)$ on $Y$, using $b_i=1$ on the base.
Since all extra payoffs are at most $c$ and the total mass outside
the designated diagonal is at most $1-\sum_i z_i$,
\[
 \sum_i z_i\ \ge\ 1-\tau/(1-c)\ >\ 4/(2^n+2).
\]
If three products suffice then $z$ cannot have all entries equal.
Indeed each of the four diagonal masses would exceed $1/(2^n+2)$.
The diagonal mass inequality in Proposition~\ref{prop:extra} with
$d=4,k=3$ bounds the minimum diagonal mass by $1/(2^n+2)$.
It applies pointwise to any mixture, including those using extra
actions. Thus normalizing $z$ to sum one and projecting radially
from $u$ gives a continuous map into the boundary. At the top
$z_i=0$ wherever $f_i=0$. The normalized vector lies on the same
face as $f$ and radial projection fixes it. Hence the map is homotopic
to $f$ there. The cylinder and homotopy extension force $f$ to
extend over $X_0$.

Finally two products never suffice. On the added top triangle the
normalized vector is a continuous face-preserving self-map and hence
hits the barycenter. For example apply Brouwer to projection of
the input plus the desired barycenter minus its image onto the
triangle, as in Lemma~\ref{lem:branchforce}. This would give each
of three diagonal entries mass greater than $1/(2^n+1)$ since
$4/(2^n+2)\ge3/(2^n+1)$. The diagonal inequality with $d=3,k=2$
forbids this. We have proved exactly three in the extension case
and exactly four otherwise. Choosing $c$ small and then $n$ large
covers every fixed $\tau<1$.
\end{proof}

\paragraph{What cannot be computed.}
For these inputs even a uniformly computable approximation to optimal
regret with additive error below $e_0/2$, or to optimal loss at
$\varepsilon=1/32$ with error below $1/16$, would decide the extension
problem. The integer count cannot be uniformly approximated within
strictly less than half a signal. The reductions involve fixed gaps,
so comparisons of real expressions at exact equality are not the
source of difficulty. In particular an effective error bound for the
unrestricted limiting tests that always distinguished these promises
is impossible. This does not preclude non-effective characterizations,
decision procedures on fixed finite lists, or explicit formulas for
special classes such as the full binary cube. Nor does it prove
undecidability for a specified fixed Lipschitz cap.

\begin{corollary}[Shannon entropy]\label{cor:bithard}
On the two-player families of Theorem~\ref{thm:signalhard} with
$c=1/8$, at any regret tolerance and $\tau=1/100$, it is undecidable
whether the infimum of worst public entropy is at most $\log_2 3$
or at least $\log_2(700/191)>\log_2 3$, under that promise.
As the loss cap tends to zero the infima converge to $\log_2 3$
and $2$ bits respectively in the two cases.
\end{corollary}
\begin{proof}
For a nonextending instance the radial argument forces equality
of the four $z_i$ at some parameter for \emph{every} feasible
continuous law, regardless of the signal count. In the extending
case the added triangle forces equality on three labels. Write
$d=4$ or $3$ accordingly and $\delta=\tau/(1-c)$.
The restricted $d$-cell diagonal has at least $(1-\delta)/d$
mass at each of its cells. The first marginal thus has TV distance
at most $\delta$ from the uniform law on those labels. In each
conditional product choose deterministically the largest first
marginal coordinate among the $d$ labels. Its conditional probability
is at least the conditional probability of agreement on this diagonal.
The assigned label therefore differs from the realized first action
with probability at most $\delta$ in the mixture. Its distribution
is within $2\delta$ of uniform. Signal entropy dominates the entropy
of this label and hence is at least $-\log_2(1/d+2\delta)$.
For $d=4$ at the specified caps the argument of the logarithm is
$191/700$. The upper bounds follow from the signal counts.
\end{proof}

\subsection{One convex polytope with fixed action lists}\label{sec:convexhard}

The preceding box parametrizations bend inside payoff space.
The next result removes that feature. The number of vertices of
the input polytope is unbounded, and the tolerances now depend
on the input.

\begin{theorem}[Convex domains]\label{thm:convexhard}
There is no algorithm taking a full-dimensional compact convex
rational polytope of normalized games and a positive rational budget
and deciding whether a continuous independent rule meets that regret
budget. This holds with fixed action counts
$(4,4,4,4,2,2,13,13,2)$. With action counts $(6,6,12,12,2)$ and two
positive rational budgets, deciding whether at most three signals
suffice for conditional regret and ex ante loss is undecidable, even
under a promise of exactly three or four. The relabeling group is trivial.
\end{theorem}
\begin{proof}
We give the details of the conversion to a convex domain. The
idea is to retain the original incentives near a curved part of
the polytope boundary. An extra player's choice switches them off
farther inside. Two more players make it possible to detect
distance to that boundary with fixed action counts.

\emph{Convex hull and a continuous section.}
Let $F(x)$ be either of the preceding rational piecewise affine
families on $[0,1]^d$, with $d=12$ for regret after rescaling the
interval, and $d=11$ for public play with two original players and
$c=1/8$. Fix $a=1/10000$ and compute a rational Lipschitz bound
$L\ge1$ on $F$ by bounding the linear parts. Take rational
$0<T\le1/4$ with $L\sqrt{2dT}\le a$. On a regular rational grid
of step $\Delta$ with $\Delta^2\le T/4$, form the convex hull of
the points
\[
 (v,\|v\|_2^2/d,F(v)).
\]
For any point $(x,y,U)$ in this hull, write $D=y-\|x\|_2^2/d$.
In any representing lottery on the grid, $x=\mathbb E v$ and
$dD=\mathbb E\|v-x\|_2^2$. Thus
\[
 D\ge0,\qquad \|U-F(x)\|_\infty\le L\sqrt{dD}.
\]
Unbiased rounding to adjacent grid vertices gives a continuous
section over every $x$, with $D\le\Delta^2/4\le T/16$.
Throughout the hull $D\le2T$ implies payoff error at most $a$.

\emph{The added players.}
Write $\xi_i=x_i/d$ for $1\le i\le d$ and
$\xi_0=1-\sum_{i=1}^d\xi_i$. Two players choose indices $i,j$
from $\{0,\ldots,d\}$, receiving respectively
\[
 1/2-(\mathbf1_{i=j}-\xi_j)/2,\qquad
 1/2+(\mathbf1_{i=j}-\xi_j)/2.
\]
The first player's law $\xi$ and the second's uniform law form
a saddle point. In a product of regret at most $r$, the first law
$p$ obeys $\max_j(p_j-\xi_j)\le4r$ since the first player can
secure $1/2$ and the second can test each coordinate. Hence
$\TV(p,\xi)\le4(d+1)r$. The last, binary player receives $1/2$
for action zero and $1/2+(T-y+x_i)/4$ for action one, where
$x_0=0$. Its expected difference at $p=\xi$ is
$A=(T-D)/4$ and in any such approximate profile differs from
$A$ by at most $(d+1)r$.

The original players receive the table $\kappa U$ when the last
action is one, and zero otherwise. Choose a positive rational
$\kappa\le1$ so small that
\[
 \varepsilon=4\kappa a\le T/(128(d+1)).
\]
All pure payoffs are normalized and affine in $(x,y,U)$, so these
tables form a rational convex polytope, denoted by $P$. The parameter
$x$ can be recovered by reading the second index player's entries.
We also recover $y$ from the last player's action-one entry at
$i=0$. Both operations are affine.

\emph{Upper constructions on $P$.}
Use the two saddle strategies and let the last player take action
one with probability $w$, equal to one for $A\ge-\varepsilon/8$,
zero for $A\le-\varepsilon/2$, and linear in between.
Its regret is at most $\varepsilon/2$. If $w>0$ then $D<2T$
and $\|U-F(x)\|_\infty\le a$.
Append these players independently to a continuous exact rule in
the extension case of Theorem~\ref{thm:regrethard}. In the public
problem append them to the three- or four-signal solution at $F(x)$
in Theorem~\ref{thm:signalhard}. This is continuous at the level
of the law. Original players have regret at most
$2\kappa a=\varepsilon/2$ conditionally. In public play the original
two players have total expected payoff at least $2\kappa w(1-a)$,
since each original signal achieves welfare one.

\emph{Lower bounds on the section.}
At every section point $A\ge3T/16$. In any conditional product
of regret at most $\varepsilon$ the last player's gain difference
is at least $T/8$, so its probability of one is at least
$1-8\varepsilon/T>1/2$. Projecting a continuous independent
forecast on the section to the original players gives a continuous
forecast for $F(x)$ of regret at most
$2\varepsilon/\kappa+2a=10a<e_0$.
This distinguishes the two cases of Theorem~\ref{thm:regrethard}.

For the five-player public problem set $\tau=\kappa/32$.
A Nash profile on the section uses the saddle point, action one,
and a best cell of the common-payoff table $U$. Its payoff sum is
at least $1+1/2+A+2\kappa(1-a)$. The sum achieved by a public
law with projected original law $Q$ is at most
\[
 1+1/2+A+(d+1)\varepsilon+2\kappa(W(F(x),Q)+a).
\]
Here the two index players' payoffs sum to one and the original
payoffs are nonnegative. The estimate holds component by component
even when the representation changes. Loss at most $\tau$ implies
\[
 1-W(F(x),Q)\le 2a+
 \frac{(d+1)\varepsilon+5\tau}{2\kappa}<1/4 .
\]
Thus the count on $P$ must be at least the one in
Theorem~\ref{thm:signalhard}, whose lower bound does not require
incentives.

\emph{Full dimension and the upper welfare bound.}
Add a closed sup ball of rational radius $\rho>0$ to $P$ and
intersect with the normalized cube. This gives a full-dimensional
convex rational polytope. On it use a continuous choice of nearby
table in $P$, for example Euclidean nearest projection. Its sup error
is at most $\delta=\sqrt{m}\rho$ for $m$ payoff coordinates.
Take $\rho$ small enough that
$2\delta<\varepsilon/4$ and $2(d+1)\delta+10\delta<\varepsilon/8$.
Use the upper construction at this projection. Regret increases
by at most $2\delta$, and the lower obstructions persist by restriction.

For public welfare compare any Nash profile at a perturbed table
with the constructed rule, evaluating both first at the projection.
That Nash profile has regret at most $2\delta$ there, so its last
player's payoff difference differs from $A$ by at most
$2(d+1)\delta$. If $w<1$, then $A<-\varepsilon/8$, so in the
perturbed game action zero is strictly optimal for that player.
The original players then receive zero at the projected table.
If $w=1$, their summed advantage is at most $2\kappa a$.
In either case the last player's advantage is at most
$2(d+1)\delta+\varepsilon/2$, and the two index players' summed
advantage is zero. Returning to the perturbed table costs at most
$10\delta$ in payoff sums. The loss times five is therefore at most
$2\kappa a+\varepsilon/2+2(d+1)\delta+10\delta<5\tau$.
This verifies the claimed upper bounds without assuming continuity
of best Nash welfare. All choices of mesh and radii are effective
rational inequalities. The two undecidability assertions follow.
\end{proof}

\paragraph{Fixed format and positive tolerance.}
If a finite connected union of full-dimensional rational boxes is
allowed instead of one convex polytope, the original action formats
and fixed positive tolerances suffice. In either original reduction
take every closed dyadic box meeting the parametrized family, at a
common small mesh. Their union is connected since the family is
connected. Recover the box parameters using the indicated payoff
coordinates or linear combinations and clip them. If the original
payoff parametrization and this recovery have Lipschitz bounds
$L_1,L_2$, then at mesh $h$ each game is within
$(1+L_1L_2)h$ of its recovered member. Both constants are effectively
bounded from the input. Transfer exact upper constructions at the
recovered member and use restriction for lower bounds. Regret
increases by at most $2(1+L_1L_2)h$ and public welfare loss by at
most this quantity since the original upper construction attains
maximum pure welfare. For example one may take regret $1/512$ in
both problems and public loss $1/4$ in the two-player signal test
with $c=1/8$.

\clearpage
\appendix
\section{Theorem ledger and priority review}\label{app:literature}
This is a targeted comparison through 22 December 2026. Proof status refers
to mathematical arguments. Priority is provisional. The review followed
citations from Nash to selection and stability, from Brandl and Brandt
to Brandl's correlated characterization, from Milionis and coauthors to
Biggar and coauthors, and from the December forecast papers to the seminar
announcement. Searches also covered equivariant solvers, multi-information,
nonnegative rank, and correlation measures. Book coverage for Harsanyi
and Selten is limited to the publisher's description and supporting literature.

\entry{Nash (1950, 1951). \status{KNOWN}}{Finite games with independent
mixing admit equilibrium by a best-reply fixed point in 1950 and a
continuous excess-payoff map in 1951. The latter treats symmetry and
interchangeability. Neither construction requires continuous selection
across payoff tables. Anti-coordination separates symmetry from efficiency.}

\entry{Harsanyi and Selten (1988), Kohlberg and Mertens (1986).
\status{KNOWN}}{The former develops selection including tracing and dominance
criteria. The latter uses sets and perturbations to establish stability with
reduced-form invariance. Theorem~\ref{thm:clones} adds same-tolerance
Hausdorff control after projection of all near copies, even without any
repeated labels. These classical references give no benchmark in that metric.}

\entry{Brandl and Brandt (2024), Brandl (2026). \status{KNOWN}}{The former's
Theorem 1 characterizes the full Nash correspondence among total solutions
by consequentialism, mixture consistency and rationality, using clones and
auxiliary games. Its robust direction restricts approximate solutions to
approximate Nash play. The latter's Theorems 1--2 use decompositions to
characterize CE and CCE among total, closed-graph, convex-valued solutions.
The CCE version strengthens consequentialism and weakens rationality.
Closed graph there is weaker than two-sided Hausdorff control. We impose
no mixture-consistency axiom.}

\entry{Aumann (1974, 1987), Ashlagi, Monderer and Tennenholtz (2008).
\status{KNOWN}}{Private recommendations can go beyond the convex hull
of Nash payoffs. The Bayesian account relates conditional optimality to
correlated equilibrium under common priors. The mediation value compares
maximum CE and Nash welfare game by game. Here a public signal can be
valuable under stability even when both maxima agree at each game.}

\entry{Duan, Ma and Deng (2023). \status{KNOWN}}{Section 6 excludes some
equilibria by permutation constraints. Theorem 6.7 gives a worst expected
welfare ratio $1/M^{N-1}$ for specified equivariant approximator classes
with up to $N$ players and $M$ actions. That number recurs here for equal
action counts. We claim neither the number by itself nor the diagonal
symmetry example. Our additive minimax lower bound drops equivariance,
forces arbitrary laws by continuity, and yields format-dependent
attainment and rates. On the finite orbit no stabilizer excludes its
individually best pure choice.}

\entry{Milionis et al.\ (2023), Biggar et al.\ (2026). \status{KNOWN}}{
The 2023 obstruction uses equilibrium-set topology and a Conley-index
argument for specified Nash-convergence requirements. Its approximate
extension has stationarity and convergence hypotheses. The later preprint
constructs converging dynamics for nondegenerate games and studies local
computation. Convergence within games is distinct from continuity of a
selection in payoffs. See Proposition~\ref{prop:support}.}

\entry{Neyman (2026a, 2026b). \status{PARTIAL} source verification}{The TSE abstract
(Neyman, 2026a) announces normalized symmetric $2\times2$ regret costs $1/17$ for segments
and $1/8$ for paths, and attributes the contrast with $\varepsilon$-optimal
strategies and mediated (sunspot) $\varepsilon$-equilibria to convexity; it also
reports that the obstruction persists for common-interest games and grows
with the number of players. A full proof of those
extremal statements was not located. We do not rely on a proof in that announcement.
The full binary result above gives the matching upper infimum
for families of normalized binary games. We make no priority claim
to the path constant and do not establish the segment statement.
An impossibility for every positive tolerance needs a scaling qualification
since normalized regret is at most one. The regular path of
Section~\ref{sec:joint} has zero unconstrained regret cost.
Neyman (2026b) proves uniformly continuous selections of sunspot and
correlated $\varepsilon$-equilibria in stochastic games, and its Remark~12
explains why the convex-mixture argument fails for Nash equilibrium.
This is background for the statement that a public draw permits
arbitrarily small losses (Theorems~\ref{thm:signals} and~\ref{thm:grid}).}

\entry{Atashbar (2026a), \S11. \status{KNOWN} and rechecked}{For $n=2m$
the majority path pays $1-|t|$ for matching the others' majority plus
$|t|$ for the favored action. Set
$H_n(r)=1-2\Pr(\mathrm{Bin}(n-1,r)\ge n/2)$.
The continuous infimum is $\max_{0\le r\le1/2}rH_n(r)$, unattained.
For a maximizing interior $r$, either an endpoint incurs at least $r$,
or the maximum first-action probability crosses $r$ at a negative
date or the minimum crosses $1-r$ at a positive date. To see this,
split according as the maximum at zero exceeds $r$ or does not.
Independent uniform coupling bounds the other players' success count
at the crossing, giving regret at least
$r(|t|+(1-|t|)H_n(r))>rH_n(r)$. A common linear ramp over $[-h,h]$
costs at most the infimum plus $h/2$ by the same binomial calculation.
For finite $L$, set $z=\min(1,(1-2r)/L)$ with $z=1$ at $L=0$.
Opposite games $-z,z$ are distance $z$. Having all probabilities below
$r$ at $-z$ and all above $1-r$ at $z$ violates the slope bound.
An endpoint or crossing at distance at least $z$ therefore gives the
lower bound $r(z+(1-z)H_n(r))$. The clipped common rule $(1+Lt)/2$
attains the maximum of this expression, since opposite dates $-s,t$
are distance $\max(s,t)$. At $n=2$ the continuous value is $1/8$.
The paper's solvable-domain and clone tests are addressed in
Sections~\ref{sec:recovery} and \ref{sec:clone}.}

\entry{Atashbar (2026b, 2026c). \status{KNOWN} comparisons}{Theorem 12
of the former finds, on an odd-player coordination path, the continuous
product risk $1-2^{-n}$, the sharp regret $c(1+1/K)/16$ for $K$-Lipschitz
reports agreeing on unique games and the unattained continuous infimum
$c/16$; the present binary-population results concern full cubes and
best-Nash welfare loss. The latter measures
conditional total correlation of private messages in a Bayesian adoption
problem. Our global maximization is over action laws and determines
additive loss against best Nash welfare in complete information.}

\entry{Mathematical tools. \status{KNOWN}}{Ay and Knauf (2006) give
entropy bounds and structural results for maximizers. Sumi, Miyazaki and
Sakata (2018), Lemmas 3.1--3.2, use a modular support and neighborhood
to witness maximal nonnegative rank. Tang and Tang (2023) review the
stochastic order used in Proposition~\ref{prop:binaryall}. The contributions
proposed here are the use of a forced law to derive the forecast modulus,
leakage bounds for near-efficient forecasts, and optimal symmetric laws
with public implementation. The underlying tools are standard.}

\entry{Public lotteries and the new tests. \status{KNOWN} starting point}{
Lovo and Tomala (2015) distinguish publicly and privately correlated
strategies in revision games. Kline and Tamer (2024, n.~13) explicitly
identify the public solution with the convex hull of Nash equilibrium
laws. We take this identification as background. The comparison here
concerns the five tests, their independence at each subunit tolerance,
the quantitative criterion for recovery and the number of conditionally
incentive-compatible components forced by continuity. The references
on nonnegative rank allow general product factors. They give no
incentive guarantee for those factors.}

\entry{Tools for the general frontier. \status{KNOWN}}{
The proof uses quantifier elimination, semialgebraic triangulation
and Hardt triviality as in Coste (2005), the growth lemma cited
above, Lipschitz envelopes, compactness of equicontinuous families,
Schauder's fixed-point theorem, and the classical Bernstein basis.
The joint binary result requires simultaneous compatibility of
welfare and incentive intervals. The general finite tests retain
best-equilibrium welfare at exceptional games and impose stability
only on the observable law. A limit of finite tests is not a
decidability theorem for unrestricted continuity at equality.}

\entry{Extension to a sphere. \status{KNOWN} input}{
\v{C}adek and coauthors prove the undecidability of continuous
extension with a fixed target in even sphere dimension. We use
their dimension-two case, together with homotopy extension for
subcomplexes. The game constructions in Section~\ref{sec:hard}
carry that problem into regret and welfare comparisons, constrained
product mixtures, and finally convex payoff domains. The topology
theorem alone gives none of the stated numerical game thresholds.
A decision about a single specified game by polynomial inequalities
is consistent with all these reductions.}

\section{Exact checks and the proof-gap ledger}\label{app:audit}
\subsection{Finite search}
The archive stores all support cells for each representative.
The last column gives the largest number of equilibria among representatives
with a finite equilibrium set. Every equilibrium, including asymmetric
ones in anonymous games, is eligible for $W^*$.

\begin{center}\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
Format & Payoff grid & Labeled & Orbits & With continua & Finite max\\
\midrule
$2\times2$ & quarters &390,625&49,225&22,795&3\\
$2\times3$ & $\{0,1\}$&4,096&430&391&3\\
$3\times3$ & $\{0,1\}$&262,144&4,172&3,993&7\\
3 binary players & halves &729&378&180&9\\
\bottomrule
\end{tabular}
\end{center}
For bimatrix games use row and column permutations and compatible player
exchange. For the anonymous grid use simultaneous action reversal and
player permutation. For each nonempty pair of supports $I,J$ enumerate
the two polytopes of probabilities on those supports making all listed
opponent actions best replies. Their product consists of equilibria,
and every equilibrium appears. Including zero weights keeps closed
boundaries. Each player's payoff on that cell is a linear function only
of the opponent's probabilities, obtained by choosing any listed own
action. Thus separate vertex maxima attain both players' maxima
simultaneously and compute $W^*$ and $B$. Worst regret over all
products occurs at a pure profile by multiaffinity for each deviation.

In the three-player anonymous grid let $d_j$ be the payoff difference
between actions one and zero against $j$ ones. The gain difference
against probabilities $x,y$ is $F(x,y)=A+H(x+y)+Cxy$ with $A=d_0$,
$H=d_1-d_0$, $C=d_2-2d_1+d_0$. Enumerating zero to three mixers gives
linear tests with a pure opponent. With three mixers and unequal $x,y$,
subtracting the two equations involving $z$ gives $H+Cz=0$. If
$C\ne0$ this forces $AC=H^2$ and $F(x,y)=C(x-z)(y-z)$.
If $C=0$ the unequal case forces $H=A=0$. The equal case solves
$F(x,x)=0$. These give points and boxes, with welfare maximized at
vertices. The laboratory notes detail the separate common-gain
optimization, exact quadratic arithmetic, and checks on cells and ties.

\paragraph{A finite Lipschitz certificate.}
On the binary dominance line in Theorem~\ref{thm:grid}, take
$t=j/32$ for $-16\le j\le16$. For a proposed regret each marginal
must lie in an interval $[l_t,u_t]$. All pairwise tests
$l_s\le u_t+L|s-t|$ are sufficient as well as necessary, since
$\max_s(l_s-L|s-t|)$ is a feasible Lipschitz envelope. The exact
cost is $\max_{t\ge0}(t-2Lt^2)$ on this grid. It is $1/16$ at $L=2$
and zero at $L=16$, although the full interval costs $1/128$ at $L=16$.
Finite feasibility cannot certify a continuous-domain upper bound.

\subsection{Additional checks in the revision}
The mixed-constraint reduction in Theorem~\ref{thm:binaryjoint}
requires the $+z$ term in the fourth case. Omitting it would understate
the denominator. The supplied exact checker tests the corrected formula
on all 19 boxes and uses Bernstein coefficients to certify denominator
signs as well as the final inequalities. The largest subdivision has
54 terminal boxes. The two-row tests use rational switch locations and
ranks, and exhaust sign patterns at the small sizes specified in the
code. Further tests recompute the three-player examples, the welfare
ties and the finite averaging operation. These checks supplement the
general proofs. The proofs of Theorems~\ref{thm:binaryjoint} and
\ref{thm:evenwelfare} and Proposition~\ref{prop:anchors} use finite
arithmetic certificates. The even-population mixed test covers 363 accepted boxes.
Corollary~\ref{cor:oddwelfare} adds 75 boxes, and the one-sided
tests use 1,225 boxes.
The contact calculation and topology diagnostics test identities and
parameter inequalities. The undecidability proofs use a published
topological theorem and explicit reductions, with no inference from
a finite sample to an infinite decision problem.

\subsection{Proof challenges and remaining gaps}
\entry{\status{PROVED} Full welfare and attainment}{
Theorems~\ref{thm:global}--\ref{thm:attain} and
Corollary~\ref{cor:algebra} cover the continuous value, attainment
criterion and rates. The support test is algebraic. Sharp constants
multiplying all asymptotic rates are \status{UNRESOLVED}. The case of
only one effective player is excluded from the attainment criterion.}

\entry{\status{PROVED} Joint frontiers}{
Theorems~\ref{thm:orbit} and \ref{thm:interval} include asymmetric
profiles and all relabelings under their stated slope conditions.
Projecting away the perpendicular coordinate without checking the
cross-axis bounds would risk violating the small-$L$ constraints.
The finite construction retains it. Only two-sided bounds are claimed for
the neighborhood's minimax cost. Theorem~\ref{thm:binaryjoint} solves the full binary
cube at every slope. Theorem~\ref{thm:hierarchy} covers all formats
by limits. Theorems~\ref{thm:evenwelfare} and
\ref{thm:tworowregret} solve the even binary continuous joint
frontier and the two-row regret threshold. The joint intermediate
two-row value without the assumptions in Proposition~\ref{prop:anchors},
the general odd binary cutoff and arbitrary larger full cubes
remain \status{UNRESOLVED}. Theorem~\ref{thm:rigid} gives a finite limiting
test on the indicated semialgebraic domains.}

\entry{\status{PROVED} Reduced representation}{
Theorem~\ref{thm:clones} uses a strict lifted convention to protect
the welfare benchmark under perturbation. Assuming lower hemicontinuity
of the best Nash payoff without proof would leave a gap. The universal
vanishing-defect assertion is \status{DISPROVED} under the stated two
simultaneous caps. A global classification of near-copy stable
correspondences is \status{UNRESOLVED}.}

\entry{\status{PROVED} Public implementation}{
Theorems~\ref{thm:signals}, \ref{thm:repairfront},
\ref{thm:repairn} and \ref{thm:grid} distinguish conditional regret
from recommendation regret. At zero conditional regret universal
continuous selection is \status{DISPROVED} in nontrivial formats by the
dominance line. Theorems~\ref{thm:hierarchy}, \ref{thm:binarysignals}
and \ref{thm:unequal} give the arbitrary-budget criterion, the
sharp two-row high-accuracy count, and the general order. Theorems~\ref{thm:twothree} and
\ref{thm:exacttransition} give a cubic law and an exact algebraic
transition on an interval of unspecified width. Explicit transitions
for all intermediate budgets on full cubes and the worst
$\kappa$ in higher dimensions remain \status{PARTIAL}. Equality between public and private values on
the stated paths does not imply general equivalence.}

\entry{\status{PROVED} Axiomatic scope}{
Theorem~\ref{thm:publicaxioms} determines the correspondence on
all finite lists at a fixed player count. The five independence
examples concern $0\le\varepsilon<1$. The binary calibration axiom
encodes the units of expected regret. No uniqueness of a
welfare-maximizing forecast or invariance to approximate clones is
implied. Proposition~\ref{prop:diams} gives quantitative recovery.}

\entry{\status{DISPROVED} Universal effective formula for arbitrary families}{
Theorems~\ref{thm:welfarehard}, \ref{thm:regrethard},
\ref{thm:signalhard} and \ref{thm:convexhard} rule out a uniform
algorithm even with the problem-specific promises stated there.
The input family varies. The results do not rule out explicit formulas
depending only on the action counts for the full normalized cubes.}

\entry{\status{KNOWN} Controls and \status{PARTIAL} novelty review}{
The anti-coordination identity, perturbation estimate, classical
existence and convex controls are checks. No identical full theorem
was found in the sources reviewed. An unindexed source, especially a
full version of the announced seminar work, could affect priority.
The proofs are mathematical arguments with exact computational checks,
without a proof-assistant formalization.}

\paragraph{Reproduction.}
From the root of the repository
\url{https://github.com/tatashbar/limits-of-nash-equilibrium} run
\texttt{python3 -B run\_all.py} with Python
3.10 or later. Several algebraic checks use SymPy
(tested with 1.14.0). The script
rebuilds the four grids in temporary storage, compares the uncompressed
tables, and tests the numerical certificates. Use three passes of
\texttt{pdflatex limits\_of\_nash\_equilibrium.tex} for this text.
The source has no external figure or bibliography dependencies.

\setcounter{section}{13}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\theHsection}{how.\arabic{section}}
\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this text was carried out by the author with the use of two AI systems,
\mbox{Astra~6.3} (OpenAI) and \mbox{Claude Fable~5.2} (Anthropic), along with his own AI modeling tool,
Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under
the author's direction and step-by-step guidance. The author chose the problem, directed the work at each
stage, decided which results to pursue and set the standards of verification. Under that direction the
results, their proofs, the programs and the first version of the text were obtained with Astra, building in
part on the author's earlier text (Atashbar, 2026a, Section~11). Separate checks were then made with
\mbox{Claude Fable~5.2}. They went through the proofs in separate readings, one for each part of the text.
They reran from a copy every check of the script \texttt{run\_all.py}: all seventeen programs, each on its
own. Sixteen gave the stored output line for line. The seventeenth, \texttt{code/lab/check\_lab.py}, stopped
on Windows at a byte comparison of a summary file, because the table program wrote that file with Windows
line endings; run step by step, it rebuilt all four tables byte for byte, and all its other checks passed.
The table program now writes that file with Unix line endings; this is the only change to the programs. The
optional command-line examples of the programs were not rerun. The separate checks also compared the cited
results with their sources. The seminar page of Neyman (2026a) could not be opened, and its description
rests on a search-engine summary of that page. The following were not compared with the source: Theorems~1
and~2 of Brandl (2026), Corollary~4.10 of Ay and Knauf (2006), Lemma~2.2 of Lee and Pham (2020),
Sections~1.4 and~1.6 of Coste (2005) and Lemmas~3.1 and~3.2 of Sumi, Miyazaki and Sakata (2018). The
classical journal articles were checked against their identifiers only, and the journal data added for
\v{C}adek et al.\ (2014), Feehan (2019), Cellina (1969) and Hanner and R{\aa}dstr{\"o}m (1951) were not
compared with the journal pages.

These checks led to the following corrections. The title is new. The abstract and the table of results
now say that the exact transition of Theorem~\ref{thm:exacttransition} holds only near $\tau=1/2$, on an
interval whose width the proof does not determine; the abstract also says which results are
computer-assisted and credits the path behind the lower bound $1/8$. The introduction states how this text
relates to Atashbar (2026b) and restates what Section~\ref{sec:hard} shows. The proof of
Theorem~\ref{thm:repairfront} gains the missing step $r\ge m$. Lemma~\ref{lem:polish} is stated as the
existence of an update; the class of rules in the definition of $\mathcal E_\alpha(L)$ is named; the
items of Theorem~\ref{thm:orbit} are stated as maxima; letters with several meanings are replaced in the
proofs of Lemma~\ref{lem:polish}, Theorems~\ref{thm:interval}, \ref{thm:evenwelfare},
\ref{thm:binarysignals}, \ref{thm:twothree} and~\ref{thm:exacttransition}, and in
Section~\ref{sec:publicaxioms}; Proposition~\ref{prop:Hstar} is numbered and cited by number; and one
sentence on the loss $B$ is restated. The rate in Theorem~\ref{thm:rigid} is now claimed only for compact
semialgebraic domains. The claim of Theorem~\ref{thm:binaryjoint} is separated from its definitions, and
the range in which one step of its proof is valid is stated. One step in the proof of
Theorem~\ref{thm:highregime} is restated; the opening of Section~\ref{sec:rigidity} names
Proposition~\ref{prop:manybinary}; and the case $k=2$ of Theorem~\ref{thm:tworowregret} is derived from
Theorem~\ref{thm:fullbinary}. Theorem~\ref{thm:twothree} now states the minimum signal counts for large
regret and large loss, and the proof states its labeling convention. One argument in the proof of
Theorem~\ref{thm:general-signal} is restated, and the compression step in the proof of
Proposition~\ref{prop:swap} is credited to the Fenchel--Bunt theorem. Section~\ref{sec:hard} names the
source of its undecidability and says that its theorems say nothing about the full payoff cubes; a
welfare comparison in the proof of Theorem~\ref{thm:welfarehard} is restated; Theorem~\ref{thm:signalhard}
names the format; and a constant in the proof of Theorem~\ref{thm:convexhard} is tightened. The
approximation argument of Section~\ref{sec:recovery} is credited to Cellina (1969). In
Appendix~\ref{app:literature} the descriptions of Theorem~12 of Atashbar (2026b) and of the announcement
of Neyman (2026a) are corrected, Neyman (2026b) is added, and a sentence on an earlier title of Biggar et
al.\ (2026), which could not be confirmed, is removed. In the references the versions and identifiers of
the author's three earlier texts are given, and bibliographic data are completed.

The author has read the statements of the results and followed the overall structure of the proofs, but
has not checked every argument line by line. The line-by-line verification was delegated to a second AI
system, \mbox{Claude Fable~5.2}, which checked the arguments in separate readings and corrected them where
needed. The author is responsible for the content and for any errors. The results have not yet been peer
reviewed.\par}

\textbf{What rests on programs and what does not.} Appendix~\ref{app:audit} lists the four proofs that
use finite arithmetic certificates (Theorems~\ref{thm:binaryjoint} and~\ref{thm:evenwelfare},
Corollary~\ref{cor:oddwelfare} and Proposition~\ref{prop:anchors}); the rerun reproduced every count
stated there. Other programs test finite parts, constants, identities and examples of further statements.
No program stands behind Theorems~\ref{thm:global}, \ref{thm:rectangle} and~\ref{thm:attain},
Corollary~\ref{cor:algebra}, Propositions~\ref{prop:extra} and~\ref{prop:maxkappa},
Theorem~\ref{thm:grid} apart from the finite grid example, Propositions~\ref{prop:support}
and~\ref{prop:Hstar}, Theorem~\ref{thm:tworowregret}, Propositions~\ref{prop:manybinary},
\ref{prop:plurality} and~\ref{prop:spectator}, Theorems~\ref{thm:hierarchy} to~\ref{thm:strict},
Corollary~\ref{cor:ray}, Proposition~\ref{prop:limit}, Theorem~\ref{thm:rigid},
Theorem~\ref{thm:publicaxioms} (only Lemma~\ref{lem:localavg} and one example are tested),
Proposition~\ref{prop:diams}, Theorem~\ref{thm:blocks}, and the undecidability parts of
Theorems~\ref{thm:welfarehard}, \ref{thm:regrethard}, \ref{thm:signalhard} and~\ref{thm:convexhard}
(only their finite algebra is tested). These rest on the written proofs alone. No proof has been formally
verified. The limits of the results and the open questions are those listed in Appendix~\ref{app:audit}.

\textbf{Changes from version 1.0:} Version~1.1 changes the layout only (plain page style, no running
heads, no colour). No statement, proof, number or reference changed.

\clearpage
\section*{References}
\addcontentsline{toc}{section}{References}
\begingroup\small
\setlength{\parskip}{4pt}
\setlength{\parindent}{0pt}
\newcommand{\bibline}{\par\hangindent=1em}
\bibline Ashlagi, I., D. Monderer and M. Tennenholtz (2008).
On the value of correlation. \emph{Journal of Artificial Intelligence Research}
33, 575--613. \href{https://doi.org/10.1613/jair.2588}{doi:10.1613/jair.2588}.
\bibline Atashbar, T. (2026a). Nash's early papers revisited: Existence,
poker, and what an equilibrium forecast assumes. Version 1.0, 15 December 2026,
\S11. Preprint, not yet peer reviewed.
\url{https://github.com/tatashbar/nash-early-papers-revisited}.
\href{https://doi.org/10.5281/zenodo.25253437}{doi:10.5281/zenodo.25253437} (all versions);
\href{https://hexagonmath.org/2612.04392v1}{hexagon:2612.04392v1}.
\bibline Atashbar, T. (2026b). The predictive limits of Nash equilibrium:
Learning, information, and equilibrium selection. Version 1.1, 19 December 2026.
Preprint, not yet peer reviewed.
\url{https://github.com/tatashbar/predictive-limits-of-nash-equilibrium}.
\href{https://doi.org/10.5281/zenodo.25400049}{doi:10.5281/zenodo.25400049} (all versions);
version 1.1: \href{https://doi.org/10.5281/zenodo.25435480}{doi:10.5281/zenodo.25435480};
\href{https://hexagonmath.org/2612.04065v2}{hexagon:2612.04065v2}.
\bibline Atashbar, T. (2026c). The cost of private correlation in coordination games.
Version 1.0, 11 December 2026. Preprint, not yet peer reviewed.
\url{https://github.com/tatashbar/private-correlation-cost-coordination-games}.
\href{https://doi.org/10.5281/zenodo.25107860}{doi:10.5281/zenodo.25107860} (all versions);
\href{https://hexagonmath.org/2612.04394v1}{hexagon:2612.04394v1}.
\bibline Aumann, R. J. (1974). Subjectivity and correlation in randomized
strategies. \emph{Journal of Mathematical Economics} 1, 67--96.
\href{https://doi.org/10.1016/0304-4068(74)90037-8}{Publisher link}.
\bibline Aumann, R. J. (1987). Correlated equilibrium as an expression
of Bayesian rationality. \emph{Econometrica} 55, 1--18.
\href{https://healy.econ.ohio-state.edu/aumann.pdf}{Text}.
\bibline Ay, N. and A. Knauf (2006). Maximizing multi-information.
\emph{Kybernetika} 42, 517--538.
\href{https://www.kybernetika.cz/content/2006/5/517/paper.pdf}{Text}.
\bibline Biggar, O., C. Papadimitriou and G. Piliouras (2026).
On the complexity of learning Nash equilibria.
\href{https://arxiv.org/abs/2602.16016v2}{arXiv:2602.16016v2}, April 15.
\bibline Brandl, F. (2026). Axioms for correlated equilibrium.
\href{https://arxiv.org/abs/2607.06282}{arXiv:2607.06282}, Theorems 1--2.
\bibline Brandl, F. and F. Brandt (2024). An axiomatic characterization of
Nash equilibrium. \emph{Theoretical Economics} 19(4), 1473--1504.
\href{https://doi.org/10.3982/TE5825}{doi:10.3982/TE5825}.
\bibline \v{C}adek, M., M. Kr\v{c}\'al, J. Matou\v{s}ek,
L. Vok\v{r}\'inek and U. Wagner (2014).
Extendability of continuous maps is undecidable.
\emph{Discrete \& Computational Geometry} 51, 24--66.
\href{https://arxiv.org/abs/1302.2370}{arXiv:1302.2370},
Theorem 1.1(a) and Corollary 3.1.
\bibline Cellina, A. (1969). A theorem on the approximation of compact
multivalued mappings. \emph{Atti della Accademia Nazionale dei Lincei,
Rendiconti, Classe di Scienze Fisiche, Matematiche e Naturali} (8) 47, 429--433.
\bibline Coste, M. (2005). Real algebraic sets.
Lecture notes, March 23, \S\S1.4 and 1.6.
\href{https://perso.univ-rennes1.fr/michel.coste/polyens/RASroot.pdf}{Text}.
\bibline Duan, Z., Y. Ma and X. Deng (2023). Are equivariant equilibrium
approximators beneficial? \emph{Proceedings of Machine Learning Research}
202, 8747--8778. \href{https://proceedings.mlr.press/v202/duan23d.html}{ICML}.
\bibline Feehan, P. M. N. (2019). Resolution of singularities and geometric
proofs of the \L{}ojasiewicz inequalities. \emph{Geometry \& Topology} 23, 3273--3313.
\href{https://doi.org/10.2140/gt.2019.23.3273}{doi:10.2140/gt.2019.23.3273}.
\bibline Hanner, O. and H. R{\aa}dstr{\"o}m (1951). A generalization of a
theorem of Fenchel. \emph{Proceedings of the American Mathematical Society}
2, 589--593.
\bibline Harsanyi, J. C. and R. Selten (1988).
\emph{A General Theory of Equilibrium Selection in Games}. Cambridge, MA: MIT Press.
\href{https://mitpress.mit.edu/9780262081733/a-general-theory-of-equilibrium-selection-in-games/}{Publisher page}.
\bibline Kline, B. and E. Tamer (2024).
Counterfactual analysis in empirical games. October, p.~25, n.~13.
\href{https://arxiv.org/abs/2410.12731}{arXiv:2410.12731}.
\bibline Kohlberg, E. and J.-F. Mertens (1986). On the strategic stability
of equilibria. \emph{Econometrica} 54, 1003--1037.
\bibline Lee, J. H. and T.-S. Pham (2020). Openness, H\"older metric regularity
and H\"older continuity properties of semialgebraic set-valued maps.
\href{https://optimization-online.org/wp-content/uploads/2020/04/7726.pdf}{April 14 preprint}, Lemma 2.2.
\bibline Lovo, S. and T. Tomala (2015). Markov perfect equilibria
in stochastic revision games. August 20 manuscript.
\href{https://people.hec.edu/lovo/wp-content/uploads/sites/28/2018/03/RGexistence4.pdf}{Text}.
\bibline Milionis, J., C. Papadimitriou, G. Piliouras and K. Spendlove (2023).
An impossibility theorem in game dynamics. \emph{PNAS} 120.
\href{https://doi.org/10.1073/pnas.2305349120}{doi:10.1073/pnas.2305349120}.
\bibline Nash, J. F. (1950). Equilibrium points in $n$-person games.
\emph{PNAS} 36, 48--49.
\href{https://doi.org/10.1073/pnas.36.1.48}{doi:10.1073/pnas.36.1.48}.
\bibline Nash, J. F. (1951). Non-cooperative games. \emph{Annals of Mathematics}
54, 286--295. \href{https://doi.org/10.2307/1969529}{doi:10.2307/1969529}.
\bibline Neyman, A. (2026a). Continuous selections of Nash $\varepsilon$-equilibria.
What does continuity cost? \href{https://www.tse-fr.eu/continuous-selections-nash-e-equilibria-what-does-continuity-cost}{Toulouse School of Economics seminar abstract},
October 15. Announcement.
\bibline Neyman, A. (2026b). Robust optimization in stochastic games.
\href{https://arxiv.org/abs/2611.01151}{arXiv:2611.01151}, October 31.
\bibline Sumi, T., M. Miyazaki and T. Sakata (2018).
Maximal and typical nonnegative ranks of nonnegative tensors.
\href{https://arxiv.org/abs/1801.04086}{arXiv:1801.04086}.
\bibline Tang, W. and F. Tang (2023). The Poisson binomial distribution---Old
\& new. \emph{Statistical Science} 38, 108--119.
\href{https://doi.org/10.1214/22-STS852}{doi:10.1214/22-STS852}.
\par\endgroup

\end{document}